\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\calclayout
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\cN}{\mathcal N}

\newcommand{\id}{\mathrm{id}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dm}{\,\mathrm d\mu}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\proj}[1]{\ket{#1}\bra{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\op}[1]{\norm{#1}_{\rm op}}
\newcommand{\nh}[1]{\norm{#1}_{2,M}}
\newcommand{\wh}{\widehat H}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title[Reliability of a single oscillator]{Quantum storage in one oscillator\\
under photon loss}
\author{Abhinav Nigam}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0001-2329-6356}{0009-0001-2329-6356}.}
\date{30 December 2026}
\hypersetup{pdftitle={Quantum storage in one oscillator under photon loss},pdfauthor={Abhinav Nigam}}
\begin{document}
\begin{abstract}
How accurately can a single oscillator preserve an unknown quantum
state? Let $\lambda$ be the fraction of power lost to vacuum and
$x=M\lambda/(1-\lambda)$ for logical dimension $M\ge2$. We prove
that the least entanglement infidelity has order
$\exp[-2\pi/(\sqrt3\,x)]$ uniformly as $x$ tends to zero, even
with unlimited energy and free forward classical communication.
For each fixed $M$ we determine the leading multiplier to be
$3/2$. Thus the nearest-shell prediction for a triangular grid
is an operational limit over all encoders and recoveries.
Reaching this accuracy within a constant factor costs order $M/x^2$
photons in mean, but the least hard photon ceiling has order
$M x^{-2}\log^2(1/x)$. We bound the occupation probability above
every fixed multiple of the mean scale and determine the cost of
each prescribed number moment up to constants. One code attains both
resource orders with $O(x^{-1}\log^2(1/x))$ active recovery
operators and a measure-and-prepare fallback. The short converse
splits the loss between two beam splitters and uses a sharp planar
Fourier inequality. The stronger bounds test the recovery error
against the displacement response of the code itself. We also
obtain the same fixed-dimensional multiplier for quantum-limited
amplification and determine the order for additive noise.
\end{abstract}
\maketitle

\section{How much can one mode store?}
A triangular grid protects a quantum state by separating the
displacements that act differently on it. Why should a code without
any lattice obey the same limit? The difficulty is already present
for one qubit. As loss decreases, the encoder can move to arbitrarily
high photon numbers. Even the neighborhood on which its characteristic
function stays close to one can shrink faster than the target error.

Use the Fock space $\cH$ of one oscillator with annihilator $a$ and
$N=a^*a$. The vacuum attenuator has output
$\sqrt{1-\lambda}\,a+\sqrt\lambda\,b$ with independent vacuum $b$,
where $0<\lambda<1$ is the power loss. Take $M\ge2$.
An encoder of $\C^M$ may be any normal instrument, with the oscillator
output sent through this channel and a classical record sent forward
for free. The recovery is an arbitrary normal channel depending on that
record. We allow local ancillas, discards and randomness. There is no
initial shared entanglement, quantum bypass, feedback or selection of
successful trials. Normal states may have infinite mean number. All
records are discarded when evaluating the logical channel $\cN$.

Write $\Phi=M^{-1/2}\sum_j\ket{j}\ket{j}$ and define
\[
 P=1-\bra{\Phi}(\id\otimes\cN)(\proj{\Phi})\ket{\Phi},
 \qquad D_\diamond=\tfrac12\norm{\cN-\id}_\diamond .
\]
Let $P^*$ denote the infimum of $P$ and set $\beta=2\pi/\sqrt3$.
All logarithms are natural. Constants in $\lesssim$ are absolute unless
dependencies are indicated.

\begin{theorem}[Reliability exponent]\label{main}
For loss put $x=M\lambda/(1-\lambda)$.
For a quantum-limited amplifier of power gain $g>1$ use
$x=M(g-1)/g$. For additive Gaussian displacements with variance
$s$ in each physical quadrature use $x=4Ms$.
In each case
\[
      \lim_{x\to0}x\log(1/P^*)=\beta
      \quad\text{uniformly for }M\ge2.
\]
At each fixed channel and dimension the infimum is unchanged if
we use half diamond distance or worst-input entanglement infidelity,
even if we also require an isometric encoder without a classical record.
\end{theorem}

Thus $\lambda\log(1/P^*)\to\pi/\sqrt3$ for a qubit.
The proof of Theorem~\ref{main} ends in Section~\ref{disk}.
To state the sharper result put
\[
 \mathcal B(x)=b(x)e^{-\beta/x},\qquad
 b(x)=
 \begin{cases}
 1 &\text{for vacuum loss or gain},\\
 \sqrt x &\text{for additive displacements}.
 \end{cases}
\]

\begin{theorem}[Multiplicative bound and photon cost]\label{strong}
Uniformly for $M\ge2$ and sufficiently small $x$,
\begin{equation}\label{headline}
               c\,\mathcal B(x)\le P^*\le C\,\mathcal B(x).
\end{equation}
For each fixed $A>0$, any strategy with $P\le A\mathcal B(x)$
has mean number at least $c_A M/x^2$ on the maximally mixed input,
averaging all records. For each fixed $\epsilon>0$ the probability
on this same input of a number below $c_{A,\epsilon} M/x^2$ is at most $\epsilon$
for small $x$, even after displacements chosen from the record.
Conversely, for some absolute $A_0,C_0$ each channel admits a single
isometric code of mean at most $C_0 M/x^2$ on every input and
$D_\diamond\le A_0\mathcal B(x)$, with no forward record.
For vacuum loss and gain one may prescribe any $A_0>3/2$,
allowing $C_0$ and the noise threshold to depend on $A_0$.
\end{theorem}

These quantifiers distinguish an achievable multiplier from the
cost of any feasible one. For fixed dimension we can identify
the exact coefficient and quantify the cost of approaching it.

\begin{theorem}[Optimal multiplier]\label{sharp}
Fix $M\ge2$. For vacuum loss and quantum-limited amplification,
\[
               P^*=(3/2+o(1))e^{-\beta/x}.
\]
For $A>0$ let $P_A$ denote the infimum under a mean number
constraint $AM/x^2$ on the maximally mixed input, averaged over
records. Both the lower and upper limits as $x\to0$ of
$\tfrac23 e^{\beta/x} P_A$ are strictly greater than one and have
expansion $1+\beta/(2A)+O(A^{-2})$ as $A\to\infty$.
These conclusions hold also for half diamond distance and
worst-input entanglement infidelity.
\end{theorem}

The proof first takes the small-noise limit at fixed $A$.
It does not require a Gaussian ansatz for the code or its envelope.
There is also a cost in the receiver. At bounded multiplier the
discarded light has entropy at least $\log(1/x)-O(1)$ in the
vacuum models. A decoder with only $r$ quantum Kraus operators
and an entanglement-breaking fallback needs $r\gtrsim 1/x$.
For a triangular grid with Gaussian envelope parameter
$n\sim\alpha M/x^2$ we find a transition at
$r\sim\alpha\beta/x^2$, including its limiting error profile.

The cost in mean photons understates the range of number levels
that a code must occupy. This distinction applies even to strategies
which are allowed to change the code with the noise.

\begin{theorem}[Number range and receiver size]\label{resources}
For each of the three channels put $1\le J=o(1/x)$.
If $P\le\mathcal B(x)e^J$ and the incident number on the maximally
mixed input is at most $H$ almost surely over all trials, then
\[
 x\sqrt{H/M}\ge\frac{\sqrt\beta}{2\pi}\log\frac{1}{xJ}-O(1).
\]
Conversely one isometric encoder and a deterministic recovery
for the specified channel suffice for
\[
 \begin{aligned}
 D_\diamond&\le C\mathcal B(x)e^{CJ},&
 \quad V^*(N+1)V&\le C M(xJ)^{-2} I,\\
 H&\le C M x^{-2}\log^2(2+1/(xJ)).
 \end{aligned}
\]
For loss and gain this is attainable with
$O(x^{-1}\log^2(2+1/(xJ)))$ active recovery operators.
All constants are absolute, uniformly in $M\ge2$.
\end{theorem}

Thus for some bounded multiplier the optimal ceiling has order
$Mx^{-2}\log^2(1/x)$. Even polynomial slack in the multiplier
leaves a lower limit of $\beta/(4\pi^2)$ for the ceiling divided
by this scale. The constant in the upper bound can be much larger.
Theorem~\ref{tail} quantifies how much probability must remain
above lower levels. At the weaker target $x\log(1/P)\to\beta$,
$x\sqrt{H/M}$ must diverge but may do so arbitrarily slowly,
by choosing $xJ$ tending to zero sufficiently slowly.

\subsection*{What was already known}
Gottesman, Kitaev and Preskill introduced oscillator grids
\cite{GKP}. For their geometry and performance see
\cite{Lattice,Albert,Wen}. Zheng et al.\ \cite{Near,ZHL}
analyzed transpose recovery. In particular the nearest-shell
calculation in \cite[(G38)--(G39)]{ZHL} already predicts both the
exponent and the multiplier $3/2$ for a high-energy triangular grid.
Zheng and Jiang \cite[Lemma 1, Proposition 7 and Remark 4]{ZJ}
give a rigorous achievable exponent. At fixed channel and lattice,
the vacuum limit of their proxy in (S91)--(S92) assigns weight
$\frac14 e^{-\eta|\xi|^2/(1-\eta)}$ to a nonzero dual point, with
$\eta=1-\lambda$ and $|\xi|^2=\pi|z_{\rm lattice}|^2$.
Their factor-four bound suffices by taking the energy limit
separately at each channel. Their Proposition 9 optimizes a lattice
sum. Here we bound all encoders, including ones chosen anew at each
noise level. For the Gaussian grid we evaluate the actual optimized
error in a joint limit of energy and noise.

Excluding exact transmission \cite{SS} leaves the infimum question
open. Bounds for rates above capacity \cite{Wilde} concern a different
limit. Burchards \cite[Definition 1, Lemma 1 and Theorem 1]{B}
developed continuous-variable quantum MacWilliams identities and
a Cohn--Elkies bound for conditional detection. See also
\cite{CE,Xiao}. A small recovery error averaged over one channel
need not directly control the relative detection error at each
radius. We work with the absolute squared deviation from scalar
compression. The sharp planar theorem \cite{Planar} gives a Fourier
test. A separate comparison down to $M=2$ is needed to use it.

\subsection*{How the proofs fit together}
In Sections~\ref{reduce}--\ref{short} a small part of the noise
confines a recentered signal and the remaining noise tests its
logical response. This already proves the converse exponent.
Sections~\ref{construct}--\ref{disk} give matching constructions,
operational equivalences and the exact displacement radius.

The short proof charges the full error at every displacement.
In Sections~\ref{price}--\ref{paired} we instead pair a single
error vector with a superposition of tests. The weights are the
logical responses themselves. Controlling this pairing requires
averages on long thin rectangles whose centers move as they rotate.
Sections~\ref{return} and \ref{packet} give the resulting resource
bounds. Sections~\ref{gridlimit}--\ref{peaks} study recovery.
The fixed-grid error formulas are independent of the planar theorem.
Section~\ref{hard} derives the order of the minimum hard ceiling
directly from the short argument. Section~\ref{finite} gives the
construction. Section~\ref{soft} uses the weighted tests to reach
nonzero occupation tails. Section~\ref{moments} interpolates the
resource bounds through arbitrary moments.

Sections~\ref{sharpstart}--\ref{sharpend} use the weighted bounds to
prove Theorem~\ref{sharp}. At bounded scaled mean six microscopic
regions must carry the first circle. One displacement test per
region would lose information. The full profiles instead become
boundary values on six strips, with a local derivative inequality
linking them. None of the uniform bounds requires this rigidity.

\subsection*{Research methods and AI assistance}
Abhinav Nigam set the research direction, chose the mathematical
questions and priorities, and directed adversarial tests of the results.
The work used OpenAI Codex and AI research assistants, including
GPT-6.3 Astra as identified in the author's records. The work was
substantially AI-generated, including mathematical discovery, proof construction and revision,
searches for counterexamples and prior results, programming, checking
and writing the manuscript. In particular the AI work produced the
two-port argument, the weighted tests, the grid and recovery analysis,
the number-range and tail proofs, the separated-copy examples,
and the geometric and analytic arguments for the exact multiplier.
Python integer arithmetic checks the
finite inequalities in the appendices. Numerical tests and limited
formal checks of supporting steps complement the analytical proofs.
The article has no complete formal proof or independent human verification.

\section{Two discarded ports}\label{reduce}
Write $D(z)=\exp(za^*-\bar z a)$, $z=(q+\ii p)/\sqrt2$ in physical
quadratures, and $\dm(z)=\mathrm d^2z/\pi$. Thus
$D(z)D(w)=e^{\ii\operatorname{Im}(z\bar w)}D(z+w)$.
The vacuum expectation is $e^{-|z|^2/2}$.
A vacuum amplifier has output $\sqrt g\,a+\sqrt{g-1}\,b^*$.
The complementary outputs for loss and gain can respectively be chosen as
$\sqrt\lambda\,a-\sqrt{1-\lambda}\,b$ and
$\sqrt{g-1}\,a^*+\sqrt g\,b$.
Conjugation by an input displacement is transported to the output at
the indicated amplitude gain. Cascading two vacuum devices of the same
type multiplies their power factors, as follows by combining the two
independent vacuum operators.

\subsection{Records and a repair lemma}
For standard Borel flags we use measurable normal instruments. On the
Bell input, disintegrate the joint state with respect to the probability
of the flag. Explicitly, take Radon--Nikodym derivatives of matrix
entries in a countable basis. Positivity on a countable dense rational
span and sum of diagonals one hold simultaneously almost everywhere,
giving a measurable trace-class state. Its positive square-root columns,
weighted by their squared norms and normalized off zero, give a pure
refinement. Leave the decoder unchanged. Infidelity and incident number
moments average with the actual probabilities, by linearity and monotone
truncation for positive unbounded costs.

For a normal classical register modeled by
an arbitrary abelian von Neumann algebra, restrict to the support of
its normal marginal and represent it as $L^\infty$ of the resulting
probability space. Finite partitions suffice in the limit. First
compress the joint state on the separable quantum systems to finite
rank with arbitrarily small trace error. Approximate its finitely many
$L^1$ entries by simple functions on a common partition. Conditional
expectation onto that partition is contractive, so the resulting
joint-state error tends to zero also without compression. Given each
cell one can regenerate the classical register with its conditional
marginal and run the original decoder. This coarsening preserves the
unconditional incident state exactly. For exact attainment one can
also disintegrate the decoder directly. Its adjoint on the finite list
of logical matrix units gives bounded operator fields in the countable
oscillator basis. Outside a common null set their Choi block is positive
and their diagonal sum is identity, by testing on the countable rational
span. Thus they define measurable unital completely positive maps from
the logical matrix algebra, with normal predual decoders. The preceding
state disintegration and Fubini then apply also to exact strategies.

Use $\nh{T}^2=\tr T^*T/M$ for operators with logical domain. A normalized
pure branch has the form $(I\otimes T)\Phi$, $\nh T=1$.
\begin{lemma}\label{repair}
If a trace-preserving process on the second system gives Bell error $p$,
there is an isometry $V$ with the same process giving error at most
$(1+3\sqrt2)^2p$. For any increasing nonnegative function $f$,
\[
  M^{-1}\tr V^* f(N)V \le 4M^{-1}\tr T^* f(N) T+f(M-1).
\]
\end{lemma}
\begin{proof}
Let $t_j$ be the singular values of $T$. In the Schmidt basis the norm
of the Bell projection of a purified output is at most $\sum_j t_j/M$
by the triangle inequality. Thus $M^{-1}\sum(1-t_j)^2\le2p$.
Keep the left singular vectors with $t_j\ge1/2$. Complete these to
$M$ orthonormal vectors using the orthogonal complement of the kept
vectors inside the first $M$ number levels. There are enough dimensions
even if the kept vectors extend outside those levels. On a replaced
column the error is at most $1+t_j\le3(1-t_j)$. This gives
$\nh{V-T}\le3\sqrt{2p}$, and applying the projection off the target
after the same dilation proves the assertion. On kept columns
$1\le4t_j^2$, giving the claimed form bound.
\end{proof}

\subsection{The first port confines energy}
\begin{lemma}\label{tap}
From any strategy of error $P$ at $0<x<1/2$ one obtains an isometric
code of error $p\lesssim P$ at $y=x(1-x)$ with
\begin{equation}\label{cost}
 \tr V^*(N+1)V/M\lesssim M/x^2.
\end{equation}
\end{lemma}
\begin{proof}
For loss, tap power $b_0=\lambda x$ first and leave loss
$(\lambda-b_0)/(1-b_0)$ for the second device. For gain, amplify first
by $g_1=1+(g-1)x$, leaving gain $g/g_1$. Direct substitution gives
$y$ in both cases. Heterodyne the first discarded port in this proof.
Use the coherent outcome corresponding to the environment displacement
caused by input displacement $w$, namely $\sqrt{b_0}w$ for loss and
$\sqrt{g_1-1}\,\bar w$ for gain. Recenter the first signal output by
undoing its corresponding displacement. Its known effect can be restored
after the second channel, just before the old decoder.

The resulting Kraus density relative to $\dm(w)$, up to a scalar phase, is
\[
 A D(-w),\qquad A=\sqrt b\,(1-b)^{N/2},\qquad
 b=b_0\ \text{or}\ b=(g_1-1)/g_1 .
\]
Indeed displacement covariance reduces this to vacuum projection at
outcome zero. On level $n$ this projection has coefficient
$(1-b_0)^{n/2}$ for loss and $g_1^{-(n+1)/2}$ for gain, from the binomial
split and the two-mode squeezing expansion, respectively. The latter
coefficient follows also by disentangling the squeezer into pair creation,
$g_1^{-(N_a+N_b+1)/2}$, and pair annihilation, in that order.
The square roots of the two outcome Jacobians are $\sqrt{b_0}$ and
$\sqrt{g_1-1}$.

Weyl orthogonality gives, for every unit input density $\rho$,
\[
 \int A D(-w)\rho D(w) A\dm(w)=A^2 .
\]
For rank one this follows by Fourier Plancherel in $p$ and translation
in $q$ applied to matrix coefficients. Sum by positivity. Hence the
mean of $N+1$ after recentering is $1/b\lesssim M/x^2$ even on
infinite-energy inputs. The average decoded infidelity is still $P$
because ignoring the heterodyne measurement restores the original
experiment. Markov's inequality selects a single refined branch and
outcome with normalized error at most $4P$ and cost at most $4/b$.
If $P=0$ the error vanishes almost surely. Apply Lemma~\ref{repair}.
Selection constructs a new isometry for a different noise parameter.
The original decoder never receives either port.
\end{proof}
\begin{figure}[ht]
\centering
\[
\begin{array}{ccccc}
 \text{arbitrary preparation}&\longrightarrow&\text{weak tap}
 &\longrightarrow&\text{remaining channel}\ \longrightarrow\ \text{recovery}\\
 &&\downarrow&&\downarrow\\
 &&\text{coherent outcome}&&\text{Weyl test}\\
 &&\downarrow&&\downarrow\\
 &&E_1=O(M/x^2)&&L(u)\le 8p\,e^{|u|^2/y}
\end{array}
\]
\caption{Two uses of the environment in a proof about one channel.
The first port selects a finite-energy code after recentering.
The second tests how much of the input's logical information
leaks into the environment. Neither vertical path reaches the physical decoder.}
\end{figure}

\subsection{The second port tests compression}
For an isometry at parameter $y$, dilate the entire process through
recovery to an isometry $J$ into logical output, decoder ancilla and
untouched discarded port. The Bell projection gives a unit vector $\xi$
on the two latter spaces such that $J_0v=v\otimes\xi$ and
$\nh{E}^2\le2p$ for $E=J-J_0$.
Use scaled displacements $u=\sqrt M z$ and write
\[
 W(u)=V^*D(u/\sqrt M)V,\quad \phi(u)=\tr W(u)/M,\quad
 F=|\phi|^2,\quad L(u)=\nh{W(u)-\phi(u)I}^2 .
\]
If $\cD_u$ acts on the discarded port by $D(u/\sqrt{M\lambda'})$
for remaining loss $\lambda'$, or $D(-\bar u/\sqrt{M(g'-1)})$ for
remaining gain $g'$, then
\begin{equation}\label{test}
 J^*\cD_u J=e^{-|u|^2/(2y)}W(u),\qquad
 J_0^*\cD_u J_0=\psi(u)I,\qquad \psi(u)=\bra{\xi}\cD_u\ket{\xi}.
\end{equation}
These are ordinary vacuum characteristic functions. In the second
formula the identity on the decoder ancilla is implicit. Subtracting
the two compressions, using both isometries and projecting off scalars
gives
\begin{equation}\label{est}
 L(u)\le8p\,e^{|u|^2/y},\qquad
 |\psi(u)-e^{-|u|^2/(2y)}\phi(u)|\le2\sqrt{2p}.
\end{equation}
There is no lower bound on a conditional acceptance probability here.

\section{A planar inequality for every isometry}\label{lp}
Use the symplectic transform
$\widehat h(w)=\int h(z)e^{w\bar z-\bar w z}\dm(z)$.
Let $\ell=\sqrt\beta$. We invoke the sharp planar theorem
\cite{Planar} in exactly the following form. There exists a real radial
Schwartz function $H$ satisfying
\begin{equation}\label{input}
 H(0)=\wh(0)=1,\qquad \wh\ge0,\qquad H(z)\le0\quad(|z|\ge\ell).
\end{equation}
Use the radius-one certificate $f$ of \cite{Planar} with
$f(0)=2/\sqrt3$ and $\widehat f(0)=1$, in the Euclidean convention
with exponent $-2\pi\ii\,\xi\cdot z$. Radial averaging preserves
these values and the signs. For the radial choice take
$H(z)=(\sqrt3/2)f(z/\ell)$. Then
$\wh(w)=\widehat f((\ell/\pi)(-\operatorname{Im}w,\operatorname{Re}w))$
since $(\sqrt3/2)\ell^2/\pi=1$.

\begin{lemma}[Strict comparison]\label{comparison}
For every $H$ in \eqref{input},
\[
 \wh(\ell r/M)-H(\ell r)\ge r^2/200,\qquad 0\le r\le1,\quad M\ge2 .
\]
\end{lemma}
The proof in Appendix~\ref{cert} uses two vanishing triangular shells.
Fix one such $H$. For $0\le d\le d_0$ sufficiently small let
$\alpha=1+d$, $B=\alpha\beta$, $h(u)=H(u/\sqrt\alpha)$ and
$k(u)=\widehat h(u/M)-h(u)$. Then
\begin{equation}\label{surplus}
 k\ge0,\qquad k(u)\gtrsim d+|u|^2\quad (|u|\le r_0),
 \qquad h_+(u)\lesssim(B-|u|^2)_+
\end{equation}
for a fixed $0<r_0<1$. In fact at $|u|=\sqrt\alpha\,\ell r$ the first
term is $\alpha\wh(\alpha\ell r/M)$. Changing the argument in
Lemma~\ref{comparison} costs $O(dr^2)$ by the bounded Hessian and zero
gradient at zero. The extra multiplier contributes at least $d/2$ near
zero. Outside the test disk the signs suffice. Continuity, the shell
zero $H(\ell)=0$ proved below and bounded derivative give the last bound.

Let $R=VV^*/M$. In unscaled coordinates,
$F(\sqrt M z)=|\tr R D(z)|^2$ and
\[
 L(\sqrt M z)+F(\sqrt M z)= M\tr R D(z)R D(-z).
\]
The trace on the right is the symplectic transform of $|\tr R D|^2$,
by Weyl Plancherel for $R$ and $D(z)R D(-z)$.
Both functions are even and integrable, with unscaled integrals $1$
for the trace and $1/M$ for the squared characteristic. This also
follows by summing the rank-one orthogonality identity. Consequently
\begin{equation}\label{lpidentity}
 \int k(u) F(u)\dm(u)=\int h(u)L(u)\dm(u).
\end{equation}
Indeed the factor $M$ disappears on changing planar measure and the
frequency argument becomes $u/M$. Pairing with the Schwartz test is
absolutely justified. Equation~\eqref{lpidentity} is the
two-point identity of \cite{B} in our units.

For later use let $S=\int_{|u|\le r_0}F(u)\dm(u)$ and
$E_1=\tr R(N+1)$. If $E_1$ is finite then
\begin{equation}\label{S}
 S\gtrsim M/E_1 .
\end{equation}
To see this, the generator of $D(te^{\ii\theta})$ has second moment at
most $4E_1$ by the ladder relations. The bound $\cos t\ge1-t^2/2$
gives $\operatorname{Re}\phi(u)\ge1-2E_1|u|^2/M$.
Also $E_1\ge(M+1)/2$, by filling the first $M$ levels under
$R\le I/M$. Integrate on a sufficiently small multiple of this scale.

\section{A short proof of the converse exponent}\label{short}
Apply Lemma~\ref{tap} and set $d=x$. By \eqref{S}, $S\gtrsim x^2$.
Equations~\eqref{surplus}, \eqref{lpidentity} and \eqref{est} yield
\begin{equation}\label{shortbound}
 x^3\lesssim x S\lesssim P\int_0^B (B-v)e^{v/y}\dd v
 \le P y^2 e^{B/y}\lesssim P x^2 e^{\beta/x}.
\end{equation}
Here radial measure is $\dd v$ for $v=|u|^2$ and
$B/y=\beta/x+2\beta/(1-x)$. This proves
$P\gtrsim x e^{-\beta/x}$. The test at zero alone could miss an
arbitrarily extended code. The first port supplies precisely the
polynomial amount of mass needed to prevent that escape.

\section{Triangular grids with a finite envelope}\label{construct}
We give a direct version of the achievable bound. In particular this
derivation does not require uniform convergence in the high-energy
asymptote of \cite{ZJ}. For $\Lambda$ a triangular lattice of complex
area $\pi/M$, its squared minimum is $\beta/M$. Its symplectic
commutation dual is $M\Lambda$. The shell sum
\begin{equation}\label{shell}
 Q(t)=\sum_{\xi\in\Lambda\setminus\{0\}}e^{-M|\xi|^2/t}
      =6e^{-\beta/t}+O(e^{-3\beta/t})
\end{equation}
is uniform for small $t$, by counting $j^2+jk+k^2$ with $j,k$ integers.
There are at most $16n$ representations at level $n\ge1$ since
$j^2+k^2\le2n$, and level two is absent modulo three.

\begin{prop}\label{upper}
For vacuum loss or quantum-limited amplification, let $n\ge1$ and
suppose $t=x+(M+x)/n$ is sufficiently small. There is an
isometric grid code, with a recovery requiring no classical flag, such
that $D_\diamond\lesssim e^{-\beta/t}$. Its mean of $N+1$ on every
input is $O(n)$. For each fixed integer $p\ge1$ its $p$th moment of
$N+1$ is $O_p(n^p)$. Cutting off above $T$ and orthonormalizing adds
at most $O(e^{-T/(8n)})$ to the half diamond error bound for $T/n$
large enough.
At unlimited energy the upper bound can be taken to be
$(3/2+o(1))e^{-\beta/x}$ as $x\to0$.
\end{prop}

\subsection{From combs to ordinary codewords}
Use the ideal GKP column $V_0$ of tempered distributions with ambiguity
distribution
\begin{equation}\label{comb}
 V_0^*D(z)V_0=\sum_{\xi\in\Lambda}W_\xi\delta_\mu(z-\xi),\qquad
 W_0=I,\quad W_{-\xi}=W_\xi^*,\quad W_\xi\ \text{unitary}.
\end{equation}
Here $\delta_\mu$ has unit mass in the normalized measure. To check
this identity, start with the square lattice in physical coordinates,
step $a_0=\sqrt{2\pi/M}$ and period $b_1=Ma_0$. Take combs
$\sqrt{b_1}\sum_{k\in\mathbb Z}\delta(q-a_0 j-b_1 k)$ for
$0\le j<M$. Form the tensor products in two position variables,
pass to difference and midpoint, and Fourier transform in the
midpoint. A position difference $a_0 l$ selects a cyclic permutation.
The sum over common translations gives momentum spikes at
$2\pi k/b_1$ with coefficient $2\pi/b_1$ times a unit phase.
The comb normalization leaves $2\pi$, as required for
$\dd q\dd p/(2\pi)$. A fixed area-preserving linear deformation takes
the square to the triangular lattice. In one mode it is symplectic,
so the metaplectic change of variables transports \eqref{comb}
\cite{Folland}. The $M^2$ representatives modulo $M\Lambda$ are the
logical shift and clock matrices up to phases.

Let $\tau_n$ have number probabilities $n^k/(n+1)^{k+1}$.
The operator $\sqrt{\tau_n}$ has a Schwartz kernel by the
Hermite expansion with geometric coefficients. Put
$U=\sqrt{\tau_n}V_0$, $G=U^*U$ and $V=UG^{-1/2}$.
With $b_n=n+1/2$, $a_n=\sqrt{n(n+1)}$, the exact formula is
\begin{equation}\label{thermal}
 U^*D(z)U=\sum_{\xi\in\Lambda} W_\xi
 e^{-b_n(|z|^2+|\xi|^2)+2a_n\operatorname{Re}(z\bar\xi)} .
\end{equation}
Indeed test \eqref{comb} against the Weyl coefficient of
$\sqrt{\tau_n}D(z)\sqrt{\tau_n}$, which is its trace against $D(-\xi)$.
Vectorizing $\sqrt{\tau_n}$ gives the normalized vector
$(n+1)^{-1/2}\sum_k(n/(n+1))^{k/2}\ket{k,k}$.
It is the two-mode squeezed vacuum with coefficients
$\sqrt{n+1},\sqrt n$ in the mode transformation. Pull back
$D(z)\otimes D(-\xi)^{\mathrm T}=D(z)\otimes D(\bar\xi)$
and take the two vacuum expectations to obtain the displayed Gaussian.
All distribution pairings here have Schwartz tests. In particular
$\op{G-I}\le Q(M/b_n)$.

\subsection{Factoring the complementary state}
Write $l=\lambda$ for loss or $l=g-1$ for gain. The following table gives
the mean $m$ of a comparison environment, the rescaling $a$, and
the coefficient $k$.
\[
\begin{array}{c|c|c|c|c}
 &m&a^2&k&\zeta_\xi\\ \hline
 \text{loss}&ln&(n+1)/(ln+1)&(1-l)n/(ln+1)&\xi\\
 \text{gain}&l(n+1)&n/(l(n+1)+1)&g(n+1)/(l(n+1)+1)&-\bar\xi
\end{array}
\]
In both rows $M/k\le t$. Define $\omega=I/M\otimes\tau_m$ on the
reference and discarded mode, and put
\[
 K=\sum_{\xi\ne0}c_\xi W_\xi^{\mathrm T}\otimes D(-a\zeta_\xi),
 \qquad c_\xi=e^{-k|\xi|^2/2},\qquad d_*=\sum_{\xi\ne0} c_\xi .
\]
This is a self-adjoint norm-convergent series. The unnormalized state
on these systems for $U$ is exactly $\sqrt\omega(I+K)\sqrt\omega$.
Indeed its operator-valued characteristic at $v$ is the transpose
of \eqref{thermal} divided by $M$, evaluated at $\sqrt l\,v$ or
$-\sqrt l\,\bar v$ and multiplied by the vacuum factor
$e^{-(1-l)|v|^2/2}$ or $e^{-g|v|^2/2}$. The same Gaussian computation
for the sandwich gives the identical expression, since
$a_m a=\sqrt l\,a_n$ and $b_m a^2+k/2=b_n$.
Injectivity follows by testing each reference entry. This calculation
uses equal signs on the two thermal square roots and a single
displacement between them.

For the normalized code the state is $\sqrt\omega(I+K')\sqrt\omega$
where $I+K'=B_0(I+K)B_0$, $B_0=(G^{-1/2})^{\mathrm T}\otimes I$.
Here $\op{G-I}\le d_*$ and
$\op{K'}\le2d_* /(1-d_*)$ for small $t$, so all inverses exist.
The reference marginal is $I/M$, equivalently
$(\id\otimes\tau_m)(K'^{\mathrm T})=0$ where the state acts by
expectation and transposition is in the product basis.

\subsection{A recovery bound without a dimension factor}
Start with $\Phi$ times the canonical purification of $\tau_m$.
Apply $I+H_0=\sqrt{I+K'^{\mathrm T}}$ on the two purifying factors,
namely logical output and the copy of the environment. This purifies
the required reference--environment state by the matrix identity for
vectorization. It is obtainable from the signal output by an isometry
on the Schmidt support, since both purifications have the same
reduction. Extend that isometry using an additional unused ancilla and
discard all but the logical output. This defines a normal recovery,
regardless of the ranks of the two reductions.

Write $\mathcal E=\id\otimes\tau_m$ on the purifying factors and
$B_1=\mathcal E(H_0^2)=-2\mathcal E(H_0)$. The effective channel minus
identity is
\[
 \rho\longmapsto \tr_2 H_0(\rho\otimes\tau_m)H_0
                 -(B_1\rho+\rho B_1)/2 .
\]
The completely positive term has diamond norm $\op{B_1}$ by its
Stinespring factor, and the other term has norm at most $\op{B_1}$.
Functional calculus gives
\begin{equation}\label{upperD}
 D_\diamond\le\op{B_1}\le
 \frac{\op{\mathcal E((K'^{\mathrm T})^2)}}{(1+\sqrt{1-\op{K'}})^2}
 \lesssim d_*^2\lesssim e^{-\beta/t}.
\end{equation}
For the last assertion of the proposition let $n\to\infty$ at fixed
$M$ and fixed channel. Now $G\to I$ and $d_*\to Q(2x)$.
In the numerator one may replace $K'$ by $K$ at vanishing norm cost.
In the double sum, nonopposite lattice points have vanishing thermal
expectation since $m\to\infty$ and $a$ tends to a positive limit.
Opposite points give the identity. Dominated convergence, using a
fixed summable Gaussian for all large $n$, gives $Q(x)I$ for the
expected square. Thus the limiting upper bound is
$Q(x)/(1+\sqrt{1-Q(2x)})^2$. Take the infimum first at each channel
and then use \eqref{shell}. This argument bounds a receiver and does
not identify its exact error.

\subsection{Photon costs}
For $n\ge1$ the ratio of the level-$j$ probabilities of $\tau_n$ and
$\tau_{2n}$ is at most $2e^{-j/(4n)}$ by the geometric formula.
The Gram matrices for both parameters have uniformly bounded norm and
bounded inverse. Thus the compressed tail operator above $T$ has norm
$O(e^{-T/(4n)})$ and the moment bounds follow as well. Projection and
polar normalization change the isometry in operator norm by
$O(e^{-T/(8n)})$, which also bounds the change in half diamond distance
by purification and contraction. This proves Proposition~\ref{upper}.
In particular $n=M f(x)/x$ for arbitrarily slowly diverging $f$
suffices for the exponent, while $n=M/x^2$ suffices for a constant
factor times the leading exponential. A sufficient hard cutoff in the
latter case is $O(M/x^3)$. These are sufficient budgets, with the
complexity of the recovery unpriced.

\subsection{A finite example}
For a qubit at $\lambda=.1$ and $n=50$ we get $t=4/15$.
With $q=e^{-\beta/(2t)}$, shell counting gives
$d_*\le6q+16q^3(3-2q)/(1-q)^2<.00668$.
Thus $\op{K'}<.01346$, and \eqref{upperD} bounds the half diamond
error by $4.6\cdot10^{-5}$. The mean number is below $150$ on every
input. Use $2\sup_{j\ge0} j e^{-j/200}=400/e$ and the Gram ratio
$\op{G_{100}}\op{G_{50}^{-1}}<1.01$, with subscripts denoting
envelope means. The bound is conservative. For comparison the bare
levels zero and one with identity readout give Bell infidelity
$1-(1+\sqrt{.9})^2/4>.05$. Even the grid estimate would require
additional half diamond error below $5.4\cdot10^{-5}$ to certify
a total below $10^{-4}$ by simple addition. This is a model budget,
with no claim of a circuit realizing the recovery.

\section{What happens to the record?}\label{metrics}
Let $P_{\rm w}$ be the supremum over input states of one minus
entanglement fidelity, using an arbitrary purification. Testing the
purification projector gives $P\le P_{\rm w}\le D_\diamond$. For any
fixed physical channel, if an independent forward key may be used and
discarded, all three infima agree. Indeed average the effective
channel under conjugation of its input and inverse conjugation of its
output by the $M^2$ shift--clock unitaries. Their Bell images are
orthonormal and the conjugation characters are distinct even at
composite $M$. The average kills all off-diagonal Bell entries and
preserves $1-P$. The resulting channel is the identity with weight
$1-P$ plus other Weyl conjugations of total weight $P$. Convexity
proves $D_\diamond\le P$ for this channel. These facts about stochastic
channels and twirling are established \cite{Graydon}. Picozzi
\cite{Picozzi} handles the distinct optimization of worst-input
entanglement infidelity versus diamond distance by final correction
in finite dimensions.

The twirl preserves the average incident state on the maximally mixed
input, an input-independent support cap, and every preexisting
all-input bound on every branch. It even converts an averaged
mixed-input energy constraint into the same bound on every input
after averaging the key. It need not do so conditionally. For
$e^{\ii\theta Z}$ on a qubit, the hidden twirl gives
$D_\diamond=\sin^2\theta$, whereas outputting the key against an
independent ideal key gives $|\sin\theta|$ by the flagged Bell test
and the unitary distance formula. An observer allowed to adapt the
input to the key likewise need not see the averaged guarantee.

\begin{prop}\label{flag}
Suppose the oscillator channel $\mathcal T$ satisfies
$\mathcal T\circ\operatorname{Ad}_{D(t)}
=\operatorname{Ad}_{D(ct)}\circ\mathcal T$ for real $t$ and some
fixed real $c\ne0$. At fixed $M$ and unlimited energy, the effective
logical channels obtainable with forward flags and those obtainable
with an isometric encoder and no flags have equal diamond closures.
\end{prop}
\begin{proof}
Reduce to finite classical records by the partition argument of
Section~\ref{reduce}. Refine each encoding map into countably many
Kraus operators, using a spectral decomposition of its trace-class
Choi state. Keep finitely many, and restore trace preservation by
adding a Kraus operator with square equal to the missing effect, with
arbitrary decoding on that outcome. The missing effect tends to zero
in norm in fixed dimension, so the diamond cost is at most twice its
norm. We have reduced to finitely many $A_j$ with $\sum A_j^*A_j=I$.

Set $U_R=\sum_jD(jR)A_j$ for $R\to\infty$. Its Gram matrix tends to
identity because translates tend weakly to zero (approximate both
wavefunctions by compactly supported ones). Thus
$U_R(U_R^*U_R)^{-1/2}$ is asymptotically equivalent in operator norm.
On the output, project onto disjoint position intervals centered at the
known translated positions, of radius one third of their spacing.
Undo the translation and use the corresponding decoder. Include a
replacement on the complement.

For precision, dilate the physical channel. On the Bell input the
$j$th translated summand has norm outside its designated interval
tending to zero by covariance and strong convergence of the recentered
projections to identity. Replace each summand by its projection in
the joint vector at vanishing total norm cost. Interval measurement
then kills all cross terms exactly. Removing the projections separately
in the resulting mixture costs another vanishing trace norm. This
proves Choi convergence and hence diamond convergence at each fixed
$M$. The limit need not be attained. The reverse inclusion is immediate.
\end{proof}

This proves the operational assertion of Theorem~\ref{main}. The displacement spacing in
Proposition~\ref{flag} can be arbitrarily expensive. Proposition~\ref{upper}
requires no such spacing. Under fresh uses with independent environments,
telescoping bounds the half diamond error of $k$ logical steps by
$k D_\diamond$, also with intervening channels. For independently
twirled identical steps $1-(1-P)^k$ suffices, since the all-identity
event alone gives an ideal circuit. Neither assertion is a threshold
theorem for correlated hardware.

\section{Exact displacement correction and additive noise}\label{disk}
\begin{theorem}\label{exact}
The supremal radius in the complex $z$ coordinate of a closed disk of
displacements admitting one common exact recovery is $\ell/(2\sqrt M)$.
Every smaller disk has a finite-mean code. No normal strategy attains
the endpoint.
\end{theorem}
\begin{proof}
Apply an exact strategy to uniform disk noise. Almost every pure
refined branch must have zero Bell error, hence its input marginal
on the reference is $I/M$ and it defines an isometry. On one such
branch the same decoder works for almost every shift and thus for
all by trace-norm continuity. Its Stinespring isometry maps the
shifted code to the logical input times a fixed syndrome vector for
each shift. Cross products force scalar compression throughout the
difference disk \cite{KL}. At the claimed endpoint this gives $L=0$
on $|u|\le\ell$. Equation~\eqref{lpidentity} with $d=0$ then has
nonpositive right side but strictly positive left side, by
Lemma~\ref{comparison}, continuity and $F(0)=1$.

Conversely let $A_w=\int w^{-1}f(z/w)D(z)\dm(z)$ for a smooth
unit $L^2(\mu)$ function supported inside the unit disk. Its kernel
is Schwartz by Fourier inversion in momentum and the difference
coordinate. Insert \eqref{comb} into
$V_0^* A_w^*D(z) A_w V_0$. Only lattice points within $2w$ of $z$
contribute. At zero the sole coefficient is $\int |f|^2\dm=1$,
and for $|z|<\ell/\sqrt M-2w$ only the scalar term is possible.
Choose $w$ for the desired difference disk. A common isometry on the
span of the errored words sends each word to its logical label times a
syndrome with the scalar Gram kernel. Equality of Gram matrices makes
this well defined on finite sums and on their closure. Discard the
syndrome and extend by replacement on the complement.
\end{proof}

The supremal \emph{detection} radius is twice as large by the same
Gram argument. For a related construction of Schwartz subspaces with scalar polynomial
moments see Ma \cite[Theorem 3]{Ma}. A fixed Fock cutoff makes every compressed entry a
Gaussian times a polynomial. Scalarity on an open disk would then
extend to the whole plane, contradicting Weyl injectivity on a pair
of different codewords.

\begin{cor}
For additive displacements of density $s^{-1}e^{-|z|^2/s}$ relative
to $\mu$ (variance $s$ in each physical quadrature), put $x=4Ms$.
Then $x\log(1/P^*)\to\beta$.
\end{cor}
\begin{proof}
The tail outside the exact disks gives the upper bound
$P^*\le e^{-\beta/x}$. For the converse,
split off variance $s_0=sx$ first, leaving parameter $x(1-x)$.
This first displacement channel has Kraus density
$D(w)A D(-w)$ with $A=\sqrt b(1-b)^{N/2}$ and
$b=4s_0/(1+s_0)^2$. Indeed the Weyl coefficient of $A$ is
$s_0^{-1/2}e^{-|z|^2/(2s_0)}$ by the geometric thermal trace.
Plancherel in $w$ gives the required displacement density.
Undo the left displacement and compensate downstream as in
Lemma~\ref{tap}. Since $b\asymp x^2/M$, the same selection
and repair give \eqref{cost} and error $p\lesssim P$ at $y=x(1-x)$.

For clarity write $x$ temporarily for the remaining parameter. Put
$U_a=D(a/\sqrt M)$, and let $J_a$ be the isometry after encoding,
shift by $U_a$ and a common recovery dilation. The Gaussian density
of $a$ is $g(a)=(4/x)e^{-4|a|^2/x}$ relative to $\mu$.
The Bell projection of the vectorization of $J_a$ gives an
\emph{unnormalized} product map $B_a=I\otimes\xi_a$. Write
$E_a=J_a-B_a$, $p_a=\nh{E_a}^2$. Thus $\int g p_a\dm=p$.
Up to phase $J_a^*J_{a+u}=W(u)$. Subtract $B_a^*B_{a+u}$
and expand the difference in two terms, each containing one residual
and one contraction. Hence $L(u)\le 2(p_a+p_{a+u})$.
Integrate against $\min(g(a),g(a+u))$. Its integral equals
$\operatorname{erfc}(|u|/\sqrt x)$ by the Gaussian half-space formula.
This is at least a constant times $\sqrt x\,e^{-|u|^2/x}$ on the
disk $|u|\le3$ by integration over an interval of length
$(1+|u|/\sqrt x)^{-1}$ at the lower limit.

Thus \eqref{est} holds there with an extra factor $C/\sqrt x$
in the first inequality. Restoring $y$ and repeating
\eqref{shortbound} gives $P\gtrsim x^{3/2}e^{-\beta/x}$.
\end{proof}

\section{The multiplicative question}\label{price}
The short proof loses a power of the noise strength. A recovery
with small error must pass all the displacement tests at once.
We will choose their relative phases and amplitudes so that they
add coherently on the left of the inequality. On the right, two
transverse pieces of the displacement response will control how
often a large cost can recur.

In the estimates for isometries $x$ is the parameter of the channel \emph{after} any
localization. It is the original parameter if the input is already an
isometry. Let $P_e^*$ be the
infimum with tracial mean of $N+1$ at most $Me$, averaged over records.
\begin{cor}\label{frontier}
For $e\ge e_0$ and small $x$ one has, with absolute positive constants,
\[
 c\exp\!\left(\frac{c'}{x\sqrt e}\right)
 \ \le\frac{P_e^*}{\mathcal B(x)}\le\
 C\exp\!\left(\frac{C'}{x\sqrt e}\right).
\]
The upper holds also with a worst-input budget and half diamond
distance. For exact displacement correction with
$\Delta=\beta-4Mr^2\downarrow0$ the optimal tracial mean is of order
$M/\Delta^2$.
\end{cor}

The upper bound in
the corollary requires a different packet from the Gaussian in
Section~\ref{construct}. No bound on the last occupied level is assumed.

\subsection{Work with one isometry}
Use $W,\phi,F,L$ of Section~\ref{reduce} and denote $W-\phi I$ by
$T$. Matrices have Hilbert norm $\nh{\cdot}$. Let $p$ be the error
of the given decoder. For all three models,
\begin{equation}\label{interior}
 L(u)\lesssim b(x)^{-1}p\,e^{|u|^2/x}\qquad (|u|\le 3).
\end{equation}
For vacuum devices this is \eqref{est}. The additive version was
proved in Section~\ref{disk}.

Fix a small $0<b_0<r_0$ and write
$m=\int_{|u|\le b_0}F\dm$. We use \eqref{S} also on this smaller disk.
Indeed for $|u|^2\le b_0^2 M/(8E_1)$ we have $|u|\le b_0$
and $\operatorname{Re}\phi\ge 3/4$. Thus
\begin{equation}\label{smalldisk}
 m\ge9 b_0^2 M/(128E_1)\qquad (E_1<\infty).
\end{equation}
We will prove
\begin{equation}\label{single}
 p\gtrsim_a b(x)\left(\frac{\sqrt m}{x}\right)^{3/2}
     \exp\!\left(-\frac{\beta-\kappa\sqrt m}{x}\right)
       \qquad(m\ge a x^2),
\end{equation}
where $a>0$ is arbitrary and fixed and $\kappa>0$ is absolute.
Smallness thresholds may depend on $a$.

\section{Why one narrow direction is insufficient}\label{local}

Use $\sigma(u,v)=\operatorname{Im}(u\bar v)$ and the transform
$\mathcal F f(z)=\int f(u)e^{2\ii\sigma(z,u)}\dm(u)$. In these
symplectic coordinates a patch narrow in its radial direction
gives a long \emph{tangential} rectangle.

\subsection{The two sides of the first shell}
For $h_A(u)=H(A^{-1}u)$ and $A$ close to the identity with determinant
$\alpha>0$, the surplus at $u=Av$ is
$\alpha\wh(\alpha v/M)-H(v)$ since
$\sigma(Av,Aw)=\alpha\sigma(v,w)$. For $\alpha\ge1$ the proof of
\eqref{surplus} applies. For $\alpha<1$ the negative part is at most
$C(1-\alpha)$ and confined to $B_{b_0}$, by the strict gap away
from zero and the signs outside the ellipse. This holds for any fixed
sufficiently small $b_0$ on taking $A$ close enough.
The identity \eqref{lpidentity} holds for \emph{any} column operator
in place of $V$, with both sides homogeneous of degree four.
Only the formula for the trace of two translates was used.

Differentiating Poisson summation on the self-dual triangular lattice
at dilation one gives $6\ell H'(\ell)=-2$. Noncentral values vanish
by the signs. All noncentral derivatives on the transform side and
all but the first shell derivatives on the original side vanish by
local extremality. Schwartz decay justifies differentiation.

Take $0<d\ll1$, $R=\sqrt{\beta-d}$, and define
\[
 Z=\int(R^2-|u|^2)_+ L(u)\dm(u),\qquad B=dm+Z .
\]
Using $A=(R/\ell)I$, the positive contribution to $\int h_A L$
is at most $CZ$. The negative part of the surplus costs at most
$Cdm$. The first derivative just computed controls the exterior
contribution on a small fixed collar. Also
$G=F+L$ is nonnegative and positive definite by the trace formula.
The same holds for $F$ by Fourier inversion since $G\ge0$.
The integral of either over any fixed-radius ball is at most a
constant times $m+Z$, uniformly in its center.
Indeed convolve with a nonnegative bump autocorrelation supported
in $B_{b_0}$ and positive near zero. The convolution is maximized
at zero by Fourier positivity. Cover the ball by finitely many
translates. Consequently for some fixed $\rho>0$,
\begin{equation}\label{collar}
 \int_{||u|-\ell|\le\rho} (d+||u|-R|)L(u)\dm(u)\lesssim B .
\end{equation}
The interior term uses $Z$ directly. The additional $d$ term uses
the local bound for $G$, including mass directly on the boundary.

\subsection{Localize the columns without normalizing them}
Fix $\tau>0$ much smaller than $b_0,\rho$, then restrict $d$
to be sufficiently small depending on $\tau$. Use
$f\in C^\infty_c(B_\tau)$ real, nonnegative and of unit $L^2(\mu)$
norm. Set
\[
 V_z=\int f(v)e^{2\ii\sigma(z,v)}U_v V\dm(v),\quad
 q_z=\nh{V_z}^2,\quad U_v=D(v/\sqrt M).
\]
Plancherel gives $\int q_z\dm(z)=1$. Use subscript $z$ for the
compressions and scalar and traceless parts for $V_z$. In particular
\[
 W_z(s)=\int e^{2\ii\sigma(z,w)}K(s,w)W(s+w)\dm(w),
\]
where $K(s,w)$ is the integral of $f(v)f(v+w)$ times the Weyl phase
of $U_{-v}U_s U_{v+w}$, in $\mu(v)$. It vanishes for $|w|>2\tau$,
is uniformly smooth for $|s|\le 4$, and has modulus at least $1/2$
for $|w|\le c_\tau$ there. At $w=0$ the phase differs from one by
$O(\tau)$ uniformly in $M$. The same formulas hold for $\phi_z,T_z$.
Define
\[
 A(z)=\|\phi_z\|_{L^2(B_{b_0})},\quad
 I(z)=\left(\int_{|s|\le\ell-3\tau}\nh{T_z(s)}^2\dm(s)\right)^{1/2}
       +\nh{T_z(0)} .
\]
We have $A\lesssim q_z$, $\int A^2\gtrsim m$ and
$\|I\|_2+\|I\|_\infty\lesssim\epsilon$ if
$\nh{T(s)}\le\epsilon$ on $B_{\ell-\tau}$.
For the lower bound integrate $|K(s,w)|^2 F(s+w)$ over both variables
and retain $|s+w|\le b_0/2$, $|w|\le\min(c_\tau,b_0/2)$.
Positive definiteness of $F$ gives the local comparison as for $G$.
The error bounds use Plancherel and direct integration on fixed supports.
For the noisy problem, keep the radius free for now. Put
\[
 d\ge a x,\qquad K_d=p e^{(\beta-d)/x}/b(x)
\]
for an arbitrary fixed $a>0$. Use only $d$ below a small absolute
constant. We will prove
\begin{equation}\label{free}
                 B\le C d^3+C_a x^3 K_d^2
\end{equation}
with the first constant independent of $a$. If $K_d>x^{-4}$ this
is immediate from $G\le1$. Otherwise \eqref{interior} gives
$\epsilon=e^{-c/x}$ on the required disk for sufficiently small $d$.
For exact compression up to $R$ one can simply set $\epsilon=0$.

For each axis $n$ choose the ellipse map that contracts along $n$ by
$1-6\tau/\ell$ and expands across by $1+8\tau/\ell$.
Its determinant exceeds $1+c\tau$, while its radial boundary in the
double cone of half-angle $1/4$ about $n$ is below $\ell-3\tau$.
Indeed its first-order radial change is
$\tau(-6\cos^2\theta+8\sin^2\theta)$, uniformly up to $O(\tau^2)$.
Apply \eqref{lpidentity} to $V_z$ and this ellipse.
Partition $\ell-3\tau\le |s|\le\ell+8\tau$ into a fixed finite number
of sectors $S_i$ of angular width at most $1/32$. With
$F_i(z)^2=\int_{S_i}\nh{T_z(s)}^2\dm(s)$ this gives
\begin{equation}\label{angular}
 A(z)\lesssim I(z)+\sum_{i\ {\rm away\ from}\ n} F_i(z).
\end{equation}
Include every sector meeting the complement of the double cone.
Every included direction is separated from $n$ modulo $\pi$
by at least $1/5$. Constants may depend on the fixed $\tau$.
Taking $n$ through the center of the largest sector at each $z$
shows
\[
 A(z)\lesssim I(z)+\sum_{i\pitchfork j}\sqrt{F_i(z)F_j(z)}
\]
where $\pitchfork$ requires angle at least $1/8$ modulo $\pi$
throughout the pair.

\subsection{Two transverse pieces}
Split the integral defining $T_z(s)$ on these sectors according to
$||s+w|-R|\le d$ and successive doubled widths up to the end of its
support, writing $t=d,2d,4d,\ldots$ for outer widths.
Let $F_{i,t}$ be the sector norm of the resulting piece, so
$F_i\le\sum_t F_{i,t}$. By \eqref{collar} and Plancherel,
\[
 \|F_{i,t}\|_2^2\lesssim B/t,\qquad
 \|F_{i,t}F_{j,r}\|_2^2\lesssim B^2\quad(i\pitchfork j).
\]
For the second inequality fix the sector arguments $s,s'$.
The two Fourier supports in $w$ are portions of annuli centered at
$-s,-s'$ restricted to $B_{2\tau}$. The intersection of one with
any translated reflection of the other has area $O(tr)$.
The two radius coordinates have Jacobian bounded away from zero by
transversality and multiplicity at most two by circle intersection.
Coincident centers cannot meet with transverse normals.
Cauchy in the Fourier convolution for the tensor product and Plancherel
therefore bound the squared product integral by $Ctr$ times the two
squared norms. Integrate over $s,s'$ independently. The Hilbert tensor
norm is exactly the product of normalized norms, without a factor of $M$.

The product also has $L^1$ norm at most $CB/\sqrt{tr}$. Interpolating
and taking a square root costs $C\sqrt B\,(tr)^{-1/12}$ in $L^3$.
The geometric sums converge from the smallest width upwards. Thus
\begin{equation}\label{A3}
 \|A\|_3\lesssim\epsilon+d^{-1/6}\sqrt B,\qquad
 m\lesssim\|A\|_1^{1/2}\|A\|_3^{3/2}
 \lesssim \epsilon^{3/2}+d^{-1/4}B^{3/4}.
\end{equation}
In particular for exact scalar compression up to radius $R$ we have
$Z=\epsilon=0$ and $m\lesssim d^2$. This proves the lower mean in
the exact part of Corollary~\ref{frontier} by \eqref{S} and the
almost-sure branch argument of Section~\ref{disk}.

For the noisy problem, \eqref{A3} and Young's inequality give
\[
             dm\le B/4+C d^3,
\]
since $\epsilon^{3/2}\le d^2$ eventually. Hence \eqref{free} holds
if $Z\le d^3$. From here on take $Z>d^3$ and $K_d\le x^{-4}$.

\section{An averaged concentration estimate}\label{maximal}

Set $\delta=\sqrt x$, $L_0=1/x$, $W_0=1/\delta$. Write $Q$ for the
Husimi probability measure of $VV^*/M$ at the scaled heterodyne outcome
$z$, of density $\langle\sqrt M z|VV^*|\sqrt M z\rangle$ in $\mu$.
Its transform is $\phi(s)e^{-|s|^2/(2M)}$ by the vacuum characteristic
and Weyl orthogonality.

For unit $n$ let $n^\perp$ be the quarter turn of $n$ and set
\[
 R_n(z)=\delta^3(1+x|z\cdot n^\perp|+\delta|z\cdot n|)^{-20}.
\]
Here the dot is the real scalar product. For offsets $a(n)$ of
size and Lipschitz constant at most $C L_0$ define
$\mathcal M Q(z)=\sup_n (R_n*Q)(z+a(n))$. We also allow the sum
of a fixed number of such suprema. All the estimates below are
uniform for fixed $C$. For a smooth cutoff $\chi$ supported near the
first shell and equal to one on a smaller fixed collar we claim
\begin{equation}\label{L3}
 \|\mathcal M Q\|_3+\|\mathcal F(\chi T)\|_3
                  \lesssim_a x^{-1/6}\sqrt B .
\end{equation}
Restrict $d$ further so the entire $3\delta$ band
around $R$ is inside $\{\chi=1\}$ for small $x$.
The second norm uses the normalized matrix norm pointwise.

\subsection{Recovery of smoothed densities from local columns}
For any smooth multiplier $b$ supported in $B_{b_0/2}$, with fixed
derivative bounds, one has
\[
 |\mathcal F(b\phi)|\lesssim k*A,\qquad k(z)=(1+|z|)^{-8}.
\]
Indeed insert $1=\int\zeta(u-s)\dm(s)$ with a unit-mass smooth bump
in a sufficiently small ball. On its support divide by $K(s,u-s)$
from Section~\ref{local}. The transform in $u$ of
$K(s,u-s)\phi(u)$ is $\phi_z(s)$ times a modulation.
The remaining multiplier $\zeta(u-s)b(u)/K(s,u-s)$ has transform
bounded by $Ck$ uniformly, by differentiation. Integrate over
$|s|\le b_0$ and use Cauchy. This covers $q_z$ by taking $b=K(0,\cdot)$.
It also covers $Q$ smoothed by a nonnegative Schwartz probability
$\omega$ with transform supported near zero, obtained by squaring
a bandlimited function. Take $\omega$ positive near zero.
Since $R_n$ varies by a bounded factor over a unit ball,
$R_n*Q\lesssim R_n*(\omega*Q)$.

The same argument on a fixed larger ball gives
$\nh{\mathcal F(\chi T)}\lesssim k*(q+I)$.
Indeed $\nh{T_z(s)}\le\nh{V_z^* V_z}\le q_z+I(z)$ by
Schatten Cauchy--Schwarz on $V_z^* U_s V_z$.
This proves the second bound in \eqref{L3} by \eqref{A3}.
For the first it remains to bound the translated maximal averages
of $A$, since convolution by $k$ commutes with each fixed average
before taking a supremum.

\subsection{Translated rectangles}
We use a variant of the rectangle intersection argument of
C\'ordoba \cite{Cordoba}. For averages of $|f|$ over oriented
rectangles of half-sides $L\ge W$, allow a center offset depending
on the direction, of size and Lipschitz constant $O(L)$.
The supremum of these averages has $L^3$ norm at most
$C(LW)^{-1/6}\|f\|_2$.
Split directions into finitely many narrow cones and linearize the
supremum, choosing a direction at each point. For two points with
directions separated by angle $\theta$ in the same cone, the kernel of
the linearized operator times its adjoint is bounded by
\[
 \frac{C}{L(W+L\theta)} .
\]
Indeed the intersection area is at most $C\min(LW,W^2/\theta)$.
If nonempty, the difference of the two points lies in a rectangle
of half-sides $CL,C(W+L\theta)$ in the first axes, and also in the
second. This uses the offset difference $O(L\theta)$.
Group $W+L\theta$ by dyadic size $D$. The kernel $K$ of each
group therefore has bounded row and column integrals and supremum
$O(1/(LD))$. For nonnegative $u,v$, H\"older in the measure
$K(z,z')\dm(z)\dm(z')$ gives
\[
 \int K u v\le
 \left(\int K u^{3/2}\int K v^{3/2}
                 \int K u^{3/2}v^{3/2}\right)^{1/3}
 \lesssim (LD)^{-1/3}\|u\|_{3/2}\|v\|_{3/2},
\]
with $u=u(z)$ and $v=v(z')$. Summing from $D=W$ upwards and
taking a square root by duality proves the estimate. In particular
the offset is fixed as a function of direction before linearization.
One may first take finite direction sets, then a countable
dense set by continuity of the translated averages for $L^2$ inputs.
The cone split keeps opposite orientations, with possibly opposite
offsets, separate.

\subsection{Averaging along a transverse line}
Majorize $R_n$ by a summable combination of normalized rectangle
indicators with $L=2^j L_0$, $W=2^j W_0$, coefficients $O(2^{-18j})$,
$j\ge0$. The offsets stay fixed as these boxes enlarge. In
\eqref{angular} take excluded axis $n$ and long spatial direction
$e=n^\perp$. Only sectors with $|(s+w)\cdot e|\gtrsim1$ enter,
on the support of $K(s,w)$. We localize the line estimate in
these sectors to avoid losing a logarithm in the sum over $t$.

Fix $s$ in the sector. In the symplectic transform,
restriction to a line parallel to $e$ leaves a frequency integral
parallel to $e$. Its support has length $O(t)$ since the radial
derivative in this direction is bounded away from zero on each
piece. Cauchy in this fiber and one-dimensional Plancherel give
the squared line integral bound $Ct$ times the squared plane norm.
This argument also works for the vector field integrated in $s$.
Multiply the vector field defining $F_{i,t}$ by
$h(t(\cdot-z))$, with $h$ Schwartz, Fourier support in a sufficiently
small fixed ball and modulus at least one on the unit disk.
The enlarged Fourier support still has fibers of length $O(t)$,
by the same radial derivative bound. The line estimate on a segment
of half-length $1/t$ now gives
\[
 \frac t2\int_{-1/t}^{1/t} F_{i,t}(z+re)\dd r
 \lesssim G_t(z),\qquad
 G_t(z)^2=t^2\int(1+t|z-v|)^{-8} F_{i,t}(v)^2\dm(v).
\]
This follows by Cauchy on the segment before the line estimate.
The positive majorant $G_t$ is comparable at distances at most $1/t$,
and $\|G_t\|_2\lesssim\|F_{i,t}\|_2$. Enlarge the long interval by
$1/t$ at both ends and average the segment inequality over its centers.
Every point of the original interval is covered for a full length
$2/t$ of centers. Enlarge the short width to $\max(W,1/t)$ using
comparability of $G_t$. The new half-length $L+1/t$ dominates
the new half-width. Since $Lt\gtrsim_a 1$, the enlargement costs
a bounded factor. Apply the translated rectangle estimate to these
dimensions. For fixed $i,t,j$ the supremum over eligible
directions thus has $L^3$ norm at most
\[
 C_a(t/L)^{1/6}\|F_{i,t}\|_2
 \lesssim_a 2^{-j/6}\sqrt B\,x^{-1/6}(x/t)^{1/3}.
\]
Both sums are geometric since $d\ge a x$. For $I$ alone the
rectangle estimate at the original widths gives an exponentially
small contribution. This proves \eqref{L3}.

\section{Pairing before estimating the error}\label{paired}
Continue with $R,d,\delta$ above. Choose a smooth nonnegative
$\Omega$ equal to $s_+$ outside $[-1,1]$ and majorizing it, for
example its convolution with an even smooth probability supported
in $[-1,1]$. Set
\[
 w(u)=x\Omega((R^2-|u|^2)/x),\qquad Y=\int w L\dm .
\]
Then $Z\le Y\lesssim_a B$. Indeed the additional weight is bounded
by $Cx$ and $\int_{B_3}G\lesssim m+Z$, while $d\ge a x$.
The deep interior $|u|<R-2\delta$ contributes $o(Y)$ by
\eqref{interior} and the bound on $K_d$. Keep only the band
$||u|-R|\le 3\delta$ with a smooth radial cutoff equal to one
within $2\delta$, absorbing the cutoff into $w$ below. The clipped integral is
$Y'=(1-o(1))Y$. Indeed the clipping loses
$O(x^{-4} e^{-c/\delta})=o(Y)$ because $Y\gtrsim_a x^3$.

\subsection{Patches and one square sum}
Cover the band by balls of radius $C\delta$ centered at
$c_j=Rn_j$, with directions uniformly spaced by order $\delta$.
Take a smooth subordinate partition $\psi_j$ with bounded overlap and
derivatives of order $k$ bounded by $C_k\delta^{-k}$, obtained by
normalizing translated bumps on a neighborhood of the band and cutting
off outside. Put $T_j=\psi_j\chi T$ and let $\eta_j$ be enlarged bumps
equal to one on their supports. Then
\begin{equation}\label{square}
 \sum_j\nh{\mathcal F T_j(z)}^2\lesssim
 \left(k_\delta*\nh{\mathcal F(\chi T)}^2\right)(z),
 \qquad k_\delta(z)=\delta^2(1+\delta^2|z|^2)^{-3}.
\end{equation}
Indeed for arbitrary matrix vectors $b_j$ the integral of
$\nh{\sum b_j\mathcal F\psi_j}^2/k_\delta$ is at most
$C\sum\nh{b_j}^2$. By Plancherel it is controlled by the squared
norms of derivatives up to order three of $\sum b_j\psi_j$,
with coefficients $C_k\delta^{2k-2}$. Finite overlap and area
$O(\delta^2)$ give the bound. Dualize and apply weighted Cauchy to
the convolutions at $z$ to prove \eqref{square}.
By \eqref{L3}, H\"older and Young,
\begin{equation}\label{integrated}
 \mathcal I:=\int\mathcal M Q(z)\sum_j\nh{\mathcal F T_j(z)}^2\dm(z)
                   \lesssim_a x^{-1/2}B^{3/2}.
\end{equation}

We give the patch estimate used twice below. If a scalar multiplier
$m_j$ on the $j$th patch is smooth with bounded Schwartz seminorms
of size $D_j$ in the coordinates
\[
 u=c_j+x r n_j+\delta t n_j^\perp ,
\]
then $|\mathcal F m_j|\le C D_j R_{n_j}$. This follows by rescaling
and integration by parts. Consequently
\begin{equation}\label{box}
 \int\nh{\mathcal F(m_j T_j)(z+a_j)}^2 Q(dz)
 \lesssim D_j^2\int(R_{n_j}*Q)(z-a_j)\nh{\mathcal F T_j(z)}^2\dm(z).
\end{equation}
Use convolution and Cauchy with $\int R_{n_j}=O(1)$.
A further translation by $h/\delta$ on the left costs at most
$C(1+|h|)^{20}$ on the right. We use \eqref{box} also for a pair
of patches, bounding the product by the sum of squares.

\subsection{Vacuum loss and gain}
Use the isometry $J$ and the discarded displacement $\cD_u$ of
\eqref{test}, now with noise parameter $x$. Project its normalized
vectorization onto the Bell component, writing $J=B_0+E$,
$B_0v=v\otimes\xi$ with $\xi$ \emph{unnormalized}. Thus
$\nh E^2=p$. Test the exact compression by $T(u)$ in normalized
matrix inner product, before taking any norms. The scalar term
drops out. Integrate with weight $w e^{|u|^2/(2x)}$. The two linear
integrals are conjugates by $T(-u)=T(u)^*$. The quadratic inner
product is bounded by $2p$ since $\op{T(u)}\le2$. With
$A_x(u)=w(u)e^{(|u|^2-R^2)/(2x)}$ we obtain
\begin{equation}\label{vac}
 (1-o(1))Y e^{-R^2/(2x)}
 \le 2\sqrt p\,\nh{\int A_x(u)\cD_{-u}B_0T(u)\dm(u)}
                         +C p x^2 .
\end{equation}
Here $\int A_x\lesssim x^2$. The last term is negligible relative
to the left under the assumed polynomial bound on $p e^{R^2/x}$.

The Gram of the environmental vectors $\cD_{-u}\xi$ is dominated
as a positive kernel by the scalar Gram of the full vectorized
$\cD_{-u}J$, since Bell projection commutes with these displacements.
Indeed the difference is the Gram of the components orthogonal
to the Bell vector. Tensoring the kernel order with the matrix space therefore bounds
the squared norm in \eqref{vac} by the quadratic form on $A_x T$
with kernel
\[
 e^{\ii\theta\sigma(u,v)}
 e^{-|u-v|^2/(2x)}\phi(u-v),\qquad |\theta|=1/(Ml)\lesssim1/x ,
\]
where $l$ is loss or excess gain. The sign of $\theta$ changes under
reflection. This projection argument avoids estimating an error in
the scalar kernel. Replace $\phi$ by $\mathcal F Q$ and retain
Gaussian damping $e^{-\gamma|u-v|^2}$ with
$\gamma=1/(2x)-1/(2M)\asymp1/x$.

Here are details of the oscillatory factor. In the $j,k$ block
remove the separated phase
$\theta[\sigma(u,c_j)-\sigma(v,c_k)]$. What remains in the bilinear
form before multiplication by $\theta$ is
\[
 \sigma(c_j,c_k)+\sigma(u-c_j,c_k-c_j)
 +\sigma(c_j-c_k,v-c_k)+\sigma(u-c_j,v-c_k).
\]
In isotropic coordinates of size $\delta$ its nonconstant terms
after multiplication have derivatives bounded by a polynomial in
$1+|c_j-c_k|/\delta$, because $\delta^2=x$. Multiply the residual
exponential by the remaining Gaussian and smooth cutoffs equal to
one on the two supports. Its Fourier series on a fixed rescaled box
has coefficients bounded for each $N$ by
\[
 C_N e^{-c|c_j-c_k|^2/x}(1+|h|+|h'|)^{-N},
 \qquad h,h'\in\mathbb Z^2 ,
\]
by repeated integration by parts. In particular the Gaussian is
essential before summing over partners.

Insert the integral defining $\mathcal F Q(u-v)$.
The separated phases give translations of the transforms by
$\theta c_j/2$ and $\theta c_k/2$ respectively
in the convention with $T_j(u)^*T_k(v)$,
and Fourier indices give shifts of order $|h|/\delta,|h'|/\delta$.
These principal offsets have size and directional Lipschitz constant
$O(L_0)$, even though the translation is across the narrow side.
Apply \eqref{box} with $m_j=A_x\eta_j$, $D_j=Cx$.
Indeed in the adapted coordinates
$(|u|^2-R^2)/x=2Rr+xr^2+t^2$. The variable $t$ is bounded,
$r$ is bounded above on the support, and for $r<0$ the exponential
gives uniform rapid decay since $|xr|=O(\delta)$.
The polynomial cost of the Fourier indices is summable by taking
$N$ large, and the center Gaussian has bounded row and column sums.
This bounds the squared norm in \eqref{vac} by $Cx^2\mathcal I$.
Combining with \eqref{integrated} gives
\[
 Y^2\lesssim_a p e^{R^2/x} x^{3/2}B^{3/2}.
\]

\subsection{Additive displacements}
Here even a large conditional error on the outer annulus can be
compatible with a tiny average. We retain a full isometry in one
of the two linear terms. For $u$ in the band choose a smooth probability
density $\rho_u(v)$ supported where $v-u/2$ has components at most
$x,\delta$ along and across $u$. Use a fixed even bump in these
coordinates times $1/(x\delta)$, so
$\rho_{-u}(v-u)=\rho_u(v)$.
Write $W(u)=\omega(u,v)J_{v-u}^*J_v$ with the unit Weyl phase
of coefficient $1/M$. Subtract its scalar counterpart with both
$J$'s replaced by $B$'s, leaving
$J_{v-u}^*E_v+E_{v-u}^*B_v$ times this phase.
Pair against $T(u)$ and integrate with $w(u)\rho_u(v)$.
Swap the endpoints in the second term, using $T(-u)=T(u)^*$.
Cauchy against $\int g(v)\nh{E_v}^2\dm(v)=p$ gives
\begin{align}
 Y^2 &\lesssim p e^{R^2/x}\sum_{H=J,B}
 \int \nh{\int m_v(u)H_{v-u}T(u)\dm(u)}^2\dm(v),\label{addpair}\\
 m_v(u)&=\tfrac{\sqrt x}2 w(u)\rho_u(v)
      e^{(4|v|^2-R^2)/(2x)}\overline{\omega(u,v)} .\nonumber
\end{align}
Conjugating the scalar phase according to the inner product convention
has no effect on the estimates. The factor $\sqrt x/2$ comes from the
reciprocal square root of the density.

For fixed $v$ only $O(1)$ patches occur, with $|2v-c_j|\lesssim\delta$.
Use the sum of their squared norms times a constant.
The scalar Gram of the projected vectors for $B$ is dominated by the
scalar Gram for $J$, as above. For the full $J$ term the matrix Gram
on each patch is $W(u-u')$ up to a Weyl phase. Replacing it by its
scalar part costs $O(e^{-c/x})$ after integration. Indeed
$|u-u'|\le C\delta$ gives the exponentially small normalized
traceless norm by \eqref{interior}. The two test matrices have
bounded operator norms, so the normalized trace pairing costs at most
four times that small norm. All volumes, weights and patch counts
are bounded by powers of $1/x$.

On each patch the remaining phase and the factor
$e^{|u-u'|^2/(2M)}$ to convert $\phi$ to $\mathcal F Q$ have bounded
derivatives in the rescaled variables. Expand as before, with zero
principal offsets. Now $m_v\eta_j$ has adapted seminorm bounds
\[
 D_j(v)\le C_N\,1_{\{|2v-c_j|\le C\delta\}}\,
          (1+|4|v|^2-R^2|/x)^{-N}.
\]
Indeed $4|v|^2-|u|^2=O(x)$ on the support. The factors
$\sqrt x\,x/(x\delta)$ cancel. The derivatives of the two box
coordinates are uniformly bounded there in adapted variables:
a tangential move of size $\delta$ rotates the axes by $O(\delta)$
and its normal effect on the box is $O(\delta^2)=O(x)$.
The radial arguments differ by a bounded amount after division
by $x$. Their positive parts are bounded above in the exponent,
and negative arguments give arbitrary polynomial decay.
Thus $\int D_j(v)^2\dm(v)\lesssim x\delta$ by angular width
$O(\delta)$ and radial integration. Apply \eqref{box} on each patch,
sum the Fourier coefficients and then integrate in $v$.
By \eqref{integrated}, \eqref{addpair} yields
\[
 Y^2\lesssim_a p e^{R^2/x}
             \left(x^{3/2}\mathcal I+O(e^{-c/x})\right)
       \lesssim_a p e^{R^2/x} x B^{3/2}.
\]
Here $B\ge Z\gtrsim_a x^3$ absorbs the exponential remainder.

\subsection{Choosing the test radius}
In both calculations
\[
 Z^2\lesssim_a K_d x^{3/2} B^{3/2},\qquad
 Z\le B/4+C_a x^3 K_d^2 .
\]
Adding the bound for $dm$ in Section~\ref{local} proves
\eqref{free}. For $m\ge a x^2$ take $d=\kappa\sqrt m$ with
$\kappa$ a small absolute constant. Then $d\ge\kappa\sqrt a\,x$
and $C d^3\le dm/2$. Consequently $x^3K_d^2\gtrsim_a m^{3/2}$,
which proves \eqref{single}. Moving the test circle slightly
inside the first shell imposes an exponential penalty for small
energy.

\section{Returning to unrestricted strategies}\label{return}
Apply Lemma~\ref{tap} for vacuum loss and gain and its analogue
in Section~\ref{disk} for additive noise. The resulting isometry has
$m\gtrsim x^2$ by \eqref{smalldisk}, error $O(P)$, and parameter
$y=x(1-x)$ in original units. Apply \eqref{single} at $y$.
Since $1/y-1/x=1/(1-x)$ and $b(y)\asymp b(x)$, this proves
the unrestricted converse in Theorem~\ref{strong}.

For a tracial budget $Me$, select a branch of error $\le4P$ and
cost $\le4Me$ at the \emph{original} parameter. Lemma~\ref{repair}
and \eqref{smalldisk} give $m\gtrsim1/e$ for the repaired isometry.
For $e\le x^{-2}$ use \eqref{single} directly and for larger $e$
use the unrestricted converse. This proves the lower bound of
Corollary~\ref{frontier}.

For the quantile fix a pure refined preparation branch of error $p_i$.
Use all the singular vectors in the polar isometry, completing the
kernel arbitrarily. The proof of Lemma~\ref{repair} bounds the vector
change by $\sqrt{2p_i}$ and the new error by $(1+\sqrt2)^2p_i$.
The resulting $m$ satisfies
\[
 \sqrt m\lesssim x(1+\log(1+p_i/\mathcal B(x)))
\]
by \eqref{single} for $m\ge x^2$, and trivially otherwise.
For any center the probability below number $h$ for the isometry is
$O(\sqrt{m(1+h/M)})$. To see this, convolve $Q$ with a fixed
isotropic Gaussian of mean squared modulus one. The smoothed density
has squared $L^2$ norm $O(m)$ by Plancherel, the Gaussian weight
and the translated local bound for $F$. Displacing the oscillator
does not change $F$. At the chosen origin the mass in squared
radius $2(1+(h+1)/M)$ dominates half the low-level probability.
Indeed this radial event sees only number probabilities and for
level $k\le h$ the smoothed outcome has mean squared modulus
$1+(k+1)/M$. Apply Markov and then Cauchy on the disk.
Returning to the actual branch costs $O(\sqrt{p_i})$ in probability.
By concavity the averaged low-number probability is bounded by
\begin{equation}\label{quantile}
 C\sqrt P+C\sqrt{1+h/M}\,x(1+\log(1+P/\mathcal B(x))).
\end{equation}
The bound is independent of the centers, which may be chosen
measurably from the flags. It concerns the tracial distribution.
It need not describe each individual logical word.

The Gaussian construction in Proposition~\ref{upper} with $n=M/x^2$
already supplies the required constant multiplier for vacuum devices.
For any prescribed $A_0>3/2$, take $n=M/(hx^2)$ with fixed
$h>0$ small enough in Proposition~\ref{gridprop} below. Continuity
at zero gives the claim in Theorem~\ref{strong}.
For additive noise use the exact construction of Section~\ref{disk}
on the triangular Voronoi cell shrunk by a factor $1-Cu$,
with aperture $w=u/\sqrt M$. Indeed differences lie inside the
doubled cell at distance greater than $2w$ from every nonzero lattice
point for large enough $C$, by its bisector inequalities. In scaled
units the six sides before shrinking are at distance $\ell/2$.
The union of the six exterior half-space tails costs at most
$3\operatorname{erfc}((1-Cu)\ell/\sqrt x)
\lesssim\sqrt x\,e^{-(\beta-C'u)/x}$.
This also bounds half diamond distance since every shift inside is
corrected. The next section proves the common mean bound $O(M/u^2)$.
Take $u=x$ here for Theorem~\ref{strong}.

\section{A packet for the full mean tradeoff}\label{packet}
It remains to give the upper in Corollary~\ref{frontier} when
$x\sqrt e$ may be very small. The idea is to choose the compact
aperture so its Fourier density has no holes. This permits comparison
of off-center coherent matrix elements with the central state on
\emph{both} sides of each dyad.

\subsection{One packet}
Choose a real separable $L^2(\mu)$ unit function $f$ given in each
coordinate by the eightfold convolution of $e^{-t}1_{[0,1]}(t)$,
translated and rescaled to fit strictly in the unit disk. Write
$F_0(s)=\int f(h)e^{-\ii s\cdot h}\dm(h)$ in ordinary real coordinates.
Then
\[
 |F_0(s)|^2\asymp Q_0(s)=\prod_{j=1}^2(1+|s_j|)^{-16}
\]
by the factor $(1-e^{-1-\ii t})/(1+\ii t)$.
All distributional derivatives through order eight in each coordinate
of $f$ are finite measures, by differentiating distinct factors.
For a smooth multiplier $L$ near the support this implies
\begin{equation}\label{tilt}
 \left|\iint f(a)f(b)e^{-\ii s\cdot(a-b)}L(a,b)\dm(a)\dm(b)\right|
 \lesssim Q_0(s)\max_{\nu_j\le8}\|\partial^\nu L\|_\infty .
\end{equation}
Integrate by parts eight times in both copies of each large frequency
coordinate, using the product rule.

Use $V=A_w V_0$ as in Section~\ref{disk}, $w=u/\sqrt M$, for
sufficiently small $u>0$. At $z=\xi+wh$, $|h|\le2$, the compression
$V^*D(z)V$ is $W_\xi b_\xi(h)$ with
\[
 b_\xi(h)=\int f(a) f(a-h)
            e^{\ii\Phi_\xi(a,a-h)}\dm(a),
\]
where the phase comes from $D(-wa)D(\xi+w(a-b))D(wb)$.
It is linear with coefficients $O(w|\xi|)$ plus bilinear terms
$O(w^2)$. Elsewhere the compression is zero. The spikes are disjoint.
For nonsmooth $f$, approximate by smooth functions within the unit
disk. The mixed identity $V_f^*V_g=\langle f,g\rangle I$ at zero
gives operator-norm convergence, so the formula passes to the limit.
In particular $V$ is an isometry. The squared norm of
$(D(z)-I)V\psi$ for unit $\psi$ is $2(1-\operatorname{Re} b_0(z/w))$ near zero,
of order at most $|z|^2/w^2$ by $H^1$ translation and the cosine bound
on the central phase $O(w|z|)$. Fatou on the two quadrature
spectral measures gives mean $N+1$ at most $C/w^2$.
This also proves the exact displacement upper with $u=c\Delta$
and sufficiently small $c$.

\subsection{Convert the spikes to a relative operator bound}
For a vacuum device write $\eta=1-l$ or $1+l$ as appropriate and
let $O$ be the identity for loss and negative conjugation for gain.
The complementary characteristic at $v$ is the transpose of the
compression at $\sqrt l\,Ov$, times $e^{-\eta|v|^2/2}/M$.
Put $v_\xi=O^{-1}\xi/\sqrt l$, $r_\xi=\sqrt M|\xi|$.
Define $s(y)\cdot h=2\sigma((w/\sqrt l)O^{-1}h,y)$ and
\[
 p_\xi(y)=\frac{w^2}l\int e^{-\ii s(y)\cdot h} b_\xi(h)
 \exp\left(-\frac{\eta w}l\xi\cdot h+
              \frac{(1-\eta)w^2}{2l}|h|^2\right)\dm(h).
\]
The joint reference--environment state is exactly
\begin{equation}\label{dyads}
 \sum_{\xi\in\Lambda}\frac{W_\xi^{\mathrm T}}M e^{-r_\xi^2/(2x)}
 \otimes\int p_\xi(y)D(-v_\xi/2)\proj{y} D(-v_\xi/2)\dm(y),
\end{equation}
where $\ket{y}$ is coherent. The signs agree on the two displacements.
Indeed at $v=v_\xi+(w/\sqrt l)O^{-1}h$ the dyad characteristic is
$e^{-w^2|h|^2/(2l)}e^{\ii s(y)\cdot h}$. Fourier inversion uses
$\dd^2s/(4\pi)=(w^2/l)\dm(y)$.
Absolute trace convergence follows from the bounds below.

Apply \eqref{tilt} with $h=a-b$. For $\xi=0$ the extra multiplier
differs from one by $O(w^2)$ in the indicated derivatives, since
$(1-\eta)/l=\pm1$. Thus
\[
 p_0(y)=\frac{w^2}l\big(|F_0(s(y))|^2+O(w^2)Q_0(s(y))\big)
       \asymp (w^2/l) Q_0(s(y)).
\]
It is real by Hermitian symmetry and of integral one.
For $\xi\ne0$ all derivatives needed in \eqref{tilt} cost at most
$C\exp(Cu r_\xi/x)$ including polynomial factors. Also
$|s(v_\xi/2)|=u r_\xi/(\eta x)$. The polynomial translation ratio
of $Q_0$ is absorbed in the same exponential. Thus for \emph{both} signs
\[
              |p_\xi(y)|\le C e^{Cu r_\xi/x}p_0(y\pm v_\xi/2).
\]
Set $S=\int p_0(y)\proj{y}\dm(y)$, $\omega=I/M\otimes S$.
For any joint vectors $a,b$, apply Cauchy in $y$ to the two partial
coherent components in one dyad integral, using one of the density
bounds for each. Unitarity of $W_\xi^{\mathrm T}$ and translation
in $y$ bound the noncentral sum between $a,b$ in modulus by
\[
 D_*\|\sqrt\omega a\|\,\|\sqrt\omega b\|,\qquad
 D_*=C\sum_{\xi\ne0} e^{-r_\xi^2/(2x)+Cu r_\xi/x}.
\]
This defines a bounded form on the range of $\sqrt\omega$ and then
on its closure. Hence \eqref{dyads} equals
$\sqrt\omega(I+K)\sqrt\omega$ with $K$ self-adjoint of norm
at most $D_*$. No bounded inverse of $S$ is needed.
By shell counting $D_*^2\lesssim e^{-(\beta-C'u)/x}$ for small $u,x$.
Use the purification argument of Section~\ref{construct} in an
eigenbasis of $S$ to obtain a single decoder with half diamond
error $O(D_*^2)$. Choosing $u=C''/\sqrt e$ with $C''$ sufficiently
large completes Corollary~\ref{frontier}.

\section{What the Gaussian grid itself can attain}\label{gridlimit}

There is a more precise answer if we specify the encoding but optimize
the receiver. Here $n$ is the envelope parameter in
Section~\ref{construct}, not a hard number cutoff.

\begin{prop}\label{gridprop}
For vacuum loss or gain, take exactly the Gaussian isometry of
Proposition~\ref{upper}. Suppose $x\to0$ and $M/(nx^2)\to h$
for $0\le h<\infty$, allowing $M$ to vary. The infimum over recoveries
of tracial Bell error, worst-input entanglement infidelity or half
diamond distance is, in each case,
\[
 \big(C(h)+o(1)\big)e^{-\beta/x},\qquad
 C(h)=\frac32\int_{\R}
       \frac{\exp((3/4-t^2)\beta h)}{\cosh(\pi t)}\dd t .
\]
In particular $C(0)=3/2$. The choice of envelope is essential.
\end{prop}

The quadratic metric and measurement characterization of fidelity
are classical \cite{Hubner,Fuchs}. Complementary recovery duality
and the final logical rotation have precedents in
\cite{BO,Picozzi}. The comparison in \cite[Propositions 7--9 and (S112)]{ZJ} concerns a
weighted proxy. Here the limit is joint in envelope and noise and
optimizes the actual receiver. We give the argument since an expansion
with a remainder depending on the smallest eigenvalue of a thermal
state would not suffice.

\subsection{An estimate uniform in the reference spectrum}
Write $D=\omega=I/M\otimes\tau_m$ and
$\Omega=\sqrt D(I+K')\sqrt D$ for the reference--environment state
of Section~\ref{construct}. Put $d_*'=\op{K'}<1/2$.
For a bounded self-adjoint $K$ define
\[
 X(K)=\int_{\R}D^{\ii t}K D^{-\ii t}
                     \frac{\dd t}{2\cosh(\pi t)} .
\]
The weak integral has norm at most $\op K/2$, and
$DX+XD=\sqrt D K\sqrt D$. In the eigenbasis of $D$ this is the
Fourier identity
$\int e^{\ii t u}/\cosh(\pi t)\dd t=1/\cosh(u/2)$, also obtained by
shifting the contour up by $\ii$ past the single pole at $\ii/2$.
Both sides of the operator identity are trace class.

First let $X=X(K')$ and let $L=\sqrt{M\rho}\otimes I$ where $\rho$
is an arbitrary reference density. Put $D_\rho=LDL$,
$\Omega_\rho=L\Omega L$. For a finite measurement with effects $P_i$
let $a_i,b_i$ be its probabilities on $\Omega_\rho,D_\rho$.
Both are states since the tracial reference marginal is $I/M$.
We have $a_i\ge(1-d_*')b_i$ and
\[
 |a_i-b_i|\le 2\sqrt{b_i}\sqrt{\tr P_i L X D X L}.
\]
Indeed apply Hilbert--Schmidt Cauchy to the two terms of
$L(DX+XD)L$. Divide by $\sqrt{a_i}+\sqrt{b_i}$ off null outcomes
and sum squares. Thus the squared Bures distance (twice one minus
root fidelity) is bounded by
\begin{equation}\label{filtered}
 (1+O(d_*'))\tr L^2 X D X
 \le(1+O(d_*'))\op{M\tr_E X D X}.
\end{equation}
For clarity, the passage from measurements uses the following
elementary characterization. In finite dimensions for invertible $B$
and states $A,B$, measuring the spectral projections of
$B^{-1/2}\sqrt{\sqrt B A\sqrt B}\,B^{-1/2}$ gives classical root
fidelity $\|\sqrt A\sqrt B\|_1$. Regularize and use continuity.
In infinite dimension compress both states to common increasing
finite subspaces with one overflow outcome. These approximations
converge in trace norm after embedding, and root fidelity is continuous
by the purification formula or square-root continuity in
Hilbert--Schmidt norm. The measurements pull back to the original space.

Here is why the same upper bound on error applies to one fixed
decoder in half diamond distance. Purify $\tau_m$ once. For any
contraction from received space to logical output times this purifying
copy, take the overlap of the resulting contracted map with the
ideal one tensored with that purification. This yields a logical
matrix $B$, linear in the contraction. On a purified input with
reference $\rho$ the real overlap is
$\operatorname{Re}\tr(\rho^{\mathrm T}B)$, whose maximum equals
the complementary root fidelity by Schmidt decomposition and trace
duality. The contraction ball is compact in weak operator topology
and each overlap is continuous there. Truncate the two fixed vectors
in the untouched system and use the uniform norm bound.
Bilinear minimax, or separation of the compact convex set of
Hermitian parts from the positive cone shifted by $sI$, supplies a
single contraction with $\operatorname{Re}B\ge sI$ if every maximum
is at least $s$. Extend by a defect square root into an orthogonal
ancilla space. Then $B$ is one Kraus operator of the logical channel.
A final polar rotation gives a Kraus operator $sI\le K\le I$.

For any purified probe put $z=\langle K\rangle$ and
$t=\langle K^2\rangle\le(1+s)z-s$. The positive trace of the ideal
projector minus output is at most that against the one Kraus term,
namely $(1-t+\sqrt{(1+t)^2-4z^2})/2\le1-s^2$.
Indeed $1+t-2s^2\ge0$ and
$z^2-s^2(1+t-s^2)\ge(z-s)(z+s-s^2(1+s))\ge0$.
If the right side of \eqref{filtered} is $D_0$, use $s=1-D_0/2$
for small $D_0$. This proves a half diamond bound $D_0$.

\subsection{A matching observable}
Write $q=e^{-\beta/(2x)}$. Let $K_1$ contain just the six nearest
terms of $K$ in Section~\ref{construct}. Uniformly along the stated
sequences, $\op{K_1}=O_h(q)$ and $\op{K'-K_1}=o(q)$ by shell counting,
the Gram estimate and $M/k=x+O_h(x^2)$. Put $X_1=X(K_1)$ and
$V_1=\tr D X_1^2$. The terms are traceless on the reference since
none of their labels is in $M\Lambda$. Modular rotation preserves
this property, so $\tr (I/M\otimes\tau) X_1=0$ for every environment
state $\tau$. Moreover
\[
 \tr\Omega X_1=2 V_1+o(q^2),\qquad
 \tr\Omega X_1^2=V_1+O_h(q^3).
\]
The first follows by the operator identity for $X_1$ and trace
duality, the second by $\|\Omega-D\|_1=O_h(q)$.

Consider any recovery of Bell error $p=O_h(q^2)$, which suffices
by Proposition~\ref{upper}. Project its purified output onto the ideal
pair and normalize. Its distance from the original vector is
$\sqrt{2-2\sqrt{1-p}}$. The two reductions on reference and discarded
port are $\Omega$ and a product $I/M\otimes\tau$. Thus the second
moment of $X_1$ on that product also equals $V_1+O_h(q^3)$ by trace
contraction. Bound the difference of the first moments by the vector
distance times the sum of the two root second moments. Once
$V_1\asymp_h q^2$ is proved below, this gives $p\ge V_1-o(q^2)$.

\subsection{Evaluate the common term}
The matrix $M\tr_E X D X$ in \eqref{filtered} can be replaced by
$M\tr_E X_1 D X_1$ at operator norm cost $o(q^2)$. For this step
mere operator norm control before the partial trace could lose $M$.
Use the displayed displacement series instead. The sum of products
of the two factor norms in its elementary tensors is $O_h(q)$
for $K_1$ and $o(q)$ for $K'-K_1$. Indeed the Gram multipliers act
only on the first factor, with deviation from identity
$O(Q(M/b_n))=o(q)$, and the omitted Gaussian tail is $o(q)$.
Modular averaging preserves those bounds with sums replaced by
integrals. On two elementary tensors the map
$(A,B)\mapsto M\tr_E A D B$ costs at most the product of all four
factor norms by the thermal trace. Integrate this inequality, using
bounded matrix coefficients and trace-class pairing.
In the double modular integral for this last matrix, two
nonopposite displacements contribute $o(q^2)$ in operator norm.
Indeed $D^{\ii t}$ rotates the displacement by
$t\log(m/(m+1))$ and $m\to\infty$. For fixed integration variables
the resultant nonopposite length is bounded below by a fixed
multiple of $a\sqrt{\beta/M}$, with $a$ as in the table in
Section~\ref{construct}. Since $a^2/M\sim 1/x$, the thermal
expectation tends to zero.
The integrable product of the two hyperbolic secants dominates
after division by $q^2$. Opposite pairs have scalar logical
product. Therefore the matrix equals $V_1 I+o(q^2)$.

To evaluate the trace use
$2V_1=\tr\sqrt D K_1\sqrt D X_1$. By the same Gaussian trace as
\eqref{thermal}, nonopposite terms again vanish after scaling.
The six opposite terms give
\[
 V_1=\frac32 e^{-k\beta/M}
 \int_{\R}\frac{\exp[-(a^2\beta/M)
  (2m+1-2\sqrt{m(m+1)}\cos(t\log(m/(m+1))))]}{\cosh(\pi t)}
  \dd t+o(q^2).
\]
Direct substitution in both rows of the table gives
$k/M=1/x-h+o(1)$ and $a^2/(Mm)\to h$.
For fixed $t$ the expression in parentheses times $m$ tends to
$1/4+t^2$. Dominated convergence proves the formula in
Proposition~\ref{gridprop}, including strict positivity. In fact
$C(h)\ge(3/2)e^{\beta h/2}$ by Jensen since the probability density
$1/\cosh(\pi t)$ has second moment $1/4$ by the same Fourier identity.

\section{The cost of limiting the receiver}\label{rank}

Write a decoder as the sum of a completely positive map with at most
$r$ Kraus operators and an arbitrary entanglement-breaking completion.
We call the first part active. All active alternatives count, even
when the outcome is forgotten. Only the sum needs to preserve trace.
This convention permits free measure-and-prepare fallback. A finite
total Kraus rank from the entire oscillator to a finite output would
be impossible.

\begin{theorem}\label{truncated}
In Proposition~\ref{gridprop} let $m$ be the comparison thermal
mean from Section~\ref{construct}. Put $t=(m/(m+1))^r$.
For this encoder and $t\to0$, the infimum of each of the three
errors under the decoder constraint is
\begin{equation}\label{ranklaw}
 C(h)e^{-\beta/x}+(1-1/M)t+o(e^{-\beta/x}+t).
\end{equation}
\end{theorem}

For fixed $h>0$ a bounded multiplier requires
$\liminf x^2r\ge\beta/h$, and any strictly larger limiting value
suffices. At $r\log(1+1/m)=\beta/x+s+o(1)$ the additional
multiplier is $(1-1/M)e^{-s}+o(1)$. This threshold concerns
this grid family. We give a bound for general codes below.

\subsection{Separating the two costs}
Use $D,\Omega,q,X_1,V_1$ from Section~\ref{gridlimit}. Purify
the decoded Bell experiment with orthogonal flags for the two maps.
Write the active vector as $f+e$, with $f$ its Bell projection.
The completion has weight $b$ and Bell error contribution at least
$(1-1/M)b$ by separability. Thus
\[
 p\ge\|e\|^2+(1-1/M)b .
\]
On the discarded mode let $Q$ project off the support of the
reduction of $f$. This reduction has rank at most $r$ since its
purifier after Bell projection is the active index. Extend $Q$
by identities as needed. The thermal eigenvalue tail and the
relative bound on $\Omega$ give
\[
 b+\|Qe\|^2\ge\tr Q\Omega\ge(1-O(q))\tr QD
                  \ge(1-O(q))t .
\]
This proves the leading lower bound when $t/q^2\to\infty$
and forces $t\to0$ whenever $p\to0$.

On subsequences with $t=O(q^2)$ it suffices to consider $p=O(q^2)$.
Then $\tr QD=O(q^2)$. Although $Q$ need not commute with $D$,
the Sylvester identity gives
\[
 \tr Q X_1 D X_1
 =\tr Q X_1\sqrt D K_1\sqrt D-\tr QX_1^2D
 \lesssim q^2\sqrt{\tr QD}=O(q^3).
\]
Use Hilbert--Schmidt Cauchy after moving $\sqrt D Q$ to one end.
The reduction of $f$ on the reference and discarded mode differs
from $D$ in trace norm by $O(q)$ by removing the completion and
$e$ and using the relative bound. Hence
$\|QX_1 f\|^2=O(q^3)$ and $\|X_1 f\|^2=V_1+O(q^3)$.
The expectation of $X_1$ on $f$ vanishes, and the contribution
from the completion is $O(qb)$. The matching observable gives
\[
 2V_1+o(q^2)=2\operatorname{Re}
      \langle (I-Q)e,X_1 f\rangle .
\]
Thus $\|(I-Q)e\|^2\ge V_1-o(q^2)$. Adding the orthogonal
costs proves the lower bound.

\subsection{Attaining both costs}
First suppose $M$ stays bounded. Use the full recovery from
Section~\ref{gridlimit}, including the polar rotation. Write its
dilated Bell vector as $v_0+w$ with $v_0$ the ideal pair times
the canonical purification of $\tau_m$. The overlap bound gives
$\|w\|^2\le V_1+o(q^2)$. Since $\langle v_0,X_1 v_0\rangle=0$
and $\langle v_0+w,X_1(v_0+w)\rangle=2V_1+o(q^2)$, expanding yields
\[
                      \|w-X_1v_0\|=o(q).
\]
Keep the first $r$ number labels of the purifying copy as active
Kraus operators. For the remaining labels, including the defect
space, dephase the logical output in a fixed basis. This gives an
entanglement-breaking completion. The omitted part of $v_0$ has
norm $\sqrt t$. The omitted part of $w$ has norm
$O(q\sqrt t)+o(q)$ since $X_1$ acts away from the copy.
The map on omitted labels before dephasing thus differs from
$t\,\id$ by $o(t+q^2)$ in diamond norm. Indeed the trace-norm
error on its normalized Choi matrix is bounded by twice the
cross product of these norms plus the squared remainder.
Conversion costs at most $M$ by filtering. Dephasing differs from
identity by $1-1/M$ in half diamond distance, by averaging the
$M$ clock powers and testing on the Bell state. The triangle
inequality proves the upper bound.

For $M\to\infty$ it suffices to pay $t$ for the omission.
Project the \emph{environment} onto its first $r$ levels by $P_r$.
Compare the unnormalized compressions of $\Omega_\rho,D_\rho$
in the proof of \eqref{filtered}. Their traces are $1-t+O(qt)$
and $1-t$ since the complementary projection has $D_\rho$ mass
$t$ and the relative error is $O(q)$. The measurement calculation
on effects supported by $P_r$ bounds the sum of squared differences
of square roots by $V_1+o(q^2)$, using the full positive bound in
\eqref{filtered}. Thus the root fidelity with
$P_rD_\rho P_r/(1-t)$ is at least
\[
 \frac{2-2t+O(qt)-V_1-o(q^2)}{2\sqrt{1-t}}
      =1-(t+V_1)/2+o(t+q^2).
\]
Projecting the other state has no effect on this overlap.
Use the contraction argument with the normalized truncated
purification. Here $r>0$ eventually. Trace duality
uses rectangular contractions $T$ from the received mode to
$\C^M\otimes\C^r$. Singular reference states cause no problem
since one works on their supports for each overlap and maximizes
over the same contraction ball. Thus we have at most $r$ active
operators. Complete the missing trace by
$\sigma\tr[(I-T^*T)\,\cdot\,]$ for a fixed state $\sigma$ and apply
the polar rotation. The good Kraus bound gives half diamond
distance at most $t+V_1+o(t+q^2)$, as required.
Every sequence has subsequences in one of these dimension regimes.
Finally $mx\to1/h$ for $h>0$, giving the stated threshold.

\subsection{Trading the envelope for receiver size}
For $r x^2\to b\in(0,\infty)$, optimizing also over the single
thermal parameter $n\ge1$ of this triangular grid gives
\begin{equation}\label{rankopt}
                   (C(\beta/b)+o(1))e^{-\beta/x}.
\end{equation}
Indeed every fixed $h>\beta/b$ suffices for negligible tail and
we may take the infimum in the limit. For the reverse bound we
need to exclude other parameter scales.

For each nonzero logical column the normalized mean is nondecreasing
in $n$. The weights in number level $j$ are fixed nonnegative
coefficients times $(n/(n+1))^j$ before normalization, so the derivative
of the mean in the log of this ratio is the variance. No nonzero
combination vanishes, by injectivity on Hermite coefficients.
The supremum of these means on the span is thus nondecreasing as well.
A bounded multiplier requires $n/M\to\infty$. Otherwise comparison
with a sufficiently large fixed multiple of $M$ and the Gram estimate
in Section~\ref{construct} give mean $O(M)$ on a subsequence, contrary
to Theorem~\ref{strong}. Now the mean is $O(n)$, so $M/(nx^2)$
is bounded. Pass to any limit $h$. The tail condition
$t=O(e^{-\beta/x})$ forces $bh\ge\beta$ since
$x r\log(1+1/m)\to bh$, also when $h=0$. Finally $C$ is convex
by its integral and $C'(0)=3\beta/4>0$, proving \eqref{rankopt}.
This optimization allows just one thermal filter.

\section{How many levels of the environment matter?}\label{spec}
The active rank in the preceding section refers to a particular
implementation constraint. The spectrum of the discarded light is
intrinsic. For the entropy of exact error correction see \cite{Kribs}.

\begin{theorem}\label{spectrum}
Consider either vacuum device and the maximally mixed logical input.
Let $\omega_i$ be the actual state of the discarded port conditional
on the preparation record $i$, averaging over any recovery outcomes.
If $P\le A_0 e^{-\beta/x}$, then for $1<j<4$
\[
 \E\tr\omega_i^j\lesssim_{j,A_0} x^{j-1},\qquad
 \E\tr\omega_i^4\lesssim_{A_0}x^3\log^2(e/x).
\]
In particular the mean von Neumann entropy and mean R\'enyi
entropies of fixed orders in $(1,4)$ are at least
$\log(1/x)-O(1)$. This scale is attained up to additive constants.
An active decoder of rank at most $r$ per record with arbitrary
entanglement-breaking completion must have $r\gtrsim_{A_0} 1/x$.
\end{theorem}

\begin{proof}
Work first with a pure refined preparation branch of error $p_i$.
Use polar completion as in Section~\ref{return} at the original
noise level. Put
\[
 K=(1+\sqrt2)^2p_i e^{\beta/x},\qquad d=x(1+\log(1+K)).
\]
For $d$ sufficiently small the repaired isometry has $K_d\le1$,
hence $B\lesssim d^3$ by \eqref{free}. Here and below the estimates
preceding the split into cases $Z\le d^3$ and $Z>d^3$ apply in both.

Return to the sector products of Section~\ref{local}. Write
$a_{i,t}=\sqrt t\,\|F_{i,t}\|_2$, using $i$ locally as a sector
index. Disjointness in radial frequency and \eqref{collar} give
$\sum_t a_{i,t}^2\lesssim B$. For transverse sectors and $2\le j\le4$,
interpolating the $L^1$ and $L^2$ estimates before summation gives
\[
 \|F_{i,t}F_{k,r}\|_{j/2}
 \lesssim a_{i,t}a_{k,r}(tr)^{1/2-2/j}.
\]
Sum, then take the square root in the transverse estimate for $A$.
Cauchy over the dyadic widths gives
\begin{equation}\label{profile}
 \|A\|_j\lesssim_j d^{2-2/j}\quad(2\le j<4),\qquad
 \|A\|_4\lesssim d^{3/2}\sqrt{\log(e/d)}.
\end{equation}
The error $I$ is exponentially small. At $j=4$ there are only
$O(\log(e/d))$ widths and no geometric gain.

\smallskip
\noindent\emph{Transfer to the physical port.}
The bounds \eqref{profile} hold also for $G_1*Q$, where
$G_1(z)=e^{-|z|^2}$ in $\mu$. Indeed $G_1\lesssim k*\omega$
for the bandlimited probability $\omega$ of Section~\ref{maximal}
by its mass near zero, and $\omega*Q\lesssim k*A$ there.
Put $\eta=1-l$ for loss and $\eta=1+l$ for gain, with $l$ as in
Section~\ref{construct}. Push this smoothed probability forward by
$z\mapsto\sqrt{Ml}\,z$ for loss or $\sqrt{Ml}\,\bar z$ for gain.
Its density $f$ satisfies
$\|f\|_j=(Ml)^{-1+1/j}\|G_1*Q\|_j$, with $Ml=\eta x$.

For the repaired isometry the discarded state is exactly
\[
 \omega'=\int f(y)D(y)\tau D(-y)\dm(y),\qquad
 \tau=(1-r)r^N,\quad r=\frac{c-1}{c+1},\quad c=\eta-l-2Ml.
\]
Here $\tau$ can have negative eigenvalues, but $1/2\le c\le1$
for small $x$ and $\|\tau\|_1=1/c$. Its characteristic function
is $e^{-c|v|^2/2}$ by the geometric trace. The characteristic
of the integral multiplies this by $\mathcal F f(v)$.
Smoothing and heterodyne detection contribute
$e^{-(2Ml+l)|v|^2/2}$, leaving the signal factor
$\phi(\sqrt{Ml}\,v)$ or $\phi(-\sqrt{Ml}\,\bar v)$.
This proves the identity by \eqref{test}.

In an eigenbasis of $\omega'$ majorize the integrand on each
diagonal by replacing $\tau$ with $|\tau|$. The integral of the
resulting diagonal weight without $f$ equals $\|\tau\|_1$
by Weyl orthogonality. Jensen on each diagonal, then summation,
give $\tr(\omega')^j\le\|\tau\|_1^j\|f\|_j^j$.

\smallskip
\noindent\emph{Undoing the repair.}
For the original branch, removing the polar repair costs
$O(\sqrt{p_i})$ in trace norm. Hence for $2\le j\le4$
\[
 \tr\omega_i^j
 \lesssim_j x^{j-1}(1+\log(1+K))^{2j-2}
             \log^{\,2\mathbf 1_{\{j=4\}}}(e/x)+\sqrt{p_i}.
\]
This follows from \eqref{profile} and the Lipschitz bound for the
$j$th power of a Schatten norm on its unit ball. For larger $d$
the right side already dominates one. Averaging uses
$(1+\log(1+K))^{2j-2}\lesssim_j1+K$, with no measurable choice
of repairs needed. Convexity handles coarser records.
Interpolation with trace one gives $1<j<2$.
Jensen applied to $-\log$ gives the entropy claims, with von Neumann
entropy bounded below by the order-two entropy. Conversely, take
the grid with $n=M/x^2$. The discarded mode has mean $O(1/x)$
by the vacuum transformation. Its entropy is at most the thermal
entropy at that mean by nonnegativity of relative entropy, hence at
most $\log(1/x)+O(1)$.

Finally the successful Bell projection of the active part on a
refined branch gives a substate of $\omega_i$ of rank at most $r$
by Section~\ref{rank}. Its mean trace is at least $1-2P$, since
the completion has conditional Bell overlap at most $1/M$.
Cauchy gives $1-2P\le\sqrt{r\,\E\tr\omega_i^2}$. More generally
$(1+\log(1+K))^2$ is concave in $K$, so the same argument gives
\[
 1-2P\lesssim \sqrt{rx}\,(1+\log(1+P e^{\beta/x}))
\]
even without the multiplier hypothesis. The term $\sqrt P$ in the
purity bound is absorbed by splitting at $P=e^{-\beta/(2x)}$.
\end{proof}

\section{A test for the multiplier and its limitation}\label{peaks}

There is an elementary check on the value at $h=0$. It also
indicates why one should be careful about inferring pointwise
structure from good performance.

\begin{prop}\label{dilute}
For vacuum loss or gain and an isometric code, take a fixed number
of points $u_i$ with pairwise distances bounded below and
$L(u_i)$ bounded below by a positive constant. As $x,p\to0$ one has
\[
 p\ \ge\ (1-o(1))\,\tfrac14\sum_i L(u_i)e^{-|u_i|^2/x}.
\]
In particular six such responses with $L(u_i)=1-o(1)$ at squared
radii $\beta+o(x)$ force a multiplier at least $3/2$ in the limit.
Yet at any fixed $M$ and fixed nonzero noise of either type,
finite-mean isometries exist approaching the unrestricted infimum
with $T$ tending uniformly to zero on every compact set.
\end{prop}

\begin{proof}
Put $q_i=e^{-|u_i|^2/(2x)}$ and $S=\sum q_i^2L(u_i)$.
Use the unnormalized Bell projection in Section~\ref{paired}.
Pair \eqref{test} with $q_i T(u_i)$ and sum. The left response
is $S$. Each linear term costs at most $(1+o(1))\sqrt{pS}$.
Indeed in the squared norm of the synthesis with coefficients
$q_i T(u_i)$ the projected Gram is dominated by the full scalar
Gram. Its diagonal is one and its off-diagonal moduli are at most
$e^{-|u_i-u_j|^2/(2x)}$. The same argument uses the negatives and
adjoints for the other term. The remaining term costs
$2p\sum q_i=O(p\sqrt S)$. Divide by $\sqrt S$ and square.
For the grid at $h=0$ in Proposition~\ref{gridprop}, the six
lattice responses do have this size by \eqref{thermal}, since
$b_n-a_n=O(1/n)$ and $G\to I$.

For the second assertion start with any finite-level isometry and
decoder. They can approximate the infimum by Proposition~\ref{flag}
and finite-level projection with polar normalization.
Given a fixed disk and $\epsilon>0$, choose a small central disk on
which $\nh T<\epsilon$ by continuity. Form
\[
 U=k^{-1/2}\sum_{j=1}^k D(d_j)V
\]
using points in $[-k^4,k^4]^2$ at distances at least $k$.
They may be chosen to have
\[
 \left|k^{-1}\sum_j e^{2\ii\sigma(u,d_j)/\sqrt M}\right|\le\epsilon
\]
on the remaining compact annulus. Indeed take independent uniform
points. The separation failure probability is $O(k^{-4})$.
The expected complex average tends uniformly to zero there by the
two sinc factors. On a net of mesh $c\epsilon/k^4$ in the annulus
apply the exponential tail bound to each real and imaginary part
and take a union bound over polynomially many points. Indeed a
centered part lies in $[-2,2]$, so by convexity its moment generating
function at $t$ is at most $\cosh(2t)\le e^{2t^2}$. Markov and
independence give a bound $2e^{-kc'\epsilon^2}$ per test.
The Lipschitz constant is $O(k^4)$, which proves existence for
all sufficiently large $k$.

Uniformly on the disk the off-diagonal contribution to the
compression has norm $O(k e^{-c k^2})$ by the Gaussian times
polynomial formula on fixed number levels. Thus $U^*U\to I$,
and the diagonal contribution to the traceless response is $T$
times the complex average. Polar normalization changes this by
$o(1)$. All finite sums have finite mean.
To recover, heterodyne effects for the nearest output center form
a measurement $(F_j)$ on the signal. Use its square-root instrument,
undo the indicated shift and decode. In each displaced branch
the wrong-cell probability on the Bell input is $O(k^{-2})$
by the finite second moment of the recentered heterodyne outcome
and nonzero signal gain. Here constants can depend on the starting
code and channel. Appending the label coherently by the square roots
differs on that branch from ideal labeling in squared vector norm by
$2-2\langle\sqrt{F_j}\rangle\le2\langle I-F_j\rangle$.
The sum with weights $1/\sqrt k$ thus costs $O(k^{-1/2})$ in vector
norm. Discarding the ideal labels gives the starting logical channel.
Taking successively larger disks and smaller tolerances proves the
claim.
\end{proof}

One may choose these accuracies anew at each $x$, even below
$e^{-\beta/x}$ for the error tolerance. The construction offers
no uniform energy price. It rules out a universal pointwise peak
premise before localization. Sections~\ref{sharpstart}--\ref{sharpend}
recover a profile statement on suitable bounded-cost branches.

\section{A strict ceiling from the short argument}\label{hard}
A hard photon ceiling $H$ means that the incident state is supported
on the number levels $0,\ldots,H$. It suffices to impose this on the
maximally mixed input, since every other input is dominated by a
multiple of it. Positivity passes the restriction to almost every
refined preparation branch.

Here is an independent proof of the necessary order in
Theorem~\ref{resources}, even allowing a power of $1/x$ in the
multiplier. We first record a version of the analytic estimate that
we will use again. The width of the region of small boundary values,
rather than the degree of a polynomial, gives the logarithm.

\begin{lemma}\label{strip}
Let $0<h\le a\le a_0<1/4$. Suppose $f$ is analytic across the closed
strip $|\operatorname{Im} z|\le1$ and
$\log |f(z)|\le D|\operatorname{Im}z|+E$ there, with $D,E\ge0$.
Suppose on the real interval $[-1,1]$ the logarithm is at most
$Ch/x$ and on $[-a,-h]$ it is at most
\[
              (-\ell |t|+Ct^2+Ch)/x .
\]
Then
\[
 \log|f(0)|\le\frac{2h}{\pi}
 \left[D-\frac{\ell}{\pi x}\log(a/h)+O(1/x+E)\right].
\]
\end{lemma}
\begin{proof}
In the upper half of the strip subtract $Dy$ at $z=v+\ii y$.
The subharmonic function is bounded above. The Poisson kernel of
the lower edge is
$\sin(\pi y)/(2(\cosh(\pi(t-v))-\cos(\pi y)))$, by the exponential
map to the upper half-plane. The upper edge has mass $y$ and the
lower edge outside $[-1,1]$ has mass $O(y)$ for $|z|=h$.
The bounded-above comparison follows also by mapping to a disk and
using reverse Fatou on concentric circles. On $2h\le |t|\le a$ the
kernel is
\[
             \frac{y}{\pi t^2}\big(1+O(h/|t|+t^2)\big).
\]
Integrating on the negative side there gives
$-\ell y\log(a/h)/(\pi x)+O(h/x)$, including the constant error
on the remaining interval. If $a<2h$ the logarithm costs $O(h/x)$.
Use reflection for the lower half and submean on the circle,
where the mean of $|y|$ is $2h/\pi$.
\end{proof}

Suppose $P\le\mathcal B(x)e^J$, $1\le J=o(1/x)$.
At the \emph{original} noise level take a pure branch of error
at most $2P$ and use Lemma~\ref{repair} with the indicator above
$H'=\max(H,M-1)$. The repaired isometry has ceiling $H'$,
error $O(P)$ and energy $E_1\le H'+1$. Put $T_*=\sqrt{H'/M}$,
$h=x(J+\log(1/x))$. Use the planar test with outer radius
$\ell+h$. Equations~\eqref{surplus}--\eqref{S} give
\[
 \sup_{|u|\le\ell+h} L(u)\gtrsim h/(1+T_*^2).
\]
Indeed the surplus contributes at least a constant times $hS$ and
the positive part of the test has bounded integral.

Choose a maximizing ray and radius $q$, and a traceless matrix of
unit normalized Hilbert norm in the direction of $T$ there. Pair it
with $W$ along the ray at signed radius $q+z$, giving $f(z)$.
Then $|f(0)|=\sqrt{L(q n)}$ with $n$ the ray direction.
On real arguments $|f|\le1$. For complex arguments,
\[
  |f(v+\ii y)|\le \exp(2T_* |y|+y^2/(2M)).
\]
Indeed the finite matrix elements continue as Gaussians times
polynomials. Split the imaginary translate into two equal factors
on the sides of a real unitary. The squared norm of either factor
on a unit cutoff vector is the expectation of the full imaginary
translate. Normal ordering gives the scalar $e^{y^2/(2M)}$ times
the squared norm of an exponential of $a$ with coefficient of
modulus $|y|/\sqrt M$. On this subspace $\op a\le\sqrt{H'}$.
This proves the bound without a dimension factor.

On $-a_0\le t\le-h$ we have $|q+t|\le\ell+h-|t|$.
Equation~\eqref{interior} gives precisely the real-axis hypothesis
of Lemma~\ref{strip}. We may suppose $xT_*\le\log(1/x)$ since
otherwise the conclusion already follows. Thus
$\log|f(0)|\ge-O(\log(1/x))$. The lemma gives
\begin{equation}\label{basiccap}
 x\sqrt{H/M}\ge
 \frac{\ell}{2\pi}\log\frac{1}{x(J+\log(1/x))}-O(1).
\end{equation}
The bound diverges, so $H'=H$ eventually.
For polynomial slack the logarithm is
$\log(1/x)-\log\log(1/x)-O(1)$. This already proves the stated
lower coefficient in the squared normalization. It uses neither
the first tap nor the weighted estimates. The next section gives
a matching order, and Section~\ref{soft} removes the extra
$\log(1/x)$ inside the parentheses.

A small violation probability has different consequences. For
example, the Gaussian grid at $n=M/x^2$ has a bounded error
multiplier. On the mixed input its probability above
$C_k n\log(1/x)$ is at most $x^k$ for every fixed $k>0$ with
suitable $C_k$. Indeed multiplying the filtered comb by
$e^{N/(4n)}$ simply widens the envelope, with bounded resulting
norm by the same Gram estimate as in Section~\ref{construct}.
Markov's inequality proves the assertion. Such a polynomial tail
does not enforce the hard support law.

\section{A finite packet and its receiver}\label{finite}
We prove a simultaneous upper bound. Take $1\le J\le u_0/x$,
$u=xJ$, with $u_0$ a sufficiently small absolute constant. The
target is $C\mathcal B(x)e^{CJ}$. We will use one packet of mean
$O(M/u^2)$, and obtain the hard ceiling
\begin{equation}\label{packcap}
             H\le C M x^{-2}\log^2(2+1/u).
\end{equation}
Shrinking the spatial support of a fixed smooth aperture does not
by itself control this last quantity. We choose its Fourier transform
so that moments of order $k$ cost powers of $\log(2+k/J)$.

\subsection{Aperture and moments}
Keep the ordinary Fourier convention of Section~\ref{packet} with
inverse measure $\dd\nu(s)=\dd^2s/(4\pi)$. Set $w=x/\sqrt M$.
Let $j$ be the real compact aperture called $f$ there and $F_0$ its
transform. By integration by parts as in \eqref{tilt} and the lower
bound for $|F_0|$, for real $s$ and complex $z$,
\begin{equation}\label{complexj}
 |F_0(s+z)|+|\nabla F_0(s+z)|\le C e^{C|z|}|F_0(s)|.
\end{equation}
Indeed the differentiated multipliers are exponentials on a fixed
compact set times polynomials, also after inserting a coordinate.
There is no division by a complex translate.

Fix $\tau=10^{-2}$, $T_0=10^5$, and a small positive $\varepsilon$
with $\varepsilon T_0\le .01$. Write
\[
 L_0(s)=\cosh(\varepsilon s_1)+\cosh(\varepsilon s_2),\quad
 A(s)=J(L_0(s)-2),\qquad F_*(s)=e^{-A(s)} F_0(Js).
\]
Let $g$ be the inverse transform of $F_*$. It is real. Take
$k=\lceil 1/x\rceil$ and a smooth cutoff $0\le\chi\le1$ equal
to one for $|a|\le\tau/(2x)$ and zero for $|a|\ge\tau/x$,
with $\|\partial_n^i\chi\|_\infty\le(Ckx/\tau)^i$ through order
$k$ in every unit direction. Convolve the indicator of the disk
of radius $3\tau/(4x)$ with $k$ smooth probability bumps of radius
$\tau/(4kx)$, differentiating distinct factors. Set
$f=\chi g/Z$, $Z=\|\chi g\|_2$. Use the isometry $V=A_wV_0$.
The proof of Section~\ref{packet} applies since
$4w\tau/x<\ell/\sqrt M$.

The inverse transform of $e^{-A}$ is bounded by
$C_\varepsilon e^{2J-T_0|a|}$. Shift the contour by $\ii T_0 a/|a|$.
On every intermediate translate the real part of $L_0$ is at least
$\cos(.01)L_0(s)$, giving integrability and vanishing end faces.
Convolution with $J^{-2}j(a/J)$ therefore gives
\[
 |g(a)|\le C_\varepsilon\exp(2J-T_0(|a|-J)_+).
\]
Take $u_0\le\tau/8$. By Plancherel, uniformly for $|\theta|\le8$,
\begin{equation}\label{cutL2}
 \|\widehat{\chi g}(\cdot+\ii\theta)-F_*(\cdot+\ii\theta)\|_{L^2(\nu)}
                 \le C_\varepsilon e^{-350/x},\qquad Z\asymp J^{-1}.
\end{equation}
Indeed the norm is the weighted spatial tail with weight
$e^{\theta\cdot a}$. For normalization use $\|F_0(J\cdot)\|_2$
above and integrate on a sufficiently small disk of radius $c/J$
below, where $A$ stays bounded.

For $1\le i\le k$, uniformly in direction,
\[
 \|\partial_n^i f\|_2\le[C\log(2+i/J)]^i,\qquad
 \|\partial_n f\|_2\le C/J .
\]
For the first estimate, $L_0(s)\ge\cosh(\varepsilon|s|/\sqrt2)+1$
gives $\sup_s |s|^i e^{-A(s)}\le[C\log(2+i/J)]^i$ by maximizing
in the radius. Apply Plancherel and Leibniz. For the second, use
the finite second moment of $|F_0|^2$ and the exponentially small
tail on the support of $\nabla\chi$.

Along $z=wtn$ the characteristic function near zero is $b_0(tn)$
on every unit codeword. It equals the matrix coefficient on $f$ of
translation by $tn$ times a phase linear in $t$ of slope
$\pm w^2\sigma(a,n)$. The two generators commute. Differentiating
at zero is justified by the Schwartz kernels. The $2i$-th moment
root of the physical generator of $D(tn)$ is therefore at most
$w^{-1}(\|\partial_n^i f\|_2^{1/i}+w^2\tau/x)$ by Minkowski.
Angular averaging its $2i$-th moment kills off-diagonals in number.
On level $m$ the second moment is $2m+1$, hence Jensen gives
\[
  \|V^*(2N+1)^i V\|_{\rm op}\le
       [CM x^{-2}\log^2(2+i/J)]^i,\qquad
  \op{V^*(N+1)V}\le CM/u^2 .
\]
At $i=k$ choose the constant in \eqref{packcap} so that the
discarded probability is at most $e^{-20/x}$. Project onto these
levels and multiply on the right by the inverse square root of
the new Gram matrix. The operator-norm change is $O(e^{-10/x})$,
which bounds the increase in half diamond distance by purification
with the same recovery. We construct that recovery on the unprojected
code first and compress it only after projection.
All positive number-moment bounds increase by a factor at most
$(1-e^{-20/x})^{-1}$. In particular for the projected code,
\begin{equation}\label{upperoccup}
 \Pr\{N>B^2M/x^2\}\le C\exp(-c J e^{cB})\qquad(B\ge B_0).
\end{equation}
Here and below this construction's probabilities are uniform in
the input. To see the estimate for large $B$ below the ceiling,
choose $i=\lfloor J e^{cB}\rfloor$ with $c$ small, so $i\le k$
by \eqref{packcap} and the moment bound gives at most $2^{-i}$
before Gram correction. Fix $B_0$ sufficiently large for these choices.

\subsection{Additive displacements}
We use primitive-cell decoding as in Shaw, Doherty and Grimsmo
\cite{Shaw}, before the final number projection.
Let $\mathcal V$ be the open triangular Voronoi cell of $\Lambda$
about zero. On packets supported there in the physical displacement
coordinate, \eqref{comb} identifies the logical space tensored with
$L^2(\mathcal V,\mu)$ isometrically with a subspace of the oscillator.
Indeed in mixed inner products only the central delta occurs.
First use smooth functions compactly supported inside and then
density. Undo this isometry, discard the packet label and use
replacement on the complement.

For a fixed physical shift $z$ the translated aperture, including
its Weyl phase, splits according as $z+wa$ lies in $\mathcal V$
or outside. These two maps have orthogonal ranges and scalar
Grams by the same mixed identity on the translated support,
whose diameter is below the lattice spacing. The first map decodes
to the input times one syndrome vector. The decoded second map has
zero component along that vector by orthogonality for all logical
labels. Thus cross terms vanish on discarding the syndrome and
the half diamond cost is at most the mass outside. Boundary sets
have measure zero. For fixed $a$ the six half-space tests on the
Gaussian shift cost at most
\[
 C\sqrt x\exp[-(\ell-2x|a|)^2/x]
 \le C\mathcal B(x)e^{4\ell|a|}.
\]
The integral against $|f|^2$ is at most $C\mathcal B(x)e^{CJ}$
by the spatial bound on $g$ and \eqref{cutL2}.

\subsection{Vacuum devices and the Fourier remainder}
In \eqref{dyads} change variables from $y$ to $s=s(y)$, writing
$p_\xi(y)\dm(y)=P_c(s)\dd\nu(s)$ with $c=\sqrt M\,\xi$, $r=|c|$.
We keep the sign of both displacements in that equation.
Write $\sigma(a,b)=a^{\rm T}\Omega b$ so $\Omega^2=-I$.
With $d=(1-\eta)/l=\pm1$ and $D_c\cdot a=\sigma(c,a)/M$,
\begin{align*}
 P_c(s)=\iint & f(a)f(b)
 e^{-\ii s\cdot(a-b)-c\cdot(a-b)+\ii xD_c\cdot(a+b)}\\
 &{}\times\exp\!\left(\frac{x^2}{2M}
 [d|a-b|^2+2\ii\sigma(a,b)]\right)\dm(a)\dm(b).
\end{align*}
Indeed the Weyl phase of Section~\ref{packet} is
$w\sigma(\xi,a+b)+w^2\sigma(a,b)$ and $\eta w/l=\sqrt M$.

A four-dimensional Gaussian integral handles the entire quadratic
factor. Take $q^2=d$ and independent standard real Gaussian
two-vectors $G,H_1$. Write $U=(G,H_1)$ and set
\[
 X=qG/\sqrt M,\qquad
 Y=[q^{-1}(-d I-\ii\Omega)G+qH_1]/\sqrt M .
\]
Both transpose covariances are $dI/M$ since
$(-dI-\ii\Omega)(-dI+\ii\Omega)=0$. The cross covariance is
$(-dI+\ii\Omega)/M$. Thus the second exponential is
$\E e^{x(a\cdot X+b\cdot Y)}$, with bilinear dot products.
Consequently $P_c=\E[\widehat f(z_1)\widehat f(z_2)]$ in the
ordinary transform convention, where
\[
 z_1=s-\ii c-xD_c+\ii xX,\qquad
 z_2=-s+\ii c-xD_c+\ii xY .
\]
Compact support justifies the interchange. By shifted Plancherel
and Cauchy the $L^1(\nu)$ norm of this product for each $U$
is at most $e^{2\tau r/x+4\tau|U|}$ since
$|X|,|Y|\le\sqrt{5/M}\,|U|$. In particular all terms with $r>3$
have total trace norm $O(e^{-5/x})$ in \eqref{dyads}. The
second nonzero squared radius is $3\beta$ and the scaled lattice
is fixed. The estimate also bounds the sum of the absolute
coefficients before integration against the unit dyads.

For $r\le3$ put
\[
 \widetilde P_c=Z^{-2}\E\big[1_{\{|U|\le1/x\}}F_*(z_1)F_*(z_2)\big].
\]
Both imaginary shifts on this event are below $8$.
For fixed real $s$ and $|z|\le8$ we have
\[
 \operatorname{Re} L_0(s+z)\ge e^{-8\varepsilon}\cos(8\varepsilon)L_0(s),
 \qquad |L_0(s+z)-L_0(s)|\le C\varepsilon |z|L_0(s).
\]
Hence the shifted uncut transforms have $L^2$ norm at most
$Ce^{CJ}$ by \eqref{complexj}. By \eqref{cutL2} and Cauchy on
the difference of products, decreasing $u_0$ if necessary,
\begin{equation}\label{l1error}
           \|P_c-\widetilde P_c\|_1\le C e^{-300/x}.
\end{equation}
On the omitted Gaussian event use only the compact product bound
above, whose tail costs $C e^{2\tau r/x-1/(4x^2)}$.
All subsequent constants in exponents multiplying $J$ can be
fixed before choosing $u_0$. Multiplicative constants may depend
on the fixed kernel and $\varepsilon$.

\subsection{A positive comparison density}
With $B(s)=|F_0(Js)|^2$, the translate estimates give
\[
 |\widetilde P_c|\le C Z^{-2} e^{CJ-1.98 A(s)}B(s).
\]
On $A(s)\le100/x$ the central term satisfies
\[
       \operatorname{Re}\widetilde P_0(s)
                  \ge\tfrac34 Z^{-2}e^{-2A(s)}B(s).
\]
For clarity, on the retained event the two changes in the exponent
at $c=0$ total at most $C\varepsilon(100+2u)|U|$ since
$xJ L_0(s)\le100+2u$. By \eqref{complexj} and integration along
line segments, the relative change of the product of the $F_0$
factors from $B(s)$ is at most $Cu|U|e^{Cu|U|}$. Thus the
expected relative error is bounded by the omitted probability plus
$\E[C'(102\varepsilon+u)|U|e^{C'(102\varepsilon+u)|U|}]$.
Choose the fixed kernel first, then $\varepsilon$ and $u_0$
sufficiently small. Gaussian integrability proves the assertion.

The true $P_0$ is real by exchange of $a,b$, with integral one
by inversion at zero. Normalize
$\max(P_0,\frac12 Z^{-2}e^{-2A}B)$ to a probability $P_0^+$.
On the central region \eqref{l1error} pays for the increase.
On the complement integrate the preceding majorant using
$\int B\dd\nu=J^{-2}$ and take $u_0$ small. We obtain
\[
 \|P_0^+-P_0\|_1\le C e^{-90/x},\qquad
 P_0^+\ge c_0 Z^{-2}e^{-2A}B .
\]
For either sign of $S=s(v_\xi/2)$ on the first shell,
$|S|=r/\eta\le4$. Since $L_0(s+S)\le e^{4\varepsilon}L_0(s)$
and $B(s)\le C e^{CJ}B(s+S)$ by \eqref{complexj},
\begin{equation}\label{ratio}
 \int\frac{|\widetilde P_c(s)|^2}{P_0^+(s+S)}\dd\nu(s)
 \le C Z^{-2}e^{CJ}
 \int e^{-(3.96-2e^{4\varepsilon})A(s)} B(s)\dd\nu(s)\le C e^{CJ}.
\end{equation}
A pointwise comparison as in Section~\ref{packet} would be too
strong. Even for the factor $e^{-A}$ alone at $J=1$ the logarithm
of the ratio of $|e^{-A(s-\ii c)}|^2$ to the geometric mean of
the two translated real densities is
$2\sum_i\cosh(\varepsilon s_i)
[\cosh(\varepsilon S_i)-\cos(\varepsilon c_i)]$.
It is unbounded.

\subsection{Recovering with one decoder}
Let $\mathcal E$ be the physical complementary channel of this code.
For a map $F$ to a purifying space tensored with the environment
write $\mathcal T_F(\rho)=\tr_{\rm pur}F\rho F^*$.
Realize the constant comparison channel by
\[
 (V_1\psi)(s)=\sqrt{P_0^+(s)}\,\psi\otimes\ket{y(s)}
\]
in a direct integral with measure $\nu$, where $y(s)$ now denotes
the inverse coordinate. For one member of each opposite pair on the
first shell, put $S=s(v_\xi/2)$ and
\[
 (D_\xi\psi)(s+S)= e^{-\beta/(2x)}
  \frac{\widetilde P_c(s)e^{\ii\theta(s)}}{\sqrt{P_0^+(s+S)}}\,
        W_\xi\psi\otimes\ket{y(s)-v_\xi/2}.
\]
Choose the phase by writing the dyad in \eqref{dyads} as
$e^{\ii\theta(s)}\ket{y(s)-v_\xi/2}\bra{y(s)+v_\xi/2}$.
The cross term with $V_1$ produces this directed contribution
because $\tr(W_\xi\rho)$ is the functional corresponding to
$W_\xi^{\rm T}$ in the Choi matrix. Since $P_{-c}=\overline{P_c}$
by exchange of $a,b$, use the adjoint approximation for the
opposite point. With $D=\sum D_\xi$, \eqref{ratio} gives
$\op D^2\le Ce^{-\beta/x+CJ}$.

The residual has a signed decomposition
$\mathcal T_{R_+}-\mathcal T_{R_-}$ with
$\op{R_\pm}^2\le C e^{-5/x}$. Indeed use positive and negative
parts for the central difference. For a pair of opposite errors
with coefficient $b$, polarize the two isometries $X_1,X_2$
in the dyad using $\sqrt{|b|/2}(e^{\ii\arg b}X_1\pm X_2)$.
Each squared norm costs at most $2|b|$. Take orthogonal sums and
integrals using \eqref{l1error} and the outer shell bound.
Thus there is an exact equality of completely positive maps
\[
       \mathcal E+\mathcal T_{D\oplus R_-}
                =\mathcal T_{(V_1+D)\oplus R_+}.
\]
Here every direct sum uses orthogonal \emph{purifying} spaces.
Dilations of equal maps align by an isometry on the purifying
system after enlargement. Indeed the environment slices of their
columns have identical Grams, and one extends the resulting
isometry of spans. Restrict the alignment on the left to the
actual received summand. This is a physical receiver isometry,
with target enlarged inside a logical output times ancilla.
The decoded isometry differs from $V_1$ by at most
\[
      \sqrt{\op D^2+\op{R_+}^2}+\sqrt{\op D^2+\op{R_-}^2}
\]
by the triangle inequality. Projecting onto the ideal ancillary
vector of $V_1$, the orthogonal remainder therefore has squared
norm $O(e^{-\beta/x+CJ})$. The retained logical block has squared
modulus equal to identity minus the Gram of this remainder.
A final polar rotation puts it within $O(e^{-\beta/x+CJ})$ of
identity. The discarded completely positive term costs at most
the same order in diamond norm by its dilation. This proves the
promised half diamond bound without a dimension factor.

\subsection{Compressing the receiver}
For loss or gain, \emph{any} isometric code with ceiling $H$ and
half diamond error $p$ admits a decoder with active rank
\[
      r=\left\lceil 2(e-1)l(H+1)+(2\beta+1)/x\right\rceil
\]
and error at most $p+2e^{-(\beta+1/2)/x}$. Indeed on level $m$
the generating function of discarded number is
$(1+l(z-1))^m$ for loss and $(1-l(z-1))^{-m-1}$ for gain,
by the binomial and two-mode squeezing expansions. Phase covariance
kills off-diagonals. At $z=e$ Markov gives a tail above or at $r$
bounded by $v=e^{-(2\beta+1)/x}$ for every input.

Let $J_1$ be the recovered dilation and let $B_\xi$ be its logical
block against a vector $\xi$ in the unit ball of the discarded
port tensored with the decoder ancilla. For each logical density
$\rho$ the maximum of $\operatorname{Re}\tr\rho B_\xi$ equals the
root entanglement fidelity by projecting on an ideal purification,
and is at least $\sqrt{1-p}$ by the trace distance test.
The compact convex argument of Section~\ref{gridlimit} gives one
$\xi$ with $\operatorname{Re} B_\xi\ge\sqrt{1-p}\,I$.
Shortening $\xi$ to the first $r$ discarded levels changes the block
by at most $\sqrt v$, since one may project $J_1$ instead.
Retain only the span of the resulting at most $r$ vectors in the
\emph{decoder ancilla} and complete by replacement. The discarded
light is never accessed. The shortened contraction gives a Kraus
block of the logical map, extending a contractive row to an isometry.
The polar correction and one-block estimate of
Section~\ref{gridlimit} bound the error by
$1-(\sqrt{1-p}-\sqrt v)_+^2\le p+2\sqrt v$.
This proves the vacuum receiver assertion of Theorem~\ref{resources}.

For completeness, a dimension argument gives the additive
construction active rank $O(x^{-2}\log^2(2+1/u))$.
An additive channel is loss followed by gain $1+s$, with net
amplitude one. By the same generating function bound the output
lies in the first $m_0=\lceil 2(H+1)+(2\beta+1)/x\rceil$ levels
except for probability at most $v$.

To see the saving of a factor $M$, suppose the original error is
$p$ in half diamond distance. Choose the common vector $\xi$ above,
normalizing it to a unit vector. Then
$\op{J_1-I\otimes\xi}^2\le 2p$. On the tracial input, project the
logical output and decoder ancilla onto the image of the first
$m_0$ levels under the decoder isometry. This loses mass at most
$v$ for the actual dilation and $(\sqrt v+\sqrt{2p})^2$ for
$I\otimes\xi$. The latter marginal is $I/M$ tensored with the
decoder-ancilla marginal of $\xi$. Its top $m_0$ eigenvalues
therefore fit within the first $\lceil m_0/M\rceil$ Schmidt
labels of $\xi$. Retain these labels in the decoder and complete
by replacement. On every input the lost squared norm is
at most $(\sqrt v+2\sqrt{2p})^2$ by the operator bound.
This bounds the additional half diamond cost by considering the
discarded completely positive branch and its replacement.

\section{A lower bound on the actual occupation tail}\label{soft}
The hard support argument uses a single response and loses its
normalization when an arbitrarily small tail is removed. We now
retain a whole annulus. Its inward motion can be tested against
the original matrices on that annulus. This recovers the full
linear rate of decay needed in the strip estimate.

\begin{theorem}\label{tail}
For all three channels suppose $P\le\mathcal B(x)e^J$ with
$1\le J=o(1/x)$. Let $p_B$ be the incident probability above
$B^2 M/x^2$ on the maximally mixed input. Uniformly for $B\ge1$,
\begin{equation}\label{tailclaim}
 \min\{1/x,\log(1/p_B)\}\le C J\exp(2\pi B/\ell).
\end{equation}
This includes $p_B=0$ by continuity of the minimum.
\end{theorem}

In particular for a bounded multiplier every fixed multiple of
$M/x^2$ leaves a positive lower bound on the probability above it.
Taking $p_B=0$ gives the strengthened hard ceiling, using
\eqref{basiccap} first to ensure $B\ge1$. Compare \eqref{upperoccup}.
We do not assert equality of the rates in $B$.

\subsection{Simultaneous localization}
We need consider only $B\le\log(1/(xJ))$, since otherwise
\eqref{tailclaim} is automatic. Perform the first tap of
Lemma~\ref{tap} or Section~\ref{disk}, keeping both the original
and recentered descriptions of each branch. In the original frame
the averaged number tail above $(B+1)^2 M/x^2$ is at most
$p_B+e^{-c/x^2}$. Loss can only decrease number. For the first
amplifier use the generating function in Section~\ref{finite} at
$e$. Starting below $B^2M/x^2$ the log moment of the added number
is $O(1+B^2)$ since the excess gain is $O(x^2/M)$.
The gap is at least $M/x^2$. For the first additive channel of
variance $s_0$, cascade transmission $1/(1+s_0)$ and gain $1+s_0$,
an identity by characteristic functions. All three number laws
depend only on the input diagonal.

Select one branch with error, recentered mean of $N+1$ and
original-frame tail at most four times their respective averages.
Zero costs vanish almost surely. Use the full polar isometry
in the original frame. The change in normalized column norm
is $O(\sqrt P)$, so the tail is $O(p_B+e^{-c/x})$ by squaring
the projected norm. Before repair, the cosine estimate on the
recentered branch gives $|\phi|\ge3/4$ on a disk of radius
$c x$. Undoing a displacement changes only the phase, and repair
changes the characteristic uniformly by $O(\sqrt P)$. Thus
$m\gtrsim x^2$. This is the reason for using the tap even though
we have information on the incident tail.

For the rest of the proof rename the remaining noise $x(1-x)$
as $x$. The old and new scales differ by a bounded factor, the
old radius bound is covered by $(B+1)\sqrt M/x$, and the new error
$p$ satisfies $p/\mathcal B(x)\le e^{C_1J}$ with an absolute
$C_1$, since the inverse parameters differ by $O(1)$. It suffices
to prove \eqref{tailclaim} in these units. In particular $BxJ=O(1)$.

\subsection{An annulus carrying the test}
Take $d=D xJ$ with $D$ a sufficiently large absolute constant.
In this section write $B_d=dm+Z$ for the quantity denoted by $B$
in Section~\ref{local}, so $B$ continues to index the occupation
tail. We have
\[
 c x^3\le B_d\lesssim d^3,\quad m\lesssim d^2,\quad
 \|G_1*Q\|_3\lesssim d^{4/3}
\]
by \eqref{free}, \eqref{profile} and its smoothing argument,
valid also for the additive isometry before transfer to a port.
Here $K_d\le e^{-(D-C_1)J}$. The local positive-definiteness
argument bounds the integral of $G$ on any fixed disk by $Cd^2$.

We claim that $Z$ can be made smaller than any fixed multiple
of $x^3$ by taking $D$ large and then $x$ small. In fact the
pairing of Section~\ref{paired} gives
\[
 Z\lesssim K_d^{1/2}x^{3/4} B_d^{3/4}+o(x^3).
\]
To check the use of that proof when $Z\le d^3$, observe that
\eqref{L3} and \eqref{integrated} need only $B_d\gtrsim x^3$
to absorb the exponentially small terms. Clipping the interior
costs $O(x^{-4}e^{-c/\sqrt x})$ in absolute value by
\eqref{interior}. Keep this as an additive error instead of
dividing by $Y$, and similarly keep the quadratic term in
\eqref{vac}, bounded after rescaling by $Cpx^2 e^{(\beta-d)/(2x)}$.
Both are $o(x^3)$. The claim follows from
$(DJ)^{9/4} e^{-(D-C_1)J/2}\to0$ uniformly in $J\ge1$ as $D$ grows.

Now dilate the planar test to squared radius $\beta+x$.
By \eqref{surplus} and \eqref{lpidentity},
$\int(\beta+x-|u|^2)_+L\dm\gtrsim xm\gtrsim x^3$.
The part below squared radius $\beta-2d$ is at most $3Z$.
Take a real smooth $0\le\omega\le1$ equal to one for
$||u|^2-\beta|\le2d$, vanishing beyond $3d$, by scaling a fixed
bump in squared radius. We have proved
\begin{equation}\label{anntest}
        \int\omega L\dm\gtrsim x^3/d.
\end{equation}

\subsection{Sliding a fixed test}
With normalized matrix inner product linear in its second argument, put
\[
  F(t)=x^{-2}\int\omega(u)\langle T(u),T(\alpha u)\rangle_{2,M}\dm(u),
       \qquad \alpha=1+t/\ell .
\]
For $|t|\le1$ this is $O(J^2)$ by the local integral bound.
For $-a_0\le t\le0$, with small fixed $a_0>0$, we claim
\begin{equation}\label{slide}
        |F(t)|\le C\exp\!\left(CJ+\frac{\alpha^2\beta-\beta}{2x}\right).
\end{equation}
If $d\ge\sqrt x/10$, \eqref{interior} suffices directly, since
every fixed power of $1/x$ is absorbed by $e^{CJ}$. Otherwise
use the same patches centered at $R n_j$ as in Section~\ref{paired},
$R^2=\beta-d$. They cover the support of $\omega$. We specify
the changes to the estimates to account for the moving argument.

Test the compression at $\alpha u$ with $T_j(u)$, keeping the
patches in $u$. For vacuum devices replace $A_x$ in \eqref{vac} by
\[
       \omega(u)\exp((\alpha^2|u|^2-\alpha^2\beta)/(2x)).
\]
The two linear terms may be estimated separately by reflection.
The quadratic contribution to $x^2|F(t)|$ costs at most
$Cp e^{CJ+\alpha^2\beta/(2x)}$. The adapted seminorm bound is
$D_j\le C e^{CJ}$ since the adapted normal coordinate is now
$O(1+d/x)$, and $d\ge x$. The Gram calculation replaces
$\theta,\gamma$ by $\alpha^2\theta,\alpha^2\gamma$ and $Q$ by
its pushforward under multiplication by $\alpha$.
Equation~\eqref{integrated} still holds with this change of measure
in the maximal function. Indeed after pulling the centers and
offsets back by $\alpha$ the rectangles are comparable, the offsets
have the same Lipschitz bound up to constants, and the $L^3$ change
of variables costs a bounded factor. The square sum still acts on
the original $T_j$. We obtain, up to the quadratic error,
\[
     x^4|F(t)|^2\lesssim p e^{\alpha^2\beta/x+CJ}
                    x^{-1/2} B_d^{3/2}.
\]
For additive displacements replace the two endpoints by
$v-\alpha u,v$, the density by $\rho_{\alpha u}$, $w$ by
the radial cutoff $\omega$ and $R^2$ in the exponential by
$\alpha^2\beta$. Use the same bump formula at every nonzero
$\alpha u$ in this range, with the Weyl phase evaluated at
the new endpoints.
Now $|2v-\alpha c_j|\lesssim\sqrt x$ and
$|4|v|^2-\alpha^2\beta|\lesssim d$. The adapted derivatives
are bounded as before since $\alpha$ stays in a fixed compact
interval around one. Thus $D_j(v)\lesssim x^{-1}e^{CJ}$
on a set of measure $O(d\sqrt x)$, giving
$\int D_j^2\dm\lesssim x^{-1/2}e^{CJ}$. The same scalar Gram
replacement is valid on differences of size $O(\sqrt x)$ and
the pushed-forward $Q$ is handled as above. This costs an extra
$x^{-1/2}$ on the right of the last display, canceled by $b(x)$.
Since $B_d^{3/2}\lesssim x^{9/2}(DJ)^{9/2}$, these bounds prove
\eqref{slide}. In particular no power of $1/x$ remains when $J$
is fixed.

\subsection{An analytic approximation at relative precision}
In physical coherent coordinates put
\[
 A_*=\int a(z)\proj z\dm(z),\qquad D_*=I-A_*,\qquad Y=D_*V .
\]
Use the indicator of the disk of radius $(B+3)\sqrt M/x$ convolved
with one radial smooth probability bump of radius $\sqrt M/(4x)$
and $\lfloor1/x\rfloor$ copies of a fixed such bump of radius
$\sqrt M/4$. Thus $0\le a\le1$, equal to one through
$(B+2)\sqrt M/x$ and zero beyond $(B+4)\sqrt M/x$.
Since $D_*^2\le D_*$,
\[
                \nh Y^2\lesssim p_B+e^{-c/x}=:p'.
\]
Indeed the radial integral on level $n$ uses a gamma variable of
shape $n+1$ and unit rate. For $n\le(B+1)^2M/x^2$ the tail beyond
$(B+2)^2 M/x^2$ is $O(e^{-cM/x^2})$, by the moment generating
function $(1-t)^{-n-1}$ at $t=1/(2(B+2))$.

For arbitrary columns $X$ use $\phi_X,T_X,Q_X$ as for $V$, with
no renormalization. Inserting the coherent integral for $D_*$ gives
$Q_Y\lesssim g_M*Q$ with $g_M(z)=M e^{-M|z|^2/2}$. This is
Cauchy with kernel $|\langle z|v\rangle|=e^{-|z-v|^2/2}$ of
bounded row integral, then rescaling. Thus $G_1*Q_Y$ has $L^1$
norm $O(p')$ and $L^3$ norm $O(d^{4/3})$. By interpolation
and Plancherel,
\[
     \int_{|u|\le b_0}|\phi_Y(u)|^2\dm(u)
              \lesssim (p')^{1/2}d^2 ,
\]
since the Gaussian transform factors are bounded below there.

Also $\nh{T_Y(u)}\lesssim e^{-c/x}$ on this disk.
Indeed $A_*$ is an integral of $D(v/\sqrt M)$ whose coefficient
is the rescaled transform of $a$ times the coherent Gaussian, by
Weyl inversion. Its absolute mass is $O((B+3)^2)$, and outside
any fixed small disk the mass is $O(e^{-c/x})$. For the first
bound use the disk area times the Fourier $L^1$ norm of the
largest bump. For the second, each small bump supplies a fixed
factor in the $v$ coordinate of modulus bounded strictly below
one there, by strict triangle inequality and decay at infinity.
Expand the two $D_*$ factors in the compression, including their
identity atoms. For both additional displacements small use
\eqref{interior} well inside the first shell. For the remaining
terms use $\nh T\le2$. The polynomial in $B$ is absorbed in
the exponential.

For $U_u=D(u/\sqrt M)$ and a fixed centered Gaussian $g$,
\[
 \int g(u)\nh{X^*U_u Y}^2\dm(u)
 =\int\widehat g(v/M)\overline{\phi_X(v)}\phi_Y(v)\dm(v).
\]
This is the Weyl trace identity of Section~\ref{lp} with two
different positive operators. Cauchy with the positive transform
bounds the left side by the geometric mean of the two corresponding
self integrals. Return to the self integrals in scaled displacement
$u$ \emph{before} localizing. By positive definiteness each is at most
a constant times its central integral, by the covering argument
of Section~\ref{local} and Gaussian summation. Using $X=V$ and
expanding $A_*V=V-Y$, we obtain on any fixed disk
\[
      \|T_{A_*V}-T\|_{L^2(\mu;2,M)}
                \lesssim d\big((p')^{1/8}+e^{-c/x}\big).
\]
A fixed-width restriction on the dual Gaussian would lose
uniformity in $M$.

Replace only $T(\alpha u)$ in $F$ by $T_{A_*V}(\alpha u)$ and
call the resulting function $f(t)$. On $[-1,1]$ the change is
bounded by $CJ^2(p_B^{1/8}+e^{-c/x})$. The function continues
to the strip of Lemma~\ref{strip}, with
\[
 \log|f(v+\ii y)|\le \frac{2B+C}{x}|y|+C\log(1/x).
\]
Indeed between coherent coordinates $r,s$ in the support of $a$
the kernel of the displacement with complex multiplier $\alpha$
is
\[
 \langle r|s\rangle
 \exp[-\alpha^2 |z|^2/2+\alpha(z\bar r-\bar z s)],
                \qquad z=u/\sqrt M .
\]
Its modulus at the real part is $e^{-|r-s-\operatorname{Re}\alpha\,z|^2/2}$
with bounded row and column integrals. The imaginary increment
costs in the logarithm at most
$2(B+4)|u|\,|y|/(\ell x)+|z|^2 y^2/(2\ell^2)$.
Now $|u|\le\ell+O(d)$ and $Bd=O(1)$. Use Schur's bound,
the isometric coherent analysis map and the normalized matrix norm.
Compact integration justifies the analytic continuation.

\subsection{Finishing the tail estimate}
Put $h=xJ$ and $a=\min(a_0,c_2 x\log(1/p_B))$ with a sufficiently
small absolute $c_2$. We can assume $\log(1/p_B)\ge C_2 J$
for a sufficiently large $C_2$, since otherwise the theorem holds.
In particular $a\ge h$. By \eqref{anntest} and the approximation,
$|f(0)|\gtrsim1/J$. On $[-1,1]$ we have $|f|\lesssim J^2$.
On $[-a,-h]$ the approximation error is absorbed in \eqref{slide}
by decreasing $a_0,c_2$. Here
$(\alpha^2\beta-\beta)/2=-\ell |t|+t^2/2$ exactly.
Lemma~\ref{strip} now gives
\[
       \log(a/h)\le 2\pi B/\ell+O(1).
\]
This is \eqref{tailclaim}. All tail estimates concern the actual
averaged preparation. They apply also after measurable displacements
of the incident state based on its forward record, since the decoder
can undo their known effect by covariance.

\section{The cost of a prescribed number moment}\label{moments}
We can interpolate between the mean and the last occupied level,
even when the target multiplier grows. Let $H_i$ denote the
$L^i$ norm of $N+1$ on the incident distribution, with
$H_\infty$ its essential supremum. In particular $H_i$ has
units of photon number, not its $i$-th power.

\begin{theorem}\label{mom}
For $1\le J=o(1/x)$ and $1\le i\le\infty$ set
\[
             h_i=\frac{M}{x^2}
                  \log^2\!\left(1+\frac{\min(i,1/x)}J\right).
\]
For all three devices, $P\le\mathcal B(x)e^J$ implies
$H_i\gtrsim h_i$ on the tracial input. For each prescribed $i$
there is a code with $D_\diamond\le C\mathcal B(x)e^{CJ}$
and $H_i\lesssim h_i$ on every input, retaining the mean, ceiling
and receiver bounds of Theorem~\ref{resources}. Constants are
uniform also in $i$.
\end{theorem}

Thus for $J$ above an absolute constant the two orders match even
at the same error budget, by reducing the construction parameter by
a fixed factor. The construction may depend on the moment being
priced. Rounding up in the upper and down in the lower suffices
for nonintegral orders by monotonicity.

\subsection{Occupation below the large-tail scale}
We first prove
\begin{equation}\label{smalltail}
       \log(1/p_B)\lesssim BJ,\qquad 1/J\le B\le1 .
\end{equation}
For $b\le B\le1$ with fixed $b>0$ use Theorem~\ref{tail} at one
and monotonicity. We give the argument with absolute constants
for $1/J\le B\le b$, then take $b$ sufficiently small.

Write $R_*=B/x\ge1/(xJ)$, which tends to infinity.
Suppose $p_B$ is below a small absolute constant, as otherwise
the assertion holds. At the original parameter, select one pure
branch with error and tail at most three times their respective
averages, and use full polar repair. Its tail is
$O(p_B+e^{-c/x})$. Projection through level $M R_*^2$ changes
the normalized column by a small constant. Thus the cosine estimate
on the normalized projection, and the small change of its
characteristic, give $m\gtrsim R_*^{-2}$ without a tap.
Here $R_*^{-2}\ge x^2$.
The bounds for $B_d$ and $Z$ in Section~\ref{soft} apply unchanged.
Use the expanded planar test at squared radius $\beta+d$,
rather than $\beta+x$. Now its lower bound is a constant times
$dm$, the inner part still costs at most $3Z$, and the remaining
weight is at most $3d$. Consequently
\[
             \int\omega L\dm\gtrsim m\gtrsim R_*^{-2}.
\]

Use exactly the sliding test and analytic approximation of
Section~\ref{soft} with the following two changes.
First, normalize by $R_*^2$ instead of $x^{-2}$. This multiplies
\eqref{slide} by $B^2\le1$. Second, take the coherent cutoff
at radius $3R_*\sqrt M$, smoothed once at radius $R_*\sqrt M/4$
and $\lfloor R_*\rfloor$ times at radius $\sqrt M/4$.
It equals one through $2R_*\sqrt M$ and vanishes beyond
$4R_*\sqrt M$. The gamma tail on the projected levels is
$O(e^{-cMR_*^2})$. The absolute Fourier mass is now bounded
by a constant and its tail outside a fixed small disk is
$O(e^{-cR_*})$. Thus the same central and cross estimates give,
writing $f$ for the new analytic test,
\[
 \begin{aligned}
 |f(t)-B^2 F(t)|&\le C(BJ)^2(p_B^{1/8}+e^{-cR_*})
                   &&(|t|\le1),\\
 \log|f(v+\ii y)|&\le C R_* |y|+C\log R_*
                   &&(|y|\le1).
 \end{aligned}
\]
Here $F$ denotes the unfiltered test for the present isometry in
the original normalization. To see the first bound explicitly,
the discarded column has central squared integral bounded by
$C d^2(p_B+e^{-cR_*})^{1/2}+C e^{-cR_*}$.
The final exponential can be absorbed by lowering $c$ since
$d\ge D/R_*$. The cross estimate costs a fourth root of
this squared integral times $O(\sqrt d)$, and the test itself
costs $O(R_*^2d)$. The second bound follows from the same coherent
kernel with the smaller support. These estimates retain the
normalization even when $R_*$ grows very slowly.

We may assume $\log(1/p_B)\ge C_3 BJ$ for a sufficiently large
constant. Since $R_*/(BJ)=1/(xJ)\to\infty$, we have
$|f(0)|\gtrsim1$ and $|f(t)|\lesssim(BJ)^2$ on $[-1,1]$.
Choose $h=K xJ$ with a sufficiently large fixed $K$. On
$[-2h,-h]$ equation~\eqref{slide} gives $|F(t)|\le C e^{-cJ}$.
Hence
\[
 \log |f(t)|\le C\log(2BJ)-c\min\{J,\log(1/p_B),R_*\}
                    \qquad(-2h\le t\le-h).
\]
Repeat the strip argument on the circle of radius $h/2$.
The negative interval has harmonic measure at least $c|y|/h$
on that circle in either half-strip by the displayed kernel in
Lemma~\ref{strip}. Its circular average is bounded below by a
positive constant. The global growth costs
$O(h(R_*+\log R_*))=O(BJ)$. Submean therefore gives
\[
              \min\{J,\log(1/p_B),R_*\}\le C_4 BJ .
\]
Choose $b<1/(2C_4)$. Neither $J$ nor $R_*$ can give this
minimum for small $x$, proving \eqref{smalltail}.

\subsection{From tails to moments}
For $1\le i\le J$ use $B=i/J$ in \eqref{smalltail}. The $i$-th
root of the probability is bounded below. For $i\ge J$ put
$m_*=\min(i,1/x)$. If $m_*/J$ is bounded, use $B=1$ in the
same estimate. Otherwise take $B=c_0\log(m_*/J)\ge1$ with
$c_0>0$ small. In \eqref{tailclaim} the right side is then at
most $m_*/2$ once $m_*/J$ is sufficiently large. Thus
$p_B\ge e^{-m_*/2}$. In each case
$H_i\ge B^2 M x^{-2}p_B^{1/i}$ gives the claimed order,
including the essential supremum by passage to the limit.

\subsection{A packet adapted to one moment}
For $i\ge J$ the moment and support estimates of
Section~\ref{finite} already suffice. For an integer $1\le i\le J$
write $K=F_0/F_0(0)$, the Fourier transform of a probability on
the unit disk. In that section replace $F_0(s)$ throughout the
construction by
\[
                 K_i(s)=K(s/2)\,K(s/(2i))^i .
\]
This still represents a probability supported in the unit disk.
It is nonzero on real arguments, bounded below in modulus uniformly
on a small disk by the support restriction, and bounded above by
$|K(s/2)|$. Equation~\eqref{complexj} holds uniformly. Indeed by
integrating its derivative estimate we have
$|K(t+z)|/|K(t)|\le 1+C|z|e^{C|z|}\le e^{C'|z|}$
for real $t$. Multiply for the rescaled factors and use Cauchy's
estimate on a unit polydisk for the derivative.
Thus the contour, normalization, relative variation and translated
ratio arguments are unchanged, using $\int |K_i(Js)|^2\dd\nu
\lesssim J^{-2}$.

The gain is
\[
        |s|^j |K_i(s)|\le (Ci)^j |K(s/2)|,\qquad 0\le j\le i.
\]
Use $j$ of the $i$ factors and $\sup_t |t|\,|K(t)|<\infty$.
Plancherel gives $\|\partial_n^j g\|_2\lesssim J^{-1}(Ci/J)^j$
in this range. For the spatial cutoff use two sets of probability
bumps, $i$ of radius $\tau/(8ix)$ and $k$ of radius $\tau/(8kx)$.
The first set gives derivative costs $(Cix)^j$ through order $i$,
the second retains the original bounds through $k$. As $xJ\le1$,
Leibniz gives $\|\partial_n^i f\|_2\le(Ci/J)^i$.
The first derivative retains its separate $O(1/J)$ estimate by
the integrable second moment of $|K(s/2)|^2$ and the spatial tail.
The magnetic correction costs only $O(x)\le O(1/J)$.
The angular moment argument and projection now give
$H_i\lesssim M x^{-2}(i/J)^2$ as claimed.

\section{The first circle at fixed dimension}\label{sharpstart}

In this and the next two sections $M$ is fixed. All constants here
may depend on it. We prove Theorem~\ref{sharp} for both vacuum
devices. The ingredient missing from Proposition~\ref{dilute}
is a description of the \emph{whole} response near the first
circle. We show that at bounded scaled mean it breaks into six
pieces. A piece may carry a varying unitary matrix in Fourier
coordinates, so testing its central value would still be insufficient.

Consider any sequence of isometries with
\[
 x\downarrow0,\qquad E_1=O(M/x^2),\qquad p=O(e^{-\beta/x}).
\]
Use $T,L,F,G,m$ from Sections~\ref{price}--\ref{local},
$\tau=\tr/M$ and $|B|_2=\nh B$. We first collect consequences of
the estimates there. On a sufficiently small fixed collar $C$ of
radius $\ell$, for some $c,c_0>0$,
\begin{align}
 &m\asymp x^2,\qquad
 \int_{|s|^2\le\beta-hx} L(s)\dm(s)\lesssim x^2e^{-ch}
       \quad(0\le h\le c_0/x), \label{depth}\\
 &\int_{|s|\le\sup_{C}|s|}|s|^2F(s)\dm(s)
 +\int_C \big||s|-\ell\big|G(s)\dm(s)\lesssim x^3,\qquad
 \int_C L\dm=6m+o(x^2). \label{firstmass}
\end{align}
Indeed the small-disk bound, \eqref{free} at $d=x$ and the local
bound on $G$ give $m\asymp x^2$, $B=O(x^3)$ and $O(x^2)$ mass on
any translate of a fixed ball. For the second assertion of
\eqref{depth}, rerun the \emph{test} in Section~\ref{paired}
at squared radius $\beta-(h-1)x$, keeping the field estimates at
$d=x$. For $h\le 2$ the mass bound suffices. Otherwise the new
radius stays in the smaller fixed collar, and all patch and phase
bounds hold with uniform constants. The new $Y$ is at least
$x$ times the indicated integral. For $h\le 10\log(1/x)$ we may
assume $Y>x^2 e^{-h/2}x$. The clipping loss and the quadratic error
in \eqref{vac} are then negligible even relative to this polynomial
threshold. Thus $Y^2\lesssim e^{-h}x^6$ by \eqref{integrated}
and \eqref{vac}. For larger $h$ use \eqref{interior} directly.

It follows by integration in $h$ that
$\int(\beta-|s|^2)_+L\dm=O(x^3)$. Apply \eqref{lpidentity} at
unit dilation, the strict comparison (also just beyond $\ell$ by
continuity), and $H'(\ell)=-1/(3\ell)$. This proves the first
estimate in \eqref{firstmass}. To see the mass, for $a$ on both
sides of one and sufficiently near it, consider
\[
 D(a)=m^{-1}\int_{|s|\le\sup_C|s|} H(s/\sqrt a)L(s)\dm(s)-(a-1).
\]
It is nonnegative. The surplus $a\wh(\sqrt a\,s/M)-H(s/\sqrt a)$
is at least $a-1$ on $B_{b_0}$ by Taylor comparison with its value
at one (the change beyond the constant is $O(|a-1|\,|s|^2)$).
It is nonnegative elsewhere by the strict gap and signs. Outside
the retained disk the test is nonpositive. Since $D(1)=O(x)$ and
$D''=O(1)$, we have $D'(1)=O(\sqrt x)$. This derivative equals
$(6m)^{-1}\int_C L\dm-1+O(x)$ by the collar estimate and
\eqref{depth}.

\subsection{A local positive kernel}
Pass to vague limits $G\dm/x^2\to\Gamma$ and $m/x^2\to m_0>0$.
Thus $\Gamma$ in $|s|<\ell$ is $m_0\delta_0$ and the first
circle carries $6m_0$. For this analysis use the ordinary transform
\[
 \mathcal{P}w(y)=\int e^{\ii y\cdot s}w(s)\dm(s),
 \qquad \dd\nu(y)=\dd^2y/(4\pi).
\]
It is unitary from $L^2(\mu)$ to $L^2(\nu)$. For smooth compact
tests $\chi$ form the fields
\[
 Z_x(\chi;y)=x^{-2}\mathcal{P}(\chi W)(y/x).
\]
Their operator norms are bounded in $L^1\cap L^p(\nu)$ for any
fixed $3<p<4$, with tight tails in $L^1$ and $L^3$. Here and below
tight means uniformly small integrals outside sufficiently large balls.

We justify these bounds including uniformity on test families.
In the transverse estimate preceding \eqref{A3}, interpolate to
$L^{p/2}$ in place of $L^{3/2}$. After taking the square root
each pair costs $O(\sqrt B\,(tr)^{-(1/p-1/4)})$. Summing from
$t,r=x$ gives $\|A\|_p\lesssim x^{2-2/p}$. Section~\ref{maximal}
therefore bounds a smoothing of the Husimi density by the same
quantity, using a positive Schwartz kernel nonzero near zero.
Changing from symplectic to ordinary coordinates only rotates,
reflects and rescales by fixed factors. Explicitly the positive
matrix Husimi measure $Q_V$ has transform
$\int e^{-\ii z\cdot s} Q_V(\dd z)=e^{-|s|^2/(2M)}W(s)$,
by polarization. Its trace probability $\tau Q_V$ has second
moment $4 E_1/M$. The transform of
$\chi(s)e^{|s|^2/(2M)}$ is bounded by
$C_\chi(1+|z|^2)^{-3}$ using finitely many derivatives on each
compact support. Hence before rescaling the fields are bounded by
this kernel convolved with $M\tau Q_V$. The kernel is dominated
by a constant times its convolution with the positive smoothing,
by restricting to a small ball. This proves the $L^p$ assertion
after rescaling. The same majorant gives the $L^1$ bound and
tightness by the second moment, and interpolation gives the rest.

To take a simultaneous limit sample $y$ with a fixed smooth strictly
positive probability density $w$ in $\nu$. On any compact $y$ set
and compact test support the preceding bounds control in probability
a common finite-order distribution seminorm. Bounded balls for this
dual norm are compact for convergence on smooth tests, metrized
there by countably many dense tests. More explicitly, include
in the joint laws, with $y$ and the countable evaluations, a bound
for the dual norm on each ball of an exhaustion. Each bound is tight
by the common convolution estimate. Take a diagonal subsequence.
The norm inequalities on rational linear combinations are closed,
so the limiting evaluations extend to a distribution $Z$. Write
$\langle\!\langle\cdot\rangle\!\rangle$ for expectation divided
inside by $w(y)$, so this is integration against a possibly infinite
measure. Products through degree three, integrated in $y$, pass to
this limit by local uniform integrability and tightness, also for
continuous homogeneous functions of these degrees. In particular
Plancherel gives
\begin{equation}\label{covar}
 \langle\!\langle |Z(\chi)|_2^2\rangle\!\rangle
       =\int|\chi|^2\dd\Gamma.
\end{equation}
The kernel
$K(b,a)=e^{-\ii\sigma(b,a)/M}Z(a-b)$ is positive on smooth
compact vector tests, since before passage to the limit it is a
modulated Gram kernel times a positive constant. Use a countable
dense family to take these statements simultaneously. In the open
disk of radius $\ell$, \eqref{covar} excludes derivatives at zero
and \eqref{depth} kills the traceless part. Thus $Z=q_0 I\delta_0$
there with $q_0\ge0$ by positivity and
$\langle\!\langle q_0^2\rangle\!\rangle=m_0$.

\begin{lemma}\label{arc}
Almost surely on $q_0>0$, the restriction of $Z$ to the first
circle consists of six atoms $q_0 U_s$ at the vertices of a regular
hexagon. Their matrices are unitary and
$U_s U_t=e^{\ii\sigma(s,t)/M}U_{s+t}$ when $s,t,s+t$ are vertices.
The kernel vanishes for $q_0=0$.
\end{lemma}

\begin{proof}
Realize $K$ by a map $J$ on packets into the completion of the
positive form modulo null vectors. On any open set whose pairwise
distances are below $\ell$, $J$ is a $\sqrt{q_0}$-scaled isometry.
A partition of unity settles $q_0=0$. For such a target set $B$
write
\[
 W_f(b)=Z_s\big(e^{-\ii\sigma(b,s)/M} f(b+s)\big),\quad
 D_B(f)=q_0^2\|f\|_2^2-\int_B\|W_f(b)\|^2\dm(b)
       =q_0\|(1-P_B)Jf\|^2,
\]
where $P_B$ projects onto the closed packet range on $B$, and
$f$ has small support. The matrix distribution acts on a vector
column in this formula. For a scalar $f$ times each coordinate
vector the averaged integrated deficiency is, by \eqref{covar},
\[
 \int |f(a)|^2\big[m_0-\Gamma(a-B)\big]\dm(a).
\]
Here we sum the coordinate deficiencies and divide by $M$ before
integrating over the limiting law. The phase has modulus one.
Nonnegativity and lower semicontinuity
give $\Gamma(a-B)\le m_0$ for every $a$. An open $60^\circ$ arc on
the first circle thus carries at most $m_0$ by exhaustion.
For almost every rotation all six partition endpoints have zero
mass. Each of the six arcs must then carry exactly $m_0$.
Each point with $\ell<|s|<\sqrt3\,\ell$ is at distance strictly
less than $\ell$ from every point of a closed such arc centered in
nearly its direction. Add a neighborhood of this point to the
exhausting sets. This proves a gap up to $\sqrt3\,\ell$.
Consequently in this collar $Z$ is the pushforward of an angular
distribution $A$, with no normal derivatives by \eqref{covar}
applied to tests vanishing on the circle.

We prove $A(t)^*A(s)=0$ for distinct first-circle points with
$|s-t|<\ell$, as a tensor distribution in two separate variables.
Take $B$ the open disk of radius $\ell/2$ centered at
$-r_* n$, $r_*=\sqrt3\,\ell/2$, $n$ a unit vector. Use a smooth
nonnegative packet $f$ at zero of integral one and widths
$\epsilon,\sqrt\epsilon$ along and perpendicular to $n$,
respectively, times one coordinate vector. Rotate packet and disk
together. For $a$ in the packet the center distance $d$ of $a-B$
is $r_*+O(\epsilon)$. The intercepted half-angle $\alpha$ satisfies
\[
 \cos\alpha=\frac{d^2+3\ell^2/4}{2d\ell}
 =\frac{\sqrt3}2+\frac{(d-r_*)^2}{2d\ell},
 \qquad \pi/6-\alpha=O(\epsilon^2).
\]
Only the first circle contributes. At each fixed packet coordinate
in the rotating frame the intercepted arc rotates rigidly. Thus
averaging over $n$ loses only $O(\epsilon^2)$ in circle mass, even
for singular angular laws. Since $\|f\|_2^2=O(\epsilon^{-3/2})$
and a single coordinate deficiency is at most $M$ times their
average, the integrated deficiency is $O_M(\epsilon^{1/2})$.
A round packet of radius $\epsilon$ would lose this gain.

For $n$ near $s/\ell$ let $g$ be a fixed smooth vector packet near
$t-s$. Its pairing with $f$ in the positive form vanishes by the
open disk condition. Thus
$\left|\int_B W_g^* W_f\dm\right|\le q_0\|g\|_2\sqrt{D_B(f)}$.
Its absolute integral in $n$ over that neighborhood and the limiting
measure is $O_M(\epsilon^{1/4})$ by Cauchy. For the distributional
limit we can replace the disk indicator by a fixed smooth cutoff
$\eta$ supported near $-s$ and equal to one on a smaller neighborhood.
Indeed $W_f$ samples only the first circle and restricts $b$ near
its negative intercepted arc. There $|t-s-b|$ is separated from
zero and below $\sqrt3\,\ell$, since on that arc
$|s+b|\le 2\ell\sin(\pi/12)$ at the central direction. The
simultaneous circle equations $|b|=|t-s-b|=\ell$ have solutions
$-s$ inside and $t$ outside the disk, both buffered. These
separations persist for small support neighborhoods. Thus only the
inner solution contributes, including for distributions.

Write $f=\rho_{\epsilon,n}e_j$. After substituting $b=a-s'$,
the tensor $A(t')^*A(s')$ acts on the smooth matrix test obtained by
integrating the following contraction in $a$, where $D$ denotes
the matrix argument:
\[
 \int\rho_{\epsilon,n}(a)\eta(a-s')
 e^{\ii\sigma(a-s',t'-s')/M}g(a+t'-s')^*D e_j\dm(a).
\]
Here the tensor acts in \emph{separate} angular variables. Every
derivative falls on smooth factors independent of the packet size.
The tests converge in all smooth seminorms to the expression at
$a=0$ with the packet removed, uniformly on a smaller rotation
neighborhood. Thus the limiting scalar is independent of $n$ there
and vanishes almost surely by Fatou applied to the absolute values.
The phase $e^{-\ii\sigma(s',t')/M}$ never vanishes. The chord map
$(s',t')\mapsto t'-s'$ has nonsingular differential there, since
the tangents are independent. Varying $g$ and $j$ therefore gives
all local matrix tests on the selected branch. Use a countable
dense family and cover the pairs by countably many patches.
This proves the asserted orthogonality.

Disjoint tests in an arc shorter than $60^\circ$ now give matrices
with orthogonal ranges. Thus at most $M$ points belong to its
support. Seven such arcs cover the circle. There are no point
derivatives. On sufficiently small
source and target disks isolating one atom the cross operator has
$L^2$ norm at most $q_0$ by positivity. A nonzero highest derivative
would violate this on rapidly modulated smooth packets in a
direction where its symbol is nonzero. Write the weights as $T_s$.
Reflection $T_{-s}=T_s^*$ gives orthogonal initial spaces as well.
Each $\op{T_s}\le q_0$ by the same disk bound. Hence
$\sum T_s^*T_s\le q_0^2 I$ on each open $60^\circ$ arc.
The integrated total normalized squared mass is $6m_0$, by applying
\eqref{covar} to angular Fourier modes and taking their Ces\`aro
mean squares. Finite support with uniformly bounded count and
the bound by $q_0$ justify this limit. Averaging the matrix
inequality over arcs therefore gives equality almost surely on
every open arc of length $60^\circ$ whose endpoints avoid the
finite support. Indeed Fubini first gives equality for almost every
starting angle. The sum is locally constant between crossings,
so equality extends to every such arc. Orthogonality of the initial
spaces makes each summand divided by $q_0^2$ the projection onto its
initial space. At a crossing the entering and leaving projections
are equal by comparing the two one-sided sums. Each nonzero weight
therefore has all six rotations with that same initial projection.
Reflection identifies its final projection with the initial one at
the antipode. Thus $T_s/q_0$ acts unitarily on the common projection.
Distinct orbits give orthogonal projections.

For a generator $s$ on a nonzero such projection let $U_s=T_s/q_0$
there and set $L_s f(a)=e^{\ii\sigma(a,s)/M} f(a-s)$.
On a small disk the cross inner product of $Jg$ and $JL_s f$
is $q_0\langle g,U_s f\rangle$ for packets in this projection.
Equality of norms gives $JL_s f=J(U_s f)$, hence the same holds
on arbitrary such packets by partition. Since
$L_s L_t=e^{-\ii\sigma(s,t)/M}L_{s+t}$, composition in the two
orders gives the commutator phase $e^{2\ii\sigma(s,t)/M}$ on the
matrices (the order reverses). For neighbors $|\sigma(s,t)|=\pi$.
Taking determinants forces the projection rank to be divisible
by $M$. There is just one orbit, of full rank. Composition also
gives the displayed product law.
\end{proof}

\section{Six microscopic profiles}\label{micro}
We now show that a single hexagon accounts for the full first
circle even on the scale $x$. The orientation is allowed to depend
on $x$. Merely passing to the vague limit would lose this information.

\subsection{Intensity compactness}
Choose a nonnegative smooth cutoff $\chi_1$ on the first collar,
in an arc of width below $1/50$ radians and with
$\int\chi_1^2\dd\Gamma>0$. Rotate it twice by $120^\circ$ to get
$\chi_2,\chi_3$. Put $f_j=Z_x(\chi_j;\cdot)$ and $I_j=|f_j|_2^2$.
For a realization in Lemma~\ref{arc} each test sees at most one
atom and the three norms coincide. Consequently
$\|I_j-I_k\|_1=o(1)$ by the integrated local law.
We claim the $I_j$ are precompact in $L^1$.

Truncate each field in its defining integral to
$\big||s|-\ell\big|\le Kx$, $K\ge1$. The error is $O(K^{-1/2})$
in $L^2$ by \eqref{firstmass}, hence of that order in $L^1$ for
the intensities. Frequencies of a truncated intensity are differences
of two retained points divided by $x$. Above radius $CK$ they
lie in a narrow double cone about the central tangent. Indeed circle
chords are tangent at the middle angle and the radial errors cost
at most $2K$. Choose $C$ large. For the first two fields these
cones are disjoint. Apply a smooth homogeneous degree-zero
multiplier equal to one on the first and zero on the second, times
a smooth high pass vanishing below $CK$ and equal to one above
$2CK$. Its weak $(1,1)$ bound is uniform by the classical singular
integral theorem \cite{Stein}, since the high pass is identity
minus convolution with a uniformly integrable kernel.
On the difference of the truncated intensities it gives exactly
the high pass of the first. Thus the high pass of $I_1$ has weak
$L^1$ bound $O(K^{-1/2})+o_x(1)$. Here the high pass of the first
truncation error even has that strong bound. The original intensities
and smooth low passes have tight tails and uniform $L^{p/2}$ bounds.
Hence the approximation holds in $L^1$ in the iterated limit
by convergence in measure on bounded sets. Fixed low passes are
precompact by translation continuity and tightness. Along a
subsequence, for all three fields,
\begin{equation}\label{ints}
 |f_j|_2\to q_*\quad\text{in } L^2\cap L^3,\qquad
 \int q_*^2\dd\nu=\int\chi_1^2\dd\Gamma>0 ,
\end{equation}
using interpolation with $p>3$.

\subsection{Finding one peak}
Let $\zeta=e^{-\ii\pi/M}$. The local law gives
$f_1 f_2-\zeta|f_3|_2 f_3^*\to0$ in $L^1$ and the corresponding
relations in cyclic order, with conjugated phase for the reverse
order. In fact $\sigma(s,e^{2\pi\ii/3}s)=-\pi$ on the circle.
The degree-three identity gives
\[
 \int\tau(f_1 f_2 f_3)\dd\nu\ \longrightarrow\
                 \zeta\int q_*^3\dd\nu\ne0.
\]
This single integral locates a peak. Split each arc into radial
bands of widths $tx$, $t=1,2,4,\ldots$, counting the central band
once. The $L^2$ field norm is $O(t^{-1/2})$ by \eqref{firstmass}.
A pair of fields at widths $t,r$ from different arcs has product
norm $O_M(1)$ in $L^2$. In $s/x$ coordinates each convolution
fiber has area $O(tr)$ by transversality of the radii, as in
Section~\ref{local}. Apply Cauchy and Plancherel. The tail of
the triple integral with largest width above $K$ thus costs
$O_M(\sum_{t>K} t^{-1/2}\log^2(2t))$ over dyadic $t$.
Fix $K$ large enough to keep a nonzero integral.

Split the retained arcs into caps of angular size $x$. Only triples
with possible zero sum contribute, by Plancherel. By the cosine
law the three angles then agree modulo their rotations to $O_K(x)$,
so each cap has boundedly many partners. Apply $L^\infty,L^2,L^2$
and sum by Cauchy and frequency disjointness on the last two arcs.
Some first cap has field supremum bounded away from zero.
Thus for a point $k_{1,x}$ at its central angle on the circle,
\[
 x^{-2}\int_{|s-k_{1,x}|\le C_K x}
                 \chi_1(s)|W(s)|_2\dm(s)\gtrsim_K 1.
\]
Pass to $k_{1,x}\to k_1$ with $\chi_1(k_1)>0$, and denote
the two rotations by $k_{j,x}\to k_j$. Take weak $L^2$ limits
\[
 B_j(y)=e^{-\ii y\cdot k_{j,x}/x}f_j(y)\ \rightharpoonup\ A_j(y).
\]
Their inverse transforms $\chi_j(k_{j,x}+xu)W(k_{j,x}+xu)$
are locally equicontinuous by the generator estimate of
Section~\ref{lp}, Weyl multiplication and fixed $M$.
Indeed each column costs at most $M E_1$ in number plus one.
They therefore converge locally uniformly along a subsequence.
The cap estimate gives $A_1\ne0$. Replacing $W$ by $T$ gives the
same limits by the scalar collar bound in \eqref{firstmass}.

\subsection{Two transverse products}
For $j\ne k$ we have $B_j B_k\to A_j A_k$ in distributions.
Put $b_j=\mathcal P^{-1}B_j$ and
$d_j(u)=\big||k_{j,x}+xu|-\ell\big|/x$.
On the two supports,
\[
 |u|+|u'|\lesssim |u+u'|+d_j(u)+d_k(u').
\]
Indeed radial projection at each point changes the frequency by
its $d$ value. The projected vectors are chords from the respective
centers divided by $x$. Each lies in a narrow double cone about
its central tangent and the two cones are uniformly transverse.
For $|u+u'|\le P$ and $\max(|u|,|u'|)>N\gg P$, one depth
therefore exceeds $cN$. Its field has squared integral there at
most $C/N$ by \eqref{firstmass}. Cauchy on each convolution fiber
bounds the tail by $O(N^{-1/2})$ uniformly in the sum. On bounded
balls use the local uniform convergence already proved. Sending
$N$ to infinity identifies the limiting convolution, whose tails
also vanish by $L^2$ integrability. This suffices on compact
frequency tests and hence by density, since the products have
bounded $L^1$ norms. The argument would fail for opposite directions.

Since the three demodulation vectors sum to zero, \eqref{ints}
and the product relations now give
\[
 A_1 A_2=\zeta q_* A_3^*,\qquad A_2 A_1=\bar\zeta q_* A_3^*
\]
and cyclic permutations. Also $\op{A_j}\le q_*$ almost everywhere.
Indeed the operator and normalized Hilbert norms coincide in the
local law for a single arc. Their difference thus tends to zero
in $L^2$. Clip to operator norm $q_*$ at vanishing cost by
\eqref{ints} and use weak closedness of this convex constraint.
Where $q_*>0$ divide through and write $C_j=A_j/q_*$. All three
contractions have equal Hilbert norms and ranks by the cyclic
inequalities. For example, $\nh{C_1 C_2}=\nh{C_2}$ in the
Hilbert norm forces $\operatorname{ran} C_2$ into the isometric
space of $C_1$. This space has dimension at most the rank of
$C_1$, so the inclusion is equality. Applying both orders to all
pairs identifies all three ranges and isometric spaces. Thus the
three matrices are unitary on a common subspace and zero off it.
The commutator phase $\zeta^2$ forces dimension zero or $M$ by
determinants.

The nonzero case holds almost everywhere. For
$a_j=\mathcal{P}^{-1}A_j$ the traceless limit and \eqref{depth} give
\[
 \int_{k_j\cdot u<-h}|a_j(u)|_2^2\dm(u)\lesssim e^{-c'h}
                \qquad(h>0).
\]
First restrict to compact subsets of the half-space where
$|k_{j,x}+xu|^2\le\beta-hx$ eventually, then exhaust.
By transverse Plancherel almost every line parallel to $k_j$
has boundary data extending holomorphically into a short strip
with bounded horizontal $L^2$ norms, by tilting the normal Fourier
variable. A nonzero entry cannot vanish on a positive-measure
part of the boundary. Indeed compare log modulus at a nonzero
interior point to its Poisson averages on interior substrips,
regularizing at zero. The data are bounded on each closed interior
substrip by Fourier Cauchy. The positive log parts have uniformly
bounded integrals against the Poisson kernels by the line $L^2$
bound. On any compact interval of the bottom edge the corresponding
kernels stay bounded below. Fatou along almost everywhere convergent
boundary approximants excludes infinite negative log there.
Thus the common nonzero set is a union of full lines up to null
sets in each of two independent directions. By Fubini and
$A_1\ne0$ it is conull. The norm equality in \eqref{ints}
now yields \emph{strong} $L^2$ convergence of all three $B_j$.

\subsection{Accounting for all six}
By Plancherel the measure $\chi_1^2\Gamma$ is concentrated at
$k_1$. The local law therefore has positive integrated mass at
that orientation. A cutoff equal to one near $k_1$ with arbitrarily
small support inside $\{\chi_1>0\}$ differs from
$\chi_1/\chi_1(k_1)$ by zero in $L^2(\Gamma)$. Thus its field
has the same positive norm limit by Plancherel. For another
small arc disjoint modulo $60^\circ$ from the chosen support, the
product of field norms tends to zero in $L^1$ by Lemma~\ref{arc}.
On compact sets its field thus tends to zero in measure, then
in $L^2$ globally by uniform integrability and tightness.
Consequently there are no other orientations.

Divide out $\chi_1(k_1)$ and use reflection for the negatives.
Let $v_x\to v$ range over the resulting six moving vertices.
On disjoint fixed small disks about the limiting vertices, write
$T(v_x+xu)$ extended by zero. These functions converge strongly
in $L^2(\mu)$ to $w_v$, with
\begin{equation}\label{sixlaw}
 F_v=\mathcal{P}w_v,\qquad |F_v|_2=q=q_*/\chi_1(k_1)>0\ \text{a.e.},
 \qquad F_{-v}=F_v^* .
\end{equation}
Indeed replacing each normalized cutoff by the disk indicator
costs $o(1)$ by the support of $\Gamma$, and the remaining collar
has mass $o(x^2)$. The central field for a cutoff equal to one
near zero and supported inside the gap tends strongly in $L^2$
to $q I$, since its difference from the norm of a first field
times identity tends to zero in squared integral by the local law.
It follows that $\phi(xu)\to\mathcal{P}^{-1}q(u)$ locally uniformly.
By the tight scaled Husimi probabilities and the characteristic
identity in Section~\ref{sharpstart},
\begin{equation}\label{qmoment}
 \int q\dd\nu=1,\qquad
 \int |y|^2 q(y)\dd\nu(y)\le4\limsup x^2 E_1/M .
\end{equation}
In particular the full mass has been retained even in the presence
of an initially diffuse distribution of orientations.

\section{From the six profiles to the optimal error}\label{sharpend}
\subsection{A local first variation}
Write $r_v=v\cdot u$, $\partial_v=v\cdot\nabla_y$. By
\eqref{firstmass} and \eqref{depth} on compact sets and exhaustion,
\[
 \int(1+|r_v|+e^{-c r_v})|w_v(u)|_2^2\dm(u)<\infty
\]
for some $c>0$. On a short strip put
$F_v(t)=\mathcal P(e^{-t r_v}w_v)$, so $F_v(0)=F_v$. We claim
\begin{equation}\label{localsign}
 \left.\partial_t\sum_v|F_v(t)|_2^2\right|_{0+}\ge0
                       \quad\text{in distributions in }y.
\end{equation}
For smooth compact $f$ replace the encoding column by
$C_f=\int f(a)U_{xa}V\dm(a)$, where $U_s=D(s/\sqrt M)$.
This multiplies each transformed profile by
$b(y)=|\int f(a)e^{-\ii y\cdot a}\dm(a)|^2$.
Indeed the new traceless compression is the double integral of
$T(s+x(a'-a))$ times $\bar f(a)f(a')$ and a Weyl phase tending to
one uniformly on compacts. Use slightly larger disks in the strong
convergence and translate before taking the transform.

Apply \eqref{lpidentity} to this unnormalized column with $H$.
Indeed for a general column $C$ the same trace computation uses
$CC^*/M$, without any normalization of its trace or spectrum.
The right side is nonnegative. Divide by $x^3$. On bounded $u$
sets $H(v_x+xu)/x\to-r_v/(3\beta)$. Only positive mass escaping
the six patches could spoil the resulting bound. At depth
$\beta-|s|^2\ge Kx$ its contribution has upper limit
$O_f((1+K)e^{-c'K})$ by \eqref{depth}, summing in unit depth
layers using $H_+\lesssim(\beta-|s|^2)_+$. Indeed the compact
translations cost a bounded shift of the depth in units of $x$
by integral Cauchy, and beyond $c_0/(2x)$ layers one uses the last
available estimate. At smaller depth $H_+\lesssim Kx$ and strong
convergence plus the residual collar bound controls all tails.
Dropping the remaining negative terms gives
\[
           \sum_v\int r_v |\mathcal P^{-1}(b F_v)|_2^2\dm\le0 .
\]
This is half the negative derivative in \eqref{localsign} tested
on $b^2$. Indeed the difference quotient of $F_v(t)$ tends to
$\ii\partial_v F_v$ in the dual of the space with squared Fourier
weight $1+|r_v|$, and $\|F_v(t)-F_v\|_2^2=o(t)$ by dominated
convergence. Multiplication by bounded Lipschitz functions preserves
that half-derivative space by the line difference quotient formula
(integrate squared differences with kernel $1/h^2$ and use Plancherel).
The derivative on real $b$ contributes zero real part.
Approximation in Schwartz norms gives the sign on fourth powers
of real smooth compact functions. For nonnegative smooth compact
$\psi$ take the fourth power of $\chi(\psi+\epsilon)^{1/4}$ with
a compact cutoff $\chi=1$ on its support and let $\epsilon$ decrease
to zero. This proves \eqref{localsign}. Testing only the original
isometry would give just the integrated sign.

\subsection{The opposite boundary from the actual channel}
Return to a normalized pure branch $(I\otimes VR)\Phi$ with
$R\ge0$, $\tau R^2=1$, and actual error $p_{\rm a}$ satisfying
$p_{\rm a}/a_x^2\to P_0<\infty$, $a_x=e^{-\beta/(2x)}$.
Suppose the actual mean plus one is $O(M/x^2)$. By
Lemma~\ref{repair}, $\op{R-I}=O_M(a_x)$ since $M$ is fixed.
The polar isometry satisfies the hypotheses of
Section~\ref{sharpstart}, with mean plus one at most $1+o(1)$
times the original by positive order. Use $V$ for compactness and
$VR$ for the following cost.

Let $\Omega$ be the reference and discarded port state and $\omega$
its port marginal. For each vertex choose smooth compactly supported
traceless matrix tests $B_v(h)$ with $B_{-v}(-h)=B_v(h)^*$.
Use the bounded self-adjoint test
\[
 X=\sum_v\int B_v(h)^{\mathsf T}\otimes\cD_{v_x+xh}\dm(h),
 \qquad Z_v(y)=\int B_v(h)e^{-\ii y\cdot h}\dm(h).
\]
Equation~\eqref{test} gives
\[
 a_x^{-1}\tr\Omega X\longrightarrow
 \mathcal D(B)=\sum_v\int e^{-v\cdot h}\tau(B_v(h)w_v(h))\dm(h).
\]
Indeed the scalar vacuum factor divided by $a_x$ is
$e^{-v_x\cdot h-x|h|^2/2}$ on the patch, so replacing $RWR$ by
$W$ costs $o(1)$ \emph{inside} the rescaled integral. Also
\begin{align}
 \tr((I/M)\otimes\omega)X^2&\longrightarrow
            \sum_v\int |Z_v(y)|_2^2 H_v(y)\dd\nu(y),\label{gramlimit}\\
 H_v(y)&=\tfrac12[q(y+S_v)+q(y-S_v)],\qquad
                    S_v\cdot h=\sigma(h,v).\nonumber
\end{align}
In $X^*X$ distinct vertices are exponentially damped in their
difference. On one patch the displacement difference is $x(h'-h)$
in signal units. Its scalar characteristic tends to
$\mathcal P^{-1}q(h'-h)$, while the product phase tends to
$\exp(\pm\ii\sigma(h'-h,v))$, since $x/(Ml)\to1$ in the notation
of Section~\ref{construct}. Reflection for gain reverses the sign.
The paired opposite vertex has $Z_{-v}=Z_v^*$ and the same
pointwise Hilbert norm, giving the symmetric average. All integrals
admit compact domination for fixed tests.

After isometric recovery write the pure state as its normalized
Bell component times $\sqrt{1-p_{\rm a}}$ plus an orthogonal residual
of norm $\sqrt{p_{\rm a}}$. The first component has independent
reference and port, so its expectation of $X$ vanishes. Its port
marginal differs from $\omega$ in trace norm by at most
$2\sqrt{p_{\rm a}}$. The residual diagonal costs
$p_{\rm a}\op X=o(a_x)$ and the cross terms obey Cauchy. Hence
\[
 |\mathcal D(B)|\le2\sqrt{P_0}
           \left(\sum_v\int |Z_v|_2^2 H_v\dd\nu\right)^{1/2}.
\]
By real Hilbert space duality on the closure of these paired tests,
there are traceless top fields $F_v(1)$ with
$F_{-v}(1)=F_v(1)^*$ such that
\begin{equation}\label{top}
 \mathcal P^{-1}F_v(1)=e^{-v\cdot h}w_v(h),\qquad
          \sum_v\int |F_v(1)|_2^2/H_v\dd\nu\le4P_0 .
\end{equation}
Indeed take the adjoint of the weighted Riesz representative and
multiply by $H_v$, so the functional pairs by $\int\tau(Z_v F_v(1))$.
These fields are in $L^1$ by Cauchy and $\int H_v\dd\nu=1$.
Using also $\ii B_v$ on one member with the corresponding change
on its partner recovers both complex components of the first
identity on compact frequency tests. The trace components vanish.
No prior square integrability at the top is used.

\subsection{A strip inequality without division by a rough density}
For a line in direction $v$, height $t$ means the argument
$y+\ii tv$. The two strip Poisson operators at $0<t<1$ have
multipliers
\[
 \frac{\sinh((1-t)r_v)}{\sinh r_v},\qquad
 \frac{\sinh(t r_v)}{\sinh r_v}.
\]
They convolve along the line by positive kernels of masses $1-t,t$.
Indeed the first kernel in line parameter $s$ is
$\sin(\pi t)/(2(\cosh(\pi s)-\cos(\pi t)))$ and the second
replaces $t$ by $1-t$. These follow by mapping the strip to a
half-plane and solving the harmonic Fourier equation. Applied to
$F_v,F_v(1)$ they give continuous $L^1$ data up to both edges by
approximate identity. They agree with the tilted fields by
\eqref{top} on compact frequency tests. Thus
$\partial_t F_v(t)=\ii\partial_v F_v(t)$ distributionally,
giving holomorphic functions along almost every such line by
Fubini and interior harmonic regularity.

Put $s_v=|F_v(1)|_2$, $l_\epsilon(a)=
\tfrac12\log(1+a^2/\epsilon^2)$ and let $L_v,K_v$ be the line
multipliers $r_v\coth r_v,r_v/\sinh r_v$ respectively, with
continuous values at zero. We claim
\begin{equation}\label{dirichlet}
              \sum_v L_v l_\epsilon(q)\le\sum_v K_v l_\epsilon(s_v).
\end{equation}
First work on a short strip $[0,T]$ with continuous $L^2$ data.
Smooth the squared norms in the two real spatial variables with a
nonnegative smooth compact probability $\rho$. The functions
\[
 \tfrac12\log\big(1+(\rho*|F_v(t)|_2^2)/\epsilon^2\big)
\]
are subharmonic in the line and height variables. These are log
norms of holomorphic Hilbert vectors with an added constant
coordinate, using the translates with measure $\rho$. Equivalently
differentiate in the interior and use Cauchy. At zero the summed
inward derivative is
\[
 \frac{\rho*(\partial_t\sum_v |F_v(t)|_2^2|_{0+})}
      {2(\epsilon^2+\rho*q^2)}\ge0
\]
by \eqref{localsign}. Differentiation after convolution uses the
distributional limit against the smooth translates of $\rho$.
The harmonic majorants from their two boundaries agree there
and hence have nonnegative summed derivative.
For this comparison on the unbounded strip the functions are
bounded by smoothing. On rectangles one may add an arbitrarily small
positive multiple of $\cosh(\alpha s)\cos(\alpha(t-T/2))$ to
the majorant, with $0<\alpha T<\pi$, before exhaustion.

Remove the smoothing against smooth tests. The logarithm is Lipschitz
in the squared modulus at fixed $\epsilon$, and the boundary derivative
multipliers $r_v\coth(Tr_v),r_v/\sinh(Tr_v)$ preserve Schwartz tests.
In the resulting inequality increase the value at $T$ to the harmonic
majorant of $l_\epsilon(|F_v(t)|_2)$ from the \emph{full} strip.
Indeed this latter subharmonic function is continuous in $L^1$
up to both edges by Lipschitz dependence on the vector. Smooth
the subharmonic function itself spatially for bounded comparison
and remove that smoothing. The short-strip top derivative kernel
is positive, by differentiating the displayed Poisson kernels after
rescaling. Composition of harmonic extension now gives exactly
\eqref{dirichlet}. This argument uses a common denominator only
after regularization.

\subsection{Growth and the cost of finite mean}
Write $\langle\cdot\rangle_v$ for the six-direction average and
$J=\langle\int s_v^2/H_v\dd\nu\rangle_v$. We show, with
$V_v=\operatorname{Var}_q(v\cdot y/\beta)$,
\begin{equation}\label{priced}
 \log J\ge\left\langle
 4\sum_{k\ge1}\frac1{\pi^2 k^2 V_v+3}
      +\frac57\log\left(1+\frac7{15V_v}\right)\right\rangle_v .
\end{equation}
Here densities use $\nu$. Pair \eqref{dirichlet}
with $q$. Indeed $q$ has a half derivative in each direction
by the line difference quotient formula and $q=|F_v|_2$.
Two independent directions imply full $H^{1/2}$ by Fourier
comparison. Nonnegative smooth approximants converge in this
space by cutoff and mollification. The bottom $l_\epsilon(q)$
is in the same space, and the top is in $L^2$ since
$l_\epsilon(s)^2\le C_\epsilon s$.

Euler's product for $\sinh r/r$ gives
$L_v-I=2\sum_{k\ge1}(I-P_{v,k})$ by logarithmic differentiation,
where $P_{v,k}$ translates by $a v$ with density
$\pi k e^{-\pi k|a|}/2$ in $a$. These bilinear pairings converge
by the half-derivative bound. Each term paired with $q$ is
nonnegative by symmetrization. Put $r=K_v q$, a probability
density, with dependence on $v$ understood. Subtract the common
constant $-\log\epsilon$ from the integrated inequality and let
$\epsilon\downarrow0$. Symmetrized terms increase monotonically, giving
\[
 \left\langle\int r\log s_v\dd\nu\right\rangle_v
 \ge \int q\log q\dd\nu+\langle E_v\rangle_v,\qquad
 E_v=\sum_{k\ge1}\E_a\int(q-q_a)(\log q-\log q_a)\dd\nu ,
\]
where $q_a(y)=q(y-av)$. The top positive log parts are integrable
against $r$ since $r\in L^2$ and $\log^2(1+s_v)\lesssim s_v$.
The two densities have finite absolute entropy integrals by $L^2$
and finite second moments, using comparison with a Gaussian.
Negative log parts pass by monotone convergence and the inequality
bounds their integrals. Writing $\mathcal E(q)=-\int q\log q\dd\nu$,
Jensen applied to $s_v^2/(r H_v)$ under $r$ gives
\[
 \log J\ge\langle 2E_v+2(\mathcal E(r)-\mathcal E(q))
                  +D(r\Vert H_v)\rangle_v ,
\]
where $D$ denotes relative entropy. Equivalently use nonnegativity
of divergence to the normalized $s_v^2/H_v$. The negative parts
of the divergence integrands are integrable by the probability
bound, so the finite summed inequality justifies the decomposition.

For each shift the symmetrized integrand dominates
$2(q-q_a)^2/(q+q_a)$. Cauchy against $v\cdot y/\beta$ centered
at the midpoint of the two means gives integral at least
$a^2/(V_v+a^2/4)$. Jensen under the $a^2$-weighted law and the
second and fourth moments $2/(\pi k)^2,24/(\pi k)^4$ give the
first term of \eqref{priced} after doubling.

For the other term, $K_v$ is translation by $\sqrt T G v$ where
$G$ is standard normal independent of $T$, a sum of independent
exponentials of means $2/(\pi k)^2$, again by Euler's product.
Thus $\E T=1/3$, $\E T^2=7/45$. For $Y$ of density $q$ independent
of both, the entropy increase equals the mutual information of
$(G,T)$ with $Y+\sqrt T Gv$. Condition on $T$ and retain just
the scalar observation $v\cdot Y/\beta+\sqrt T G$. At $T=t$
the best affine estimate of $G$ has mean square error $V_v/(V_v+t)$.
Bounding conditional entropy by Gaussian entropy at this error
gives twice the increase at least $\E\log(1+T/V_v)$.
Now $\log(1+t/V_v)/t=\int_0^1(V_v+at)^{-1}\dd a$ is convex.
Jensen under the $T$-weighted law gives the second term.
This proves \eqref{priced}.

\subsection{Returning the records}
The right side of \eqref{priced} is an average of a strictly
decreasing convex function $\Psi$. If the limiting scaled mean
plus one is bounded by $A>0$, \eqref{qmoment} gives
$\langle V_v\rangle_v\le 2A/\beta$. Thus \eqref{top} yields
\[
 P_0\ge\tfrac32 J\ge\tfrac32\exp\Psi(2A/\beta).
\]
For a tracial budget averaged over records take the tangent line to
the last bound at $A$. Uniformly for all pure branches their
scaled error is at least this affine function of the actual scaled
cost $x^2\E(N+1)/M$, up to $o(1)$. Otherwise a violating sequence has
bounded scaled cost by the strictly negative slope, and bounded
scaled error by the intercept. Pass to convergent subsequences and
apply the pure result. Zero limiting cost is impossible by
\eqref{qmoment}. Integrate the affine bound under the refinement
of Section~\ref{reduce}. A coarsening, if used, can have additive
error $o(a_x^2)$. This proves the lower for $P_A$ of
Theorem~\ref{sharp}. As $V\to\infty$,
$\Psi(V)=1/V+O(V^{-2})$. For the upper take
$n=M/(hx^2)$ with $h>1/A$ in Proposition~\ref{gridprop}.
The maximum input mean is $n(1+o(1))$ by differentiating the
geometric weights in \eqref{thermal} at zero displacement.
Indeed $U^*NU=nG+n(n+1)G'(n)$ and the derivative sum is exponentially
small at fixed $M$. Let $h\downarrow1/A$. The integral there
is $\tfrac32(1+\beta h/2+O(h^2))$ by the second moment $1/4$
of $\operatorname{sech}(\pi t)\dd t$.

For unlimited energy the six-profile conclusion need not hold
on the original code. For example, in Proposition~\ref{flag} take
$n$ equally weighted, separately rotated copies of a single isometry
at fixed $M,x$. As the separation tends to infinity their decoded
errors average, undoing the rotations by channel covariance. In
contrast, on a fixed collar the measures $L\dm$ converge weakly
against continuous tests to the sum of the rotated measures with
weights $1/n^2$. Indeed cross compressions between distinct copies
vanish uniformly there by weak decay of translations and compactness
of the displaced columns. Diagonal compressions carry distinct linear
phases whose cross terms vanish by the Riemann--Lebesgue lemma.
Thus at each noise level one may first choose many equally spaced
rotations, then enough separation for any finite list of angular
tests and any error tolerance. Even at fixed $M$ the angular law
normalized by its positive collar mass can tend to the uniform law.
For finite-mean copies the separation can make the scaled mean
arbitrarily large.

Instead use Lemma~\ref{tap} with
$x$ replaced \emph{in the tap fraction only} by $\epsilon x$.
The remaining parameter is $y=x(1-\epsilon x)$ and the recentered
preparations have bounded average $y^2 E_1/M$ for each fixed
$\epsilon>0$. Keep the entire distribution and its actual error.
The recentered displacement can be compensated before decoding,
and averaging the outcomes restores $P$. No branch selection or
repair factor enters this identity. The bounded-budget result gives
\[
 \liminf e^{\beta/x}P\ge
 \tfrac32\lim e^{\beta/x-\beta/y}=\tfrac32 e^{-\beta\epsilon}.
\]
Let $\epsilon$ decrease to zero. The matching upper is
Proposition~\ref{gridprop} with $h=0$. This completes
Theorem~\ref{sharp}.

\section{Scope of the bounds}
At bounded multiplier the vacuum models require at least order
$1/x$ active operators by Theorem~\ref{spectrum}, and
$O(x^{-1}\log^2(1/x))$ suffice by Theorem~\ref{resources}.
This article does not determine the optimal rank within this range.
The larger order $1/x^2$ for a single Gaussian envelope illustrates
the cost of fixing the encoder family. The ranks count operators,
with no estimate of circuit complexity or numerical conditioning.
Theorem~\ref{sharp} uses fixed dimension for compactness and the
primitive commutator. It gives no uniform coefficient as $M$ grows.
We do not determine the optimal finite-budget envelope, the exact
additive multiplier or the best coefficient in the hard ceiling law.

Replacing loss by gain-restored loss adds displacement noise of
variance $\lambda/(1-\lambda)$ per physical quadrature. Its exponent
is only $\beta/(4x)$, illustrating the cost of an extra vacuum.
A thermal bath changes the complementary kernel. The argument with
a single vacuum displacement in Section~\ref{paired} does not cover it.

\appendix
\section{A comparison down to one qubit}\label{cert}
For the triangular lattice of area $\pi$ and minimum $\ell$,
the symplectic dual is itself. Poisson summation and \eqref{input}
force all nonzero lattice samples on both sides to vanish, by opposite
signs and equal central terms.

There is a short proof of the comparison for $M\ge10$.
For $0<r\le1$ take $k=\lceil 1/r\rceil$. Positivity of $\wh$
and $1-\cos(k t)\le k^2(1-\cos t)$ imply
$1\le 1-H(k\ell r)\le k^2(1-H(\ell r))$.
Thus $1-H(\ell r)\ge r^2/4$. Conversely $H\le1$ by inversion.
Discarding the nonpositive exterior in $1-\wh(\ell r/M)$ and using
$1-J_0(t)\le t^2/4$ on the interior gives an upper bound
$\beta^3 r^2/(2M^2)$. The difference exceeds $r^2/200$.

To include the small dimensions, with $J=J_0$ the Bessel function,
give $t=2\ell|w|$ the probability law induced by $\wh(w)\dm(w)$.
Radial inversion gives
\[
 H(\ell r)=\E J(tr),\qquad \E J(t)=\E J(\sqrt3 t)=0 .
\]
Use $a=r^2$ and $b=4a/M^2$. For nonnegative $a,b$ put
\[
 U(t,a)=\frac{1-J(t\sqrt a)}a,\qquad
 V(t,b)=\beta\int_0^1 J(t\sqrt v)\frac{1-J(\beta\sqrt{bv})}{b}\dd v
\]
with continuous values at zero. Then $1-H(\ell r)=a\E U$ and
$1-\wh(\ell r/M)\le b\E V$. Indeed in the integral of
$H(z)(1-J(2|z|\ell r/M))$ one may discard the nonpositive exterior.
Inside, $v=|z|^2/\beta$ has measure $\beta\dd v$. Bounded Bessel
functions and the Schwartz moments justify averaging.

For $0\le a\le1$, $t\ge0$, the following two inequalities suffice:
\begin{align}
 U(t,a)-V(t,a)+A(a)J(t)+B(a)J(\sqrt3t)&>.019,\label{q}\\
 \tfrac94 U(t,a)-V(t,b)+6.4J(t)-.1J(\sqrt3t)&>.019
       \quad(0\le b\le4/9),\label{m}
\end{align}
where $A(a)=6.7-3.59a+.896a^2-.147a^3+.016a^4-.001a^5$
and $B(a)=-.7+.32a$. All terminating decimals here are rational.
Average \eqref{q} for $M=2$. For $M\ge3$ average \eqref{m} and
multiply by $4/9$ if $\E V\ge0$, using $b/a\le4/9$.
Otherwise use $\E U\ge1/6$, from $U(t,a)\ge(1-J(t))/6$
below. This proves Lemma~\ref{comparison}, including zero by continuity.

\subsection{Large arguments}
For $0\le s\le2$, alternating series give
$3s^2/16\le1-J(s)\le s^2/4$. For $s\ge2$ the energy
$g'^2+(1+1/(4s^2))g^2$ of $g=\sqrt s\,J(s)$ is decreasing by
the Bessel equation. It starts below $.66$, using
$.223<J(2)<.224$ and $.576<J_1(2)<.577$ by ten and eleven terms.
It follows that $|J(s)|\le.85/\sqrt s$ and
$|J_1(s)|\le1/\sqrt s$ there by Cauchy on $g'-g/(2s)$.
The latter bound holds below two too, by
$0\le J_1(s)\le s/2-s^3/16+s^5/384\le s/2-5s^3/96<.61$.
The angular representation gives $|J_1(s)|\le s/2$ globally.
Splitting at $t\sqrt a=2$ now gives the claimed lower bound for $U$.

In $V$ substitute $v=u^2$ and integrate by parts with
$(u J_1(tu))'=tu J(tu)$. The other factor
$(1-J(\beta\sqrt b\,u))/b$ is at most $\beta^2u^2/4$ and has
derivative bounded by $\beta^2u/2$. Thus $|V|<44t^{-3/2}$ for
$t\ge48$. For these $t$, $U\ge1-.85/\sqrt t$, since
$(1-.85/\sqrt s)/s^2$ decreases for $s\ge2$, with smaller arguments
handled by the series. For $a\le.6$ the same bound at
$s=t\sqrt{.6}$ gives $U>1.4$. The polynomial $A$ is positive decreasing
and $A(.6)<4.9$. Subtract $44/48^{3/2}$ and
$.85(4.9+.7)/\sqrt{48}$ from the first lower bound when $a\ge.6$,
or $44/48^{3/2}$ and $.85(6.7+.7)/\sqrt{48}$ from $1.4$ otherwise.
Both leave more than $.019$. The second inequality follows with
the larger coefficient $9/4$.

\subsection{Finite certificate on the compact interval}
For $0\le t\le48$ use the following rational calculation.
Use $\beta_0=3.62760$. Machin's formula
$\pi=16\arctan(1/5)-4\arctan(1/239)$ with alternating bounds after
12 and 13, respectively 4 and 5, terms gives
$0<\beta_0-\beta<10^{-5}$. Differentiating $V$ in this parameter
costs at most $3\beta_0^2/8<5$. Set $z=(t/48)^2$ and write
$J(s)=\sum_{i\ge0}(-s^2/4)^i/(i!)^2$.
Keep through degrees 132 for $\sqrt3t$, 84 for $t,t\sqrt a,t\sqrt v$,
and 14 for $\beta_0\sqrt{bv}$. At the largest arguments the next
terms are below $10^{-10}$, with decreasing magnitudes thereafter.
The same errors hold after division by $a$ or $b$ because the omitted
powers still have nonnegative degrees. Even including the product
in $V$ and the multipliers, the series errors total below $10^{-7}$.

Build the two polynomial left sides from these truncations. In
$-V(t,b)$ the coefficient of $z^i b^{j-1}$ for $0\le i\le84$ and
$1\le j\le14$ is
\[
 \frac{\beta_0(-576)^i(-\beta_0^2/4)^j}
 {(i!)^2(j!)^2(1+i+j)} .
\]
For \eqref{q} put $b=a$. For \eqref{m} keep the $-V$ part separate,
putting $b=4w/9$. The following algorithm uses integers in units
$10^{-24}$, rounding toward minus infinity.
\begin{enumerate}
\item Floor each power coefficient after scaling. Convert each variable
to Bernstein coefficients, first $a$ or $w$, then $z$, padding to
degrees $83,13,132$ respectively. For each degree $n$, replace row
$c$ by $b_i=\sum_{j\le i}\lfloor c_j\binom ij/\binom nj\rfloor$.
\item On a $z$ interval, check each Bernstein index in $z$. Add the
minimum of the independent $w$ row (zero for \eqref{q}) to the
$a$ coefficients. Require all entries strictly above $2\cdot10^{22}$.
If needed bisect the $a$ polynomial recursively to depth three, keeping
the same $w$ lower bound.
\item If a row cannot be certified, bisect the original interval in
$z$ for both arrays and retry on both children. Bisection uses the
two outer edges of the de Casteljau triangle with floored midpoints.
\end{enumerate}
The successful leaf counts and maximum depths in $z$ are $(7,6)$
and $(3,2)$ respectively. All maps after initial flooring preserve
lower bounds by positivity. Hence the truncated expressions exceed
$.02$ everywhere. More precisely the smallest certified
coefficients exceed $.02008050$ and $.02495444$, respectively.
Subtracting $.0000501$ for both analytic errors leaves lower
bounds $.02003040$ and $.02490434$. This is a finite
arithmetic argument, separate from the external existence theorem.

\subsection{An explicit check at two levels}
For $0\le a_0\le1/1600$ changing the argument of the transform
to $(1+a_0)\ell r/M$ in the interior integral costs at most
\[
 b\,\beta^3((1+a_0)^2-1)/8\le 12a_0r^2 .
\]
Integrate $|J_1(s)|\le s/2$ in the changed argument and then
integrate $v$ over the unit interval. At $M=2$ the coefficient
per $a_0r^2$ tends to $\beta^3/4>11.9$. A bound of seven from this
calculation would be false. Use the full $.019 r^2$ in \eqref{q},
leaving at least $.0115 r^2$ before the extra nonnegative multiplier.
The coarser $.005$ alone would not pay for this explicit dilation.
The small-dilation argument of Section~\ref{lp} uses only smoothness.

\section{If the sharp certificate is set aside}\label{fallback}
A weaker two-sided conclusion is available without \eqref{input}
or the Bessel comparison. Take $a=3.1$, $b=3.632292556$,
$X=a|u|^2/b$, $h(u)=e^{-X}P(X)$. Define polynomials of degree
at most 13 by $P(0)=1$ and
\[
 Q(Y)=\sum_{j=0}^{13}P_j j! L_j(Y),\qquad P(X)=\sum_j P_j X^j ,
\]
where $L_j(Y)=\sum_{i=0}^j\binom ji(-Y)^i/i!$. Require a root of
$P$ at $a$, double roots at $8.61,11.72,21.87$ and double roots of
$Q$ at $4.252,13.96,19.82$. Solving this rational system gives
$bQ(0)>a$. The transform at $u/M$ is
$(b/a)e^{-Y}Q(Y)$ with $Y=b^2X/(a^2 M^2)$, by differentiating the
Gaussian transform. The following sign checks suffice:
\begin{itemize}
\item after removing the specified $(1-X/r)$ and squared factors,
the residuals of $P,Q$ are positive on $[a,\infty),[0,\infty)$,
respectively;
\item $Q-Q'>0$ on $[0,.35a]$, and
$((1+.65X)Q(.35X)-Q(0)P(X))/X>0$ on $[0,a]$ by continuation.
\end{itemize}
For reproducibility the first residual has positive coefficients
after translation by $a$. For the second use Bernstein coefficients
on $[0,1]$ and translation by one on the tail. The last two polynomials
have positive Bernstein coefficients on the stated intervals.
Thus $Y\le.35X$ implies $k\ge0$ everywhere with uniform strict
surplus near zero. Using \eqref{shortbound} with this fixed test
gives $\limsup x\log(1/P^*)\le b$ while the lower limit is at least
$\beta$ by construction. The gap in constants is below $0.13\%$.
This fallback still needs the channel reduction.


\begin{thebibliography}{99}
\bibitem{Albert} V. V. Albert et al.,
Performance and structure of single-mode bosonic codes,
\emph{Phys. Rev. A} \textbf{97} (2018), 032346. \arx{1708.05010}.
\bibitem{BO} C. B\'eny and O. Oreshkov, General conditions for
approximate quantum error correction and near-optimal recovery channels,
\emph{Phys. Rev. Lett.} \textbf{104} (2010), 120501. \arx{0907.5391}.
\bibitem{B} A. G. Burchards,
Continuous-variable quantum MacWilliams identities,
\arx{2502.09514v2} (2025).
\bibitem{CE} H. Cohn and N. Elkies, New upper bounds on sphere
packings I, \emph{Ann. of Math.} \textbf{157} (2003), 689--714.
\bibitem{Lattice} J. Conrad, J. Eisert and F. Arzani,
Gottesman--Kitaev--Preskill codes: A lattice perspective,
\emph{Quantum} \textbf{6} (2022), 648. \arx{2109.14645}.
\bibitem{Cordoba} A. C\'ordoba, The Kakeya maximal function and the
spherical summation multipliers, \emph{Amer. J. Math.} \textbf{99}
(1977). \href{https://doi.org/10.2307/2374006}{doi:10.2307/2374006}.
\bibitem{Folland} G. B. Folland, \emph{Harmonic Analysis in Phase
Space}, Princeton University Press, 1989.
\bibitem{Fuchs} C. A. Fuchs and C. M. Caves, Mathematical techniques
for quantum communication theory, \emph{Open Syst. Inf. Dyn.}
\textbf{3} (1995), 345--356. \arx{quant-ph/9604001}.
\bibitem{GKP} D. Gottesman, A. Kitaev and J. Preskill,
Encoding a qubit in an oscillator, \emph{Phys. Rev. A} \textbf{64}
(2001), 012310. \arx{quant-ph/0008040}.
\bibitem{Graydon} M. A. Graydon, J. Skanes-Norman and J. J. Wallman,
Designing stochastic channels, \arx{2201.07156} (2022).
\bibitem{Hubner} M. H\"ubner, Explicit computation of the Bures distance
for density matrices, \emph{Phys. Lett. A} \textbf{163} (1992), 239--242.
\bibitem{KL} E. Knill and R. Laflamme, Theory of quantum error-correcting
codes, \emph{Phys. Rev. A} \textbf{55} (1997), 900--911.
\bibitem{Kribs} D. W. Kribs, A. Pasieka and K. \.Zyczkowski,
Entropy of a quantum error correction code, \emph{Open Syst. Inf. Dyn.}
\textbf{15} (2008), 329--343. \arx{0811.1621}.
\bibitem{Ma} S. Ma, Moment nullity and isomoment states in
continuous-variable quantum systems, \arx{2612.28800} (2026).
\bibitem{Planar}\begingroup\raggedright\interlinepenalty=10000 OpenAI, \emph{A sharp Fourier certificate for planar
circle packing} (23 September 2026).
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/A-sharp-Fourier-certificate-for-planar-circle-packing-September-23-2026/paper.pdf}{Paper}
and Lean sources in \texttt{github.com/openai/math}, revision
\texttt{0364b3e06d1c3b91010358658966a9ae79491f15}.
See \texttt{lean/OAI/Analysis/PlanarPacking/} for the
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/Analysis/PlanarPacking/Basic.lean#L21-L33}{definitions
(\texttt{Basic.lean}, lines 21--33)} and
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/Analysis/PlanarPacking/Main.lean#L32-L34}{theorem
\texttt{OAI.sharp\_fourier\_certificate} (\texttt{Main.lean}, lines 32--34)}.
The \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/ComparatorChallenges/PlanarPacking.json}{mapping}
and \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/ComparatorChallenges/PlanarPacking.lean}{comparison statement}
are in \texttt{lean/ComparatorChallenges/PlanarPacking.json}
and the corresponding \texttt{.lean} file.\par\endgroup
\bibitem{Picozzi} D. Picozzi, Fidelity determines the minimum error of
quantum recovery, \arx{2611.07344} (2026).
\bibitem{Shaw} M. H. Shaw, A. C. Doherty and A. L. Grimsmo,
Stabilizer subsystem decompositions for single- and multi-mode
Gottesman--Kitaev--Preskill codes, \emph{PRX Quantum} \textbf{5}
(2024), 010331. \arx{2210.14919}.
\bibitem{SS} M. Shirokov and T. Shulman, On superactivation of
zero-error capacities and reversibility of a quantum channel,
\emph{Comm. Math. Phys.} \textbf{335} (2015), 1159--1179.
\arx{1309.2610}.
\bibitem{Stein} E. M. Stein, \emph{Singular Integrals and
Differentiability Properties of Functions}, Princeton University
Press (1970), Chapter II.
\bibitem{Wen} K.-X. Wen, D.-L. Hu, S. Li and Z.-L. Xiang,
Estimating the performance boundary of Gottesman--Kitaev--Preskill
codes and number-phase codes, \emph{Phys. Rev. A} \textbf{114}
(2026), 012450. \arx{2602.24102}.
\bibitem{Wilde} M. M. Wilde, Strong converse for the quantum capacity
of the pure-loss bosonic channel, \arx{2609.16608} (2026).
\bibitem{Xiao} Y. Xiao, A three-point continuous-variable quantum
MacWilliams identity, \arx{2607.14920} (2026).
\bibitem{Near} G. Zheng, W. He, G. Lee and L. Jiang,
The near-optimal performance of quantum error correction codes,
\emph{Phys. Rev. Lett.} \textbf{132} (2024), 250602. \arx{2401.02022}.
\bibitem{ZHL} G. Zheng, W. He, G. Lee, K. Noh and L. Jiang,
Performance and achievable rates of the Gottesman--Kitaev--Preskill
code for pure-loss and amplification channels,
\emph{PRX Quantum} \textbf{6} (2025), 030314. \arx{2412.06715}.
\bibitem{ZJ} G. Zheng and L. Jiang, Achieving coherent information rates
for Gaussian-dilatable channels through Gottesman--Kitaev--Preskill
codes, \arx{2612.35859} (2026).
\end{thebibliography}
\end{document}